\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,array}
\usepackage{xcolor}
\definecolor{ink}{RGB}{17,69,106}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\SU}{\mathrm{SU}(2)}
\newcommand{\WRT}{\mathrm{WRT}}
\newcommand{\CS}{\mathrm{CS}}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\D}{\mathcal D}
\newcommand{\M}{\mathcal M}
\newcommand{\F}{\mathbb F}
\newcommand{\ii}{\mathrm i}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\sgn}{sgn}

\allowdisplaybreaks[2]
\date{}

\title{The asymptotic expansion of \texorpdfstring{$\SU$}{SU(2)}\\
Witten--Reshetikhin--Turaev invariants}
\author{Xuyang Peng}
\hypersetup{pdftitle={The asymptotic expansion of SU(2) Witten--Reshetikhin--Turaev invariants},pdfauthor={Xuyang Peng}}
\begin{document}
\maketitle
\begin{abstract}
We prove that the $\SU$ Witten--Reshetikhin--Turaev invariant of
every closed oriented three-manifold has an all-orders expansion
along the integers in rational powers of the shifted level and
polynomials in its logarithm, with phases given by the
Chern--Simons values of flat connections. The conjectured expansion
in Puiseux series fails for a graph manifold whose invariant,
normalized to be one on the three-sphere, is asymptotic to
$k^4\log k/(4\pi^2)$. We realize every pair consisting of a reduced
denominator and a logarithmic degree in a nonzero term.
The largest possible logarithmic degree grows linearly with a bound
on the Heegaard genus.

We obtain real analytic oscillatory integrals from the pairing of
two handlebody states. After quadratic splitting, their phases are
analytically equivalent to the Chern--Simons functions on twisted
first cohomology. We compute the principal density using Reidemeister
torsion. In the graph manifold the logarithm is carried by a locus
with residual phase $xyz$. In a family of rational homology spheres
all intersections are clean, yet cancellation at a single action
lowers the leading exponent by an arbitrarily large amount from
the generic cohomological prediction.
\end{abstract}
\tableofcontents
\section{Introduction}

Which frequencies occur in the large-level expansion of the quantum
invariant of a closed oriented three-manifold, and what multiplies
each exponential? Witten's stationary phase argument
\cite[\S2]{Witten} associates the frequencies with the critical
values of the Chern--Simons functional. The amplitudes are more
delicate. Even
allowing rational powers with arbitrarily large denominators misses
a term in the following elementary gluing. Take two copies of a
punctured torus times a circle, reverse the orientation of the second
and exchange the boundary and fiber directions as in
\eqref{manifold}. For the resulting closed graph manifold $Y$ we find
\[
                 \WRT_k(Y)\sim \frac{k^4}{4\pi^2}\log k .
\]
We will encounter this logarithm twice. In the quantum computation
it comes from summing the reciprocal of the vacuum row of the sine
matrix against a Verlinde vector. On the classical side it comes
from a cubic term in the action where two axes of holonomy are
perpendicular.

We first state the general expansion and its local geometric
description. These give complementary ways of obtaining information
about the invariant. The general theorem restricts the possible
terms at every order. The local formula explains how to compute
their coefficients, including the cancellations that can occur
when several sets of critical points have the same action.

\subsection{The expansion}

Throughout, $X$ is closed, connected and oriented, $G=\SU$, and
$k\geq 2$ is an integer. We use the compact theory at level $k-2$.
Our two normalizations are related by
\begin{equation}\label{norm}
 \WRT_k(S^3)=1,\qquad
 Z_k(X)=\D_k^{-1}\WRT_k(X),\qquad
 \D_k=\frac{\sqrt{k/2}}{\sin(\pi/k)}=\WRT_k(S^1\times S^2).
\end{equation}
Here $\WRT$ is given by the surgery formula in
\cite[Definition~2.1]{A}, and $Z$ is the gluing normalization of the
topological quantum field theory (TQFT)
\cite[Appendix~A.1, (A.1)]{A}. In particular the conversion in
\eqref{norm} holds for positive first Betti number. We will use $Z$
for cohomological exponents and $\WRT$ for connected sums.

In the defining representation of $G$ put
\[
 \CS_X(A)=\frac{1}{8\pi^2}\int_X
  \Tr\left(A\wedge dA+\tfrac23 A\wedge A\wedge A\right)
                          \pmod{\Z}.
\]
Write $\CS(X)\subset\R/\Z$ for its values on flat connections.
It is finite. Indeed the space of representations of $\pi_1 X$ in
$G$ is compact semialgebraic with finitely many components. Along
piecewise smooth paths of representations the action is constant,
by the first variation formula applied to local families of flat
connections. Such paths join points in each component.

The asymptotic expansion conjecture as formulated in
\cite[Conjecture~1.1]{A} asks for a Poincar\'e expansion
\begin{equation}\label{aec}
 \WRT_k(X)\sim
 \sum_{c\in\CS(X)} e^{2\pi\ii kc} W_c(1/k),
 \qquad W_c(t)\in\bigcup_{N\geq1}\C((t^{1/N})).
\end{equation}
Earlier versions include \cite[Conjecture~7.7]{O} and
\cite[Conjecture~1.1]{An}. The series in \eqref{aec} allow finitely
many negative powers of $t$ and any finite common denominator.
Theorem~\ref{log} rules out \eqref{aec} for $Y$, even with the
frequencies left free. The following modification holds in general.

\begin{theorem}[Expansion]\label{thm:expansion}
For every $X$ there exist integers $N\geq1$ and $D\geq0$ and
Laurent series $W_{c,j}(t)\in\C((t^{1/N}))$ such that
\begin{equation}\label{eq:expansion}
 Z_k(X)\sim \sum_{c\in\CS(X)}e^{2\pi\ii kc}
       \sum_{j=0}^D(\log k)^j W_{c,j}(1/k)
 \quad (k\to\infty,\ k\in\Z).
\end{equation}
The same assertion holds for $\WRT_k(X)$. After collecting equal
frequencies modulo one, the coefficient of each power of $k$ and
$\log k$ at each frequency is unique.
\end{theorem}

Here and throughout, retaining all terms with exponent of $k$
at least $-R$ leaves $o(k^{-R})$ for every real $R$. We include
zero series at action values where all the terms cancel. The
theorem concerns expansions to all orders and allows a remainder
that is rapidly decreasing at the integer levels. Separation of
the frequencies uses only a Ces\`aro mean
(Section~\ref{sec:unique}). The possible amplitudes in
\eqref{eq:expansion} thus give well-defined topological data even
when the action values satisfy rational relations.

\subsection{A local formula for the coefficients}

For a flat connection $A$, denote by $H^i_A$ the real cohomology
of $X$ with coefficients in the adjoint local system, and put
\[
 h_A^i=\dim H^i_A,\qquad d(A)=\tfrac12(h_A^1-h_A^0).
\]
Choose a metric on $X$. On the Coulomb slice at $A$ write a
variation as $z+v$, with $z$ harmonic and $v$ coexact. Solve the
critical point equation in $v$ alone. Substituting the solution
into $2\pi(\CS_X(A+z+v)-\CS_X(A))$ gives a real analytic germ
$F_A$ on $H^1_A$. Its Taylor expansion starts in degree at least
three. In particular, when $h_A^1>0$, the dimension of the
cohomology alone leaves open the nature of the integral over $z$.

\begin{theorem}[Local action and density]\label{thm:model}
After localization in finitely many arbitrarily small neighborhoods
in the based representation space, $Z_k(X)$ is, modulo
$O(k^{-\infty})$, a sum of terms of the form
\begin{equation}\label{eq:overview-local}
 e^{2\pi\ii k\CS_X(A)}\, k^{d(A)}
       \int_{H^1_A} e^{\ii k F_A(z)} b_A(z,k^{-1}) .
\end{equation}
Here $A$ represents the center of the neighborhood, and $b_A$
is a smooth compactly supported density with an expansion in
nonnegative integer powers of $k^{-1}$. The phase germ is
independent of the metric up to real analytic change of variables.

Before integration along infinitesimal conjugations, the modulus
of the principal density at the center, for a cutoff of principal
value one, is
\[
 (2\pi^2)^{(1-r)/2}|d\xi|\,\tau_A^{1/2},
 \qquad r=h_A^1+3-h_A^0.
\]
Here $|d\xi|$ is the quotient Euclidean density in the conjugation
directions and $\tau_A^{1/2}$ is the Reidemeister torsion density
on $H^1_A$ with the conventions of Theorem~\ref{thm:torsion}.
\end{theorem}

The proof is given in Sections~\ref{sec:effective},
\ref{sec:density} and~\ref{sec:poles}. The amplitudes depend on
the localizations. Formula~\eqref{eq:mellin} computes the terms of
\eqref{eq:overview-local} by Laurent coefficients of the two local
zeta integrals on $F_A>0$ and $F_A<0$. The order of a pole can drop
when the two sides are combined. A second cancellation can occur
when the local contributions at a common action are added.

A point is called \emph{clean} if the intersection of the two
handlebody representation spaces is a smooth submanifold near it
with tangent space the intersection of the tangent spaces.
Equivalently $F_A=0$ as a germ. This is a condition on the
linearized equations as well as on their solution set. At clean
points \eqref{eq:overview-local} gives half-integral exponents and
no logarithms. An isolated transverse variable with relation
$t^m=0$ instead gives a phase of order $m+1$
(Proposition~\ref{prop:thick}). The example in
Section~\ref{sec:quarter} is a rational homology sphere obtained
by joining two figure-eight knot exteriors. It has
\[
 H_1(X;\Z)=\Z/40,\qquad
 Z_k(X)=(-1)^k C k^{3/4}+O(k^{1/2}),\qquad C\ne0 .
\]
In this example the remaining action is quartic. The exponent
$3/4$ can be seen already in the largest term of the invariant.

\subsection{Bounds and their limitations}

Denote by $D(X)$ the largest power of $\log k$ with a nonzero
coefficient in \eqref{eq:expansion}, taking $D(X)=0$ if all
coefficients vanish. Multiplication by $\D_k$, a half-integral
power times an analytic unit in $k^{-1}$, preserves this number.
Write $g_H(X)$ for the minimum Heegaard genus.

\begin{theorem}[Growth and logarithmic degree]\label{thm:growth}
At action $c$ every exponent in the expansion of $Z_k$ is at most
\[
 D_c=\max_{\CS_X(A)=c} d(A).
\]
Only clean points can contribute at $D_c$, and their contribution
there is free of logarithms. In particular
\[
 |Z_k(X)|=O_X\big(k^{\max_A d(A)}\big).
\]
For all $m\geq1$,
\[
 D(X)\leq\max(0,3g_H(X)-1),\qquad
 D(\#^m X)=mD(X).
\]
As $g\to\infty$ one has $\max_{g_H(X)\leq g}D(X)=\Theta(g)$.
\end{theorem}

The maximum defining $D_c$ ranges over \emph{all} flat connections
of that action. To compare with the growth conjectures, let
$\M_c$ be their moduli space and set
\begin{equation}\label{generic}
 d_c^{\rm gen}=\tfrac12\max_{[A]\in\M_c}^{\rm gen}(h_A^1-h_A^0),
 \qquad d^{\rm gen}=\max_c d_c^{\rm gen}.
\end{equation}
The generic maximum is the largest constant value attained on
a nonempty Zariski open set of $\M_c$
\cite[Conjecture~1.1.4]{AJ}. The prediction in
\cite[Conjectures~7.9 and~7.10]{O} gives the bound $O(k^{d^{\rm gen}})$.
The prediction in \cite[Conjecture~1.2]{An} identifies the leading
exponent at an action with $d_c^{\rm gen}$ after collecting terms of
that action. Shifting the level by two changes the constant phase
and reexpands the series while preserving the leading powers.

\begin{theorem}[The generic growth bound]\label{growth}
For the graph manifold $Y$ of \eqref{manifold},
$\CS(Y)=\{0,1/2\}$ and $d_0^{\rm gen}=5/2$,
$d_{1/2}^{\rm gen}=3/2$. Both exponents occur. One has
\[
 Z_k(Y)\sim \frac{k^{5/2}\log k}{2\sqrt2\,\pi}.
\]
The bound with the generic maximum therefore fails.
\end{theorem}

\begin{theorem}[Cancellation]\label{lens}
For distinct primes $p_a>5$ congruent to $1$ modulo $4$ put
\[
 X_m=\mathop{\#}_{a=1}^m\big(L(p_a,2)\#L(p_a,2)\big).
\]
All points are clean. The zero-action series for $Z_k(X_m)$ has
leading exponent $-3/2$, whereas $d_0^{\rm gen}=2m-3/2$.
\end{theorem}

For $m=1$ one can take $p=13$. In this family each connected
component separately has the predicted order. The loss of $2m$
powers is due to adding their complex coefficients.
Sections~\ref{flat} and~\ref{cancel} treat these two mechanisms.

\subsection{Which denominators and logarithmic powers occur?}

For fixed $X$, the two integers $N,D$ in
Theorem~\ref{thm:expansion} work at every order. Across manifolds
there is the following realization result.

\begin{theorem}[Simultaneous realization]\label{thm:realize}
Given any integers $q\geq1$ and $j\geq0$, there is a closed
connected oriented three-manifold $X$ for which the collected
expansion of $Z_k(X)$ contains a term
\[
             C e^{2\pi\ii kc} k^{a/q}(\log k)^j,
             \qquad C\ne0,\quad \gcd(a,q)=1.
\]
The assertion holds also with $\WRT_k$ in place of $Z_k$.
\end{theorem}

The specified denominator and logarithmic degree occur in a
single term. The exponent can be below the leading exponent.
Already among irreducible manifolds the denominators are
unbounded (Theorem~\ref{thm:cables}). To obtain high contact
orders we cancel successive Taylor coefficients of the peripheral
curves of cables. The essential step is to keep the desired
coefficient after summing over all representations. Gluing in a
surface times a circle and varying its genus separates the other
peripheral angles by the different exponential rates of their
Verlinde factors. The elementary calculation for $Y$ then supplies
all logarithmic powers.

\begin{table}[htb]
\centering
\caption{Contributions in the gluing normalization $Z_k$.
The third row singles out one order of the expansion.}
\label{tab:phenomena}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Manifold & Local calculation & Effect after summation\\
\midrule
Graph manifold $Y$ (\S\ref{flat}) & $xyz$ & Leading $k^{5/2}\log k$\\
Figure-eight gluing (\S\ref{sec:quarter}) & $\pm t^4$ & Leading $(-1)^k Ck^{3/4}$\\
Cable family (\S\ref{sec:cables}) & $\pm t^{2r}$ & Reduced denominator $2r$\\
Lens space sums (\S\ref{cancel}) & Clean components & Loss of $2m$ powers at $0$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Relation with earlier results}

The action integral in Witten's semiclassical calculation has
zero modes at many of the representations that occur in a closed
manifold. The role of the vanishing cohomology hypothesis in the
determinant calculation is discussed in \cite[p.~361]{Witten}.
The formulations in \cite[\S7.2]{O} separate existence of an
expansion, interpretation of its highest powers, and identification
of its coefficients. Our examples separate these issues even in
the compact, unmarked theory. The two obstructions are visible
in short computations with modular matrices, independently of
the general proof.

For lens spaces Jeffrey \cite[Theorem~3.4 and \S5]{J} gives an exact
expression and compares it with the semiclassical approximation.
We will use the expression before taking its leading terms.
Andersen \cite{An} obtained the expansion for finite-order mapping
tori. Andersen and Himpel \cite{AH} studied the leading term in
terms of torsion and spectral flow, and Andersen and J{\o}rgensen
\cite{AJ} studied the exponents for torus bundles with Dehn twist
monodromy. For Seifert manifolds, Hansen's analysis of finite sums
\cite{HAs} includes a discussion of extra candidate terms for
base $S^2$. Charles \cite{Ch} analyzes the pairing on the boundary
of a surface times a circle by means of Lagrangian states.
Andersen and coauthors \cite[Theorem~1.1]{A} prove the conjecture
for Seifert integral homology spheres using resurgence.
Murakami \cite[Theorem~1.2]{Mur} obtains an expansion with a finite
set of rational frequencies for negative definite plumbings by
quantum modularity. The trees in \cite[\S9]{Mur} have nonsingular
linking matrix in that setting. The manifold $Y$ has first Betti
number four.

Andersen's geometric formula \cite[\S\S8--9]{AGeo} provides a
particularly relevant precedent. It pairs the two handlebody
states of a Heegaard splitting and uses coherent states on the
smooth locus to study leading contributions from irreducible
connections. In the application to $1$-surgery he discusses
degenerate oscillatory integrals with rational powers and
logarithms, including the role of the two signed local zeta
functions. The problem here is to obtain such integrals, with
remainder estimates to every order, on a cover that includes
all reducible and singular representations, and to identify their
phases there. The auxiliary graph and operator estimates in
Sections~\ref{sec:marked}--\ref{sec:localize} address this problem.

Logarithms arise naturally in the analysis of degenerate critical
points. Gukov, Mari\~no and Putrov \cite[(2.24)]{GMP} allow them in
the local integral. A close precedent for the form of
\eqref{eq:expansion} is the work of Andersen and Petersen
\cite[Theorems~1.1 and~1.2]{AP}. They construct an integral for
a mapping torus trace with a specially colored link, and obtain
an expansion allowing logarithms under hypotheses on the fixed
locus, including isolated stationary points of the holomorphic
extension. Ioos \cite{Ioos} obtains a trace expansion for
the anomalous invariant of a mapping torus with a colored link
under a smoothness hypothesis on the moduli space. Here we work
with a general Heegaard splitting. We use
a real phase and obtain local formulas also when the singular
locus has positive dimension. The computation on $Y$ detects a
nonzero logarithm in the sum over all representations.

For surgeries on the figure-eight knot, Andersen and Hansen
\cite{AHa} relate saddle values of their contour formula to
Chern--Simons invariants. Andersen and J{\o}rgensen
\cite[\S1.2]{AJ} discuss a numerical indication of additional
phases in the calculations of Karowski, Schrader and Vogt
\cite{KSV} at slopes $-7,-16,-22$. Theorem~\ref{thm:expansion}
implies that any frequency surviving at a finite order in the
compact normalization for these fillings must be a flat $\SU$
action. Our obstruction to \eqref{aec} persists even if extra
frequencies are allowed.

The geometric quantization of boundary states is central to our
argument. Charles and March\'e \cite{CM1,CM2} relate knot states,
peripheral curves, Chern--Simons values and torsion. We use their
description of the figure-eight curve and its torsion, including
the data on the individual sheets over a double point. Detcherry
\cite{Det,DetPair} gives the symbol calculus of curve operators
in the interior of a pants decomposition and the stationary phase
pairing of states over transverse regular fibers. The handlebody
condition of trivial meridian holonomy lies at the boundary of
the angle range in a decomposition adapted to the handlebody.
Detcherry \cite[end of the introduction]{DetPair} specifically
points out the difficulty this causes in passing from regular
colorings of two trivalent spines to the closed invariant.
We use the interior calculus on a single open set and transport
it, with operator norm estimates, to the whole region needed for
the pairing.

For graph manifolds Park \cite[\S\S3--5]{Park} studies
the volumes of irreducible representation spaces using the
half-density from torsion. In our example a locus of smaller
dimension than the generic smooth locus carries the entire
logarithmic term. Its computation requires the residual integral
as well as the density.

Two further comparisons concern the information retained by the
phase. Abouzaid and Manolescu \cite{AM} use vanishing cycles for
complex Heegaard intersections in their construction of a Floer
sheaf. In perturbative Chern--Simons theory, effective actions
on cohomology and their variation over moduli spaces are studied
in \cite{CMnev,MW}. Our comparison identifies the real analytic
phase germ in an integral obtained from the integer-level invariant.
The passage to this germ keeps the ideal of critical equations,
including nilpotents. In particular the order-three contact in
the figure-eight example survives this passage.

\subsection{Proof strategy}

We describe the argument in the order in which its estimates are
needed. The short computation in Section~\ref{gluing} can be read
independently of it.

\paragraph{Making room for all the critical points.}
Insert a planar theta graph into a ball meeting the splitting
surface in a disk. Its three ends on each side give the marked
Heegaard description related to those of Horton and White
\cite{Horton,White}. The invariant is recovered by dividing out
the ball evaluation, separately at each admissible color. For
colors near half the shifted level the ambient moduli space is
smooth and both handlebody loci are copies of $G^g$. Their
intersection retains the full space of based representations,
including reducible ones. A meridian by itself has critical trace
at the identity. Sliding each of three peripheral curves over a
compressing disk supplies three equations with independent linear
parts there. They determine a wave locally up to a single scalar.

\paragraph{Moving an interior chart.}
The band matrices for a fixed set of trace generators determine
a system of Heisenberg equations. At each order its right hand
side is polynomial in those generators, up to a controlled
operator norm error. Solving this system in an interior chart
keeps the calculus valid when the classical trajectory leaves
the chart. This allows us to move to the trivial representation,
compare both waves there by Dehn twists, and then use the disk
equations to transport each one along its handlebody. For a given
intersection point the two paths define a loop. After stabilization
we fill the loop in the space of based closed-surface
representations. Variation of the quantum propagators over the
disk gives precisely its symplectic area, hence the action of the
closed connection modulo $2\pi$.

\paragraph{Recovering the pairing.}
There is a potential loss of information in a calculation using
only local wave functions. We prove a uniform positive lower bound
for the sum of transported cutoffs and squares of annihilating
operators. Its inverse gives an exact partition of the pairing.
The norm pairing first determines the modulus of the unknown
scalar. The mixed pairing then gives a finite sum of analytic
phase integrals with smooth amplitudes. Averaging over the
auxiliary odd colors eliminates the remaining mesh variable.
Resolution of singularities proves Theorem~\ref{thm:expansion}
at this point.

\paragraph{Identifying the remaining action.}
After quadratic splitting, the two flat connections on the
handlebodies mismatch by elements of the gradient ideal of the
remaining phase. Interpolating over a cylinder gives a connection
on $X$ whose curvature belongs to this ideal and whose action
differs from the remaining phase by an element of its square.
The square is crucial. It allows a real analytic change of
variables removing the error. The nondegenerate determinant is
then computed from a cellular complex, leaving a singular integral
in cohomology. Applying this description to the manifolds in the
last sections of the paper gives the sharpness results.

\section{A logarithm in a closed invariant}\label{gluing}

There is a direct way to see the need for a logarithm. The modular
exchange sends the state of a punctured torus times a circle to a
vector with a pole at the end of the color interval. Pairing it with
a second copy of the same state leaves a harmonic sum. We do the
calculation at every level, including the phase. Its full expansion
will also be used in Section~\ref{sec:realization}.

Let $\Sigma$ be an oriented torus with an open disk removed, and put
$M=\Sigma\times S^1$. Give $\partial M$ the product coordinates
$(x,y)\in(\R/\Z)^2$ of the oriented boundary of $\Sigma$ and the circle
fiber. Set
\begin{equation}\label{manifold}
 Y=M\cup_s(-M),\qquad s(x,y)=(-y,x).
\end{equation}
The coordinates on both copies are taken before orientation reversal.
The map goes from the second boundary to the first. The resulting
manifold is closed and oriented, with no link or marking. In each
piece the boundary curve of $\Sigma$ dies in first homology. Thus the
gluing kills both fibers and Mayer--Vietoris gives $H_1(Y;\Z)=\Z^4$.

\begin{theorem}\label{log}
For every $k\ge2$,
\begin{equation}\label{exact}
 \WRT_k(Y)=\frac{k}{2\sin(\pi/k)}
 \sum_{\substack{1\le j<k\\j\ \mathrm{odd}}}
 \frac{k-j}{\sin(\pi j/k)}
 =\frac{k^4}{4\pi^2}\log k+O(k^4).
\end{equation}
In particular, \eqref{aec} fails even if $\CS(Y)$ is replaced by
any finite subset of $\R/\Z$.
\end{theorem}

\subsection{The pairing}
Write $\mu=[\partial\Sigma]$, $\lambda=[S^1]$.
Use the standard solid torus $U=D^2\times S^1$ with the same boundary
coordinates. The states $e_j$ of $U$ with a product-framed core of
color $j$, $1\le j<k$, form a basis for the torus space. The vacuum
is $e_1$. Put
\[
 S_{ij}=\sqrt{2/k}\,\sin(\pi ij/k).
\]
This real symmetric matrix satisfies $S^2=I$. Indeed, the product
of the two sines of frequencies $i$ and $j$ sums to $k\delta_{ij}$
over the $2k$ equally spaced angles $\pi l/k$, by character
orthogonality. The terms at $0$ and $\pi$ vanish and the other terms
occur in equal pairs.

We specify the gluing conventions to keep track of the scalar in
\eqref{exact}. Use Hansen's conventions \cite[Conventions~5.2,
(27)--(32), p.~664]{H} for the modular category in \eqref{norm}.
His labels start at zero, his rank is $\D_k$, and his unnormalized
matrix is $\D_k S$ by \cite[(38), (41)]{H}. The matrix of the
exchange $s$ in \eqref{manifold} is
$\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$.
Its cylinder acts by $\D_k(\D_k S)^{-1}=S$.

For clarity, regard $M$ as outgoing and $-M$ as incoming.
The boundary Lagrangian for the product parameterization is the
meridian line $L=\R\mu$. For each of $U,M$ and their reversals,
the kernel of boundary inclusion on real first homology equals $L$.
In a gluing with matching coordinates the correction exponent is
the Maslov index of the outgoing kernel, the parameterization line
and the incoming kernel \cite[(28)]{H}. It vanishes when two entries
coincide. To insert the exchange, change the outgoing parameterization
by precomposing with $s$. The change-of-parameterization index
in \cite[(30)]{H} is $\operatorname{Maslov}(L,L,sL)=0$.
The subsequent matching gluing has equal second and third entries.
In the new coordinates a point of the incoming boundary is identified
with its image under $s$ on the outgoing side, as required by
\eqref{manifold}. The matrix acting on
the outgoing state is that of $s^{-1}$. This too is $S$, since composing
the two inverse cylinders gives zero Maslov index (the first and
last lines agree), and $S^{-1}=S$.

The incoming solid tori with cores of colors $i$ give the dual basis.
Indeed, gluing one to $e_j$ in matching coordinates gives the product
of a twice-marked sphere with a circle, with value $\delta_{ij}$.
More generally, the invariant of a marked surface times a circle
with product bands is the trace of the identity on its space of states.
For a surface of genus $g$ with colors $i_1,\ldots,i_b$ this is
\begin{equation}\label{verlinde}
 \sum_{l=1}^{k-1} S_{1l}^{\,2-2g-b}
       \prod_{a=1}^b S_{i_a l}
\end{equation}
by the trace and Verlinde formulas in \cite[(34) and preceding
discussion]{H}. All colors here are self-dual. In the two-point
sphere calculation \eqref{verlinde} gives precisely $S^2=I$.

Capping either product piece by a colored solid torus in matching
coordinates gives a once-marked torus times a circle. The product
framing is preserved. Thus the outgoing vector $v$ and incoming
covector $v^{\mathsf T}$ have entries
\[
 v_i=\sum_{l=1}^{k-1}\frac{S_{il}}{S_{1l}},
 \qquad (Sv)_i=\frac{1}{S_{1i}}.
\]
We conclude that
\begin{equation}\label{pair}
 Z_k(Y)=v^{\mathsf T}Sv=\sum_{i=1}^{k-1}\frac{v_i}{S_{1i}} .
\end{equation}
For even $i$ the terms of $v_i$ cancel under $l\mapsto k-l$.
For $i=2r+1$ use
\[
 \frac{\sin((2r+1)\theta)}{\sin\theta}
  =1+2\sum_{a=1}^r\cos(2a\theta).
\]
Each cosine sums to $-1$ over $\theta=\pi l/k$, $1\le l<k$, since
$1\le a<k$. Hence $v_i=k-1-2r=k-i$ for odd $i$.
Multiplying \eqref{pair} by $\D_k$ proves the exact identity in
\eqref{exact}. All surviving summands are positive.

\subsection{The logarithm and the two phases}\label{expansion}
\begin{lemma}\label{full}
There are real constants $b_j$ such that, for every integer $N\ge0$,
\begin{equation}\label{fullformula}
 \frac{4\pi\sin(\pi/k)}{k^3}\WRT_k(Y)
 =\log k+\gamma+\log(4/\pi)-\frac{1-(-1)^k}{2k}
  +\sum_{j=1}^N\frac{b_j}{k^{2j}}+O_N(k^{-2N-2}),
\end{equation}
where $\gamma$ is Euler's constant.
\end{lemma}

\begin{proof}
The left side is $2/k$ times the sum of
$f(t)=\pi(1-t)/\sin(\pi t)$ at $t=i/k$ for odd $i$ between $0$ and $k$.
The reflection $f(2-t)=f(t)$ puts both parities of $k$ on a common
midpoint grid. The only correction is at $t=1$, where $f(1)=1$.
Subtract the poles at both ends by setting
\[
 g(t)=f(t)-\frac1t-\frac1{2-t}.
\]
Then $g$ is smooth on $[0,2]$. Writing $H_n=\sum_{a=1}^n 1/a$, we
obtain the exact expression
\[
 2H_{2k}-H_k+\frac1k\sum_{a=0}^{k-1}g\left(\frac{2a+1}{k}\right)
 -\frac{1-(-1)^k}{2k}.
\]
The harmonic part starts with $\log k+\gamma+2\log 2$. Its $1/k$
terms cancel in Euler--Maclaurin summation. The midpoint sum starts
with $\tfrac12\int_0^2 g(t)\,dt$. By symmetry this is $\int_0^1 g(t)\,dt$.
On $[\epsilon,1-\epsilon]$, averaging $f(t)$ with $f(1-t)$ gives
$\pi/(2\sin(\pi t))$, whose integral there is
$-\log\tan(\pi\epsilon/2)$. Subtracting the integrals of the two
poles and taking $\epsilon\downarrow0$ gives $-\log\pi$.
The remaining terms of both expansions are in even inverse powers
of $k$, since the odd Bernoulli polynomials vanish at $1/2$ and
the odd Bernoulli numbers beyond the first vanish. Applying
Euler--Maclaurin through order $2N+2$ gives the stated remainder.
Explicitly, with $B_n(x)$ the Bernoulli polynomials and $B_n=B_n(0)$,
\[
 b_j=\frac{(1-2^{1-2j})B_{2j}}{2j}
 +\frac{2^{2j-1}B_{2j}(1/2)}{(2j)!}
 \bigl(g^{(2j-1)}(2)-g^{(2j-1)}(0)\bigr).
\]
\end{proof}

In particular \eqref{exact} follows, and \eqref{norm} gives the
leading asymptotic in Theorem~\ref{growth}. In fact the left side of
\eqref{fullformula} is $2\sqrt{2}\,\pi k^{-5/2}Z_k(Y)$.
Thus the coefficient of $(-1)^k$ in $Z_k(Y)$ is exactly
$k^{3/2}/(4\sqrt{2}\,\pi)$ to all orders.

\subsection{Uniqueness on the integer levels}\label{sec:unique}
Consider also expansions as in \eqref{aec} with polynomial coefficients
in $\log k$ at each power of $k$. After combining equal phases, suppose
two expansions differ. Clear the finitely many denominators of the
exponents. At the largest power $k^d$ where they differ, take the
largest differing logarithmic degree $r$. Subtracting and dividing by
$k^d(\log k)^r$ gives $P(k)=o(1)$ for a nonzero finite sum
$P(k)=\sum_c u_c e^{2\pi\ii kc}$. This is impossible since
\[
 \lim_{n\to\infty}\frac1n\sum_{k=2}^{n+1}|P(k)|^2
   =\sum_c|u_c|^2
\]
by geometric summation. This argument works for arbitrary real
frequencies modulo one. It proves the obstruction in Theorem~\ref{log}
and makes the leading exponent at each nonzero series unambiguous.

The invariant $\WRT_k$ is multiplicative under connected sum. Indeed,
the split union of two surgery links presents the connected sum,
the colored link evaluations multiply and the linking matrices form
a direct sum in \cite[Definition~2.1]{A}. It follows that
$\WRT_k(\#^m Y)$ has leading term $(4\pi^2)^{-m}k^{4m}(\log k)^m$.
By uniqueness no smaller logarithmic degree suffices.

\section{A marked Heegaard splitting}\label{sec:marked}

The aim of the next five sections is the integral formula
\eqref{eq:pair-integral}. Its phase must have the right \emph{value}
as well as the right differential, and its amplitude must have a full
expansion even at a singular representation. We begin by changing the
surface on which we form the pairing. This does two things. It keeps
the entire calculation on a smooth symplectic manifold, and it gives
enough observables to detect the three components of the linearized
holonomy of a meridian.

\subsection{The auxiliary graph}

Write
\[
 X=H_0\cup_\Sigma(-H_1),\qquad \partial H_0=\partial H_1=\Sigma.
\]
Use two copies of a parametrized handlebody, with a change of
parametrization on the second. We may take the change to be the
identity on a small closed disk $\Delta$ and express it as a fixed
word in Dehn twists supported off $\Delta$. We allow stabilizations
away from this disk. We write $g$ for the genus in use and $n=3g$.
In Section~\ref{sec:area} we specify a fixed number of stabilizations
that works for all representations of $X$. The intervening
constructions work for every positive genus.

Use shifted colors $1,\ldots,k-1$, set $h=1/k$, and put
\[
 A_{\rm sk}=-\exp(\ii\pi h/2),\qquad
 [l]_k=\frac{\sin(\pi l/k)}{\sin(\pi/k)},\qquad
 \D_k=\frac{\sqrt{k/2}}{\sin(\pi/k)}.
\]
An ordinary strand has color $2$. We use the Kauffman bracket with
a positive change of framing on an ordinary strand acting by
$-A_{\rm sk}^3$. Products of surface skeins have the first factor
above the second, towards the outgoing boundary of the cylinder.
In an oriented diagram, if the overpassing tangent followed by the
underpassing tangent is positive, the smoothing joining the incoming
end of each strand to the outgoing end of the other has coefficient
$A_{\rm sk}$. The other coefficient is $A_{\rm sk}^{-1}$. This is
the diagram convention of \cite[Figure 2]{CM1}.

A ball meeting $\Sigma$ in $\Delta$ contains a planar banded theta
graph meeting $\Delta$ in three points, with one trivalent vertex on
each side. Give all three edges the same odd color $j$. Write
$u=j/k$ and restrict $u$ to a small closed interval $I$ about $1/2$
contained in $(0,2/3)$. We shall shrink $I$ a finite number of times,
always keeping $1/2$ in its interior. At a trivalent vertex the
shifted colors satisfy the strict triangle inequalities, have odd
sum, and have sum less than $2k$. Thus $(j,j,j)$ is admissible
throughout. In particular the three-point sphere has a one-dimensional
space and the tripod is a nonzero vector in it.

Let $V=V_{k,j}$ be the space of the marked surface. We recall the
TQFT facts that enter the proof. They follow from colored splitting,
the trivalent basis and the solid torus calculation of
Blanchet--Habegger--Masbaum--Vogel
\cite[Theorems 1.14, 1.15, 4.11 and \S5.8]{BHMV}, with their
$p=2k$ and their color $l-1$ for our $l$. See also
\cite[\S2.1]{CM1} for the weight convention. Cutting along a circle
disjoint from the markings decomposes the space orthogonally into
channels $l$. In such a channel the ordinary surface-framed circle
and a twist of the annulus act, respectively, by
\begin{equation}\label{eq:annular}
 -\big(A_{\rm sk}^{2l}+A_{\rm sk}^{-2l}\big)=-2\cos(\pi l/k),
 \qquad
 (-1)^{l-1}A_{\rm sk}^{l^2-1}
       =\exp\big(\ii\pi(l^2-1)/(2k)\big).
\end{equation}
We take the inverse eigenvalue for the opposite twist. Here we use
the annular lift of the twist. Changing the integer weight of a
cobordism by one gives the factor
$\tau(h)=\exp(3\pi\ii/4-3\pi\ii h/2)$ in the weight convention just
cited.

We take the positive Hermitian form, linear in its first argument.
One way to choose it is to remove small disks at the markings and
glue on a pair of pants. The $(j,j,j)$ summand of the space of the
resulting closed surface is $V$ tensored with a line. Fixing a vector
in that line gives the form on $V$ from the closed surface, where the
normalized trivalent basis is orthonormal. Indeed at this root the
signs in the closed-surface norm formula cancel, since the sum of
the half-sums of the unshifted colors at the vertices is the sum
of those colors over the edges. By colored splitting the form
induced on $V$ is a common nonzero real multiple of the marked gluing
form. This convention takes care of the possible overall sign of
the three-point factor. Surface reflection in the interval, with
conjugation of the coefficients, represents adjunction. In
particular simple curve operators are self-adjoint, and the annular
twists are unitary.

Let $v_0$ be the normalized state of the first handlebody with its
tripod. It is nonzero, as can also be seen by doubling, separating
off the graph in the ball and using the three-point pairing.
Apply the chosen word of annular lifts to $v_0$ to obtain $v_1$.
This fixes their relative phase. The change of parametrization is
taken in the direction that sends the first disk system to the second.

\begin{lemma}\label{lem:ball}
For a fixed integer $m$ depending on the splitting and lifts one has
\begin{equation}\label{eq:ball}
 \WRT_k(X)=\D_k^g\,a(h)\langle v_0,v_1\rangle,
 \qquad a(h)=\tau(h)^m .
\end{equation}
The same prefactor applies with a fixed skein in the surface
cylinder off the auxiliary disk, acting on the first argument.
\end{lemma}

\begin{proof}
The unmarked TQFT value of a closed manifold at weight zero is
$\WRT_k/\D_k$ in the surgery normalization of
\cite[Definition 2.1 and Appendix A.1]{A}. To relate the signs,
the bracket value of the $l$-colored zero-framed unknot is
$(-1)^{l-1}[l]_k$. Multiplying the closure color by $(-1)^{l-1}$
gives the positive dimension convention. In the surgery sum this
sign occurs once in the link evaluation and once in the Kirby
coefficient for each component. The framing factor is the second
one in \eqref{eq:annular}. Thus both presentations have the same
normalized surgery sum. The $S^3$ value of the TQFT is $\D_k^{-1}$.

Take the ratio of the gluing with the given word to the identity
gluing, using the same unnormalized vector in both. The inserted
ball contributes a common nonzero scalar, by cutting on its
two-sphere boundary. The denominator, with the ball removed and
capped, is $\#^g(S^1\times S^2)$, whose normalized invariant is
$\D_k^g$ by surgery on the zero-framed unlink. The ratio of the
Hermitian pairings is $\langle v_0,v_1\rangle$. All weight
corrections are integer powers of $\tau(h)$, with exponents determined
by the chosen lifts and Maslov indices of real homology Lagrangians.
The word fixes the disk, so the markings acquire no ribbon twists
and the weight corrections are independent of $j$ and $k$. This
proves \eqref{eq:ball}. Inserting a skein in the numerator leaves
the same argument in force.
\end{proof}

\subsection{The smooth surface space}

Put $G=\SU$ and $\mathfrak g=\mathfrak{su}(2)$. We identify $G$
with the unit quaternions, so that $\Tr$ is twice the scalar part
and $-\Tr(YZ)/2$ is the Euclidean inner product on $\mathfrak g$.
Write $\Sigma^\circ$ for the surface punctured at the markings.
With a basepoint on $\partial\Delta$, choose generators so that
the surface space at $u$ is
\[
 M_u=\left\{(A_a,B_a,C_s)\in G^{2g}\times\mathcal C_u^3:
       \left(\prod_{a=1}^g[A_a,B_a]\right)C_1C_2C_3=1\right\}/G,
\]
where $\mathcal C_u=\{C\in G:\Tr C=2\cos(\pi u)\}$.
Here $[A,B]=ABA^{-1}B^{-1}$, the $C_s$ are peripheral holonomies,
and $G$ acts by simultaneous conjugation. We use
\begin{equation}\label{eq:marked-form}
 \omega(a,b)=-\frac{1}{2\pi}\int_{\Sigma^\circ}\Tr(a\wedge b),
 \qquad \iota_{X_f}\omega=-df,\qquad \{f,l\}=X_fl .
\end{equation}
In the integral we use infinitesimal flat connections vanishing near
the punctures. This is the surface form of \cite[\S3.1]{DS}
multiplied by $2\pi$, with the scale of \cite[\S3.2]{CM2}.

\begin{lemma}\label{lem:surface-space}
The spaces $M_u$ form a real analytic family of compact connected
symplectic manifolds of dimension $2n$.
\end{lemma}

\begin{proof}
No sum $\pi(\pm u\pm u\pm u)$ lies in $2\pi\Z$. A reducible tuple
would be diagonalizable and would violate this condition. In fact
the same obstruction on a common invariant line rules out reducible
complex tuples having the indicated traces.

For clarity, consider the differential of the relation before
division by conjugation. In right translation to the identity the
two variable contributions for $[A,B]$ span
\[
 (1-\Ad_{ABA^{-1}})\mathfrak g
    +(\Ad_A-\Ad_{[A,B]})\mathfrak g .
\]
The perpendicular space consists of vectors fixed by $ABA^{-1}$
and $[A,B]A^{-1}=(ABA^{-1})(AB)^{-1}$, equivalently by $A$ and $B$.
For a conjugacy class factor $C$ the perpendicular space is the
fixed space of $\Ad_C$. In a product the contributions are rotated
by the preceding partial products. A vector perpendicular to the
first contribution is fixed by the first factor, so the preceding
rotation drops out in testing the next contribution. Induction gives
precisely the common infinitesimal centralizer, which is zero.
The analytic implicit function theorem and the free quotient by
$G/\{\pm1\}$ give the assertion on smoothness, the parameter and
the dimension $6g+6-3-3$. Compactness follows from the presentation.

The tangent space in the flat-connection picture is the image of
compactly supported first cohomology in ordinary first cohomology,
with adjoint coefficients. Indeed the infinitesimal restriction to
each end is exact by the conjugacy constraint and can be gauged to
zero there. Stokes' formula and duality between the two cohomologies
give the well-defined nondegenerate pairing
\eqref{eq:marked-form}. Locally one can fix the connection on the
ends and pull back the constant two-form on the affine space of
connections, which proves closedness. Analyticity also follows from
the relative cup product on a finite triangulation with the disks
about the punctures removed. Its matrices depend analytically on
the holonomies, and the spaces of representatives and lifts can
locally be chosen by constant-rank linear algebra.

To prove connectedness, cut into pairs of pants and record the
normalized angles $\arccos(\Tr C/2)/\pi$ on the cutting circles.
For a pair of pants with angles $a,b,c$ in $[0,1]$, a representation
exists precisely for
\[
 |a-b|\le c\le \min(a+b,2-a-b).
\]
It is then unique up to conjugation. Indeed the scalar part of
the product of the first two holonomies is
$\cos(\pi a)\cos(\pi b)-\sin(\pi a)\sin(\pi b)\,v\cdot w$
for unit axes $v,w$. This fixes the dot product when both axes
are needed, and the central cases follow directly. The angle image
is therefore a convex polytope, nonempty since all interior labels
may be $1/2$. Every fiber is connected. Fix a representation on
each pair of pants, then choose an identification of the two
boundary holonomies, with orientation reversed, along each cutting
circle. Each choice ranges over a torsor for a connected centralizer
in $G$. The product of these torsors maps onto the fiber by gluing.
A continuous surjection from a compact space onto a connected
Hausdorff space with connected fibers has connected source.
\end{proof}

\subsection{The two handlebodies}

For either handlebody take a complete system of $g$ compressing
disks disjoint from the tripod, and let $m_a$ denote their oriented
boundaries, based by paths off the interior of $\Delta$. We use the
index of the handlebody on $m_a$ only when needed. Let $L_i(u)$ be
the locus in $M_u$ on which the corresponding $m_a$ all have
holonomy $1$. For the traceless value $u=1/2$ these are the
Heegaard Lagrangians used by Horton \cite[\S3.1]{Horton}, see also
White \cite[\S3.2]{White}. We describe the identifications with the
basepoint retained, including their dependence on $u$.

On either locus we have $C_1C_2C_3=1$. The triple is unique up to
conjugation, and its stabilizer is the center by strictness of the
pants inequalities. Choose it analytically in $u$, for example by
fixing the first axis and choosing the second in a fixed half-plane
by the dot product formula. At $1/2$ take
$(\mathbf i,\mathbf j,-\mathbf k)$ in the quaternions. Fixing this
triple uses up all effective conjugations. The other generators give
\begin{equation}\label{eq:based}
 L_i(u)\simeq G^g,\qquad
 L_0(u)\cap L_1(u)\simeq\Hom(\pi_1 X,G).
\end{equation}
Indeed the meridians kill the relation of the closed surface and
leave the free generators of the handlebody. Imposing the other
disk system adds exactly the Heegaard relations for $X$. The point
where all closed-surface generators are $1$ is denoted by $b=b(u)$.

Each $L_i$ is real analytic and Lagrangian. To see the local
coordinates, the product map on $\mathcal C_u^3$ is a submersion
at the chosen triple, by the differential calculation above. Its
kernel there is exactly tangent to the conjugation orbit. Choose
an analytic three-dimensional slice transverse to this orbit. For
nearby closed-surface matrices the required peripheral product
determines a unique triple in the slice. This gives a chart on
$M_u$ in which the $2g$ closed-surface matrices vary freely. In
coordinates adapted to the given disk system the $g$ meridians
are half of these matrices. In particular the equations $m_a=1$
are jointly submersive. For isotropy, the handlebody representation
can be varied through flat connections fixed at zero in a small
ball at the disk, then joined on the boundary to the fixed
three-puncture connection. The variations extend over the handlebody
as covariantly closed forms. Their pairing in \eqref{eq:marked-form}
vanishes by Stokes' formula. The dimension is $n$.

\subsection{Equations from slides across disks}

The meridian trace is stationary at the identity. We obtain the
missing differentials by attaching each meridian to other loops.
For a word $w$ in $\pi_1\Sigma^\circ$ write $f_w=-\Tr w$, evaluating
the word on the representation. We use the classical value of a
framed link at $A_{\rm sk}=-1$, namely the product of the $f_w$
over its components. This follows from the two-by-two trace identity
and the skein relations. We recall the algebraic identification in
Section~\ref{sec:calculus}.

\begin{lemma}\label{lem:slide}
For each disk and each fixed word $w$ there is a surface skein
$P_{aw}$, independent of the level and the auxiliary color, with
\begin{equation}\label{eq:slide}
 P_{aw}v_i=0,\qquad p_{aw}=f_{m_aw}-f_w
\end{equation}
where $p_{aw}$ is its classical value. For $w=C_1,C_2,C_3$ the
$n$ differentials $dp_{aw}$ form a frame of the conormal bundle
of $L_i$. In particular, with $P$ ranging over these $n$ equations,
\begin{equation}\label{eq:real-slide}
 R=\tfrac12(P+P^*),\qquad B=\frac{P^*-P}{2h},\qquad
 Rv_i=hBv_i,\qquad
 \operatorname{span}\{X_p(x)\}=T_xL_i\quad(x\in L_i).
\end{equation}
Both $R$ and $B$ are finite linear combinations of multicurves
with coefficients analytic at $h=0$.
\end{lemma}

\begin{proof}
Represent $w$ by a ribbon knot in the surface collar, with a short
arc at the basepoint. One may resolve the heights at all
self-intersections of a based diagram arbitrarily. Join the short
arc by a band along the chosen basing path to a copy of the
disk boundary, and form the band sum with orientation giving
$m_aw$. Place this copy, with its disk framing, on the handlebody
side of the knot. The band runs below the rest of the knot, with
its interior above the level of the disk boundary. Use an embedded
path to the disk, and take the disk itself farther into the
handlebody except at its rim. Thus its interior misses both the
band and the original knot as well as the tripod. The framing on
the detour is the one induced by the band and disk. Pushing back
over this disk undoes the detour by framed isotopy in the
handlebody. Both the modified and original ribbons are in the
surface collar, with all crossing information retained. Their
difference has the two properties in \eqref{eq:slide}. For the
empty word one starts with a small contractible ribbon circle.

At $m_a=1$ the terms involving $dw$ cancel and
$dp_{aw}=-\Tr((dm_a)w)$. The traceless parts of the three peripheral
matrices are a basis of $\mathfrak g$ at $u=1/2$ and hence throughout
a smaller $I$. The submersion proved above gives the conormal
assertion. The Hamiltonian fields then span the tangent bundle by
the Lagrangian property. Finally reflection and the original skein
have the same multicurve expansion at $h=0$, since either crossing
can be switched there. Resolving the fixed diagrams gives Laurent
polynomials in $A_{\rm sk}$, so division by $h$ in
\eqref{eq:real-slide} is regular. The state equation follows from
$Pv_i=0$.
\end{proof}

A useful consequence is that every smooth path $\gamma$ in $L_i$
is a trajectory of a time-dependent Hamiltonian of the form
\begin{equation}\label{eq:side-path}
 H(t)=\sum_r a_r(t)R_r,\qquad H_0(t)=\sum_r a_r(t)p_r .
\end{equation}
Here and below a subscript $0$ on an operator symbol denotes its
leading term. Solve for the real coefficients in the tangent frame
\eqref{eq:real-slide} at $\gamma(t)$. The flow preserves all of
$L_i$ and $H_0$ vanishes there. When the path is fixed in the
$G^g$ coordinates of \eqref{eq:based}, the coefficients are analytic
in $u$, uniformly on the time interval. In using several paths
we reparametrize them to be constant near their ends.

\section{A local calculus transported by curve operators}\label{sec:calculus}

We will use one open set of action-angle coordinates. Both
handlebodies can meet the boundary of the regular locus of a given
pants decomposition, and their intersection can lie entirely on
that boundary. The observation that allows us to use just one open
set is an evolution equation for a finite list of observables. Its
right hand side, to each order in $h$, is a polynomial in the same
observables. We solve it microlocally at the \emph{initial} points
of the flow. A second use of the polynomial equation, in a quotient
of bounded matrix sequences, will allow us to account for the full
norm of the state.

\subsection{The classical algebra and the commutator}

In this section a fixed skein is a linear combination of a fixed
finite list of diagrams, with coefficients smooth down to $h=0$.
Parameters such as time and $u$ are allowed. We use the same letter
for a skein and its operator, and denote its classical value by a
lower case letter or by a subscript $0$. For a simple closed curve
$\alpha$ its operator is $T_\alpha$. Each fixed skein is uniformly
bounded in operator norm on compact parameter sets. Indeed resolve
its crossings and delete contractible circles, then use
\eqref{eq:annular} for each component of the resulting multicurves.

We use two facts about the skein algebra of $\Sigma^\circ$.
Multicurves without contractible components, including the empty
multicurve, are a basis. At $A_{\rm sk}=-1$ the classical value
map identifies this algebra over $\C$ with the coordinate ring of
the $\mathrm{SL}_2(\C)$ character variety of $\pi_1\Sigma^\circ$,
before imposing the peripheral traces. See
\cite[\S\S2, 4, 7, 8]{PS}, in particular Theorems 2.8, 7.3 and 8.4
there, and \cite[\S1.1]{Det}. The group is free here. The character
ring is generated by traces of words of lengths at most three in a
finite free generating set. Draw representatives and resolve the
crossings. Taking the simple components that occur, together with
all peripheral and pants circles, gives a finite list
\[
 T_1,\ldots,T_N,\qquad t_a=(T_a)_0 .
\]
We may enlarge this list. Polynomials with real coefficients suffice
for the classical values of real diagrams, by conjugating the
coefficients in the multicurve basis and averaging.

The functions $t_a$ give an analytic embedding on $M_u$ and their
differentials span the cotangent space. Here is a direct verification
of the differential assertion as well as separation. At an
irreducible tuple some two generating holonomies have nonparallel
imaginary parts. The traces of the generators and of pair products
give the scalar parts and the Gram matrix of the imaginary parts.
Use the two selected vectors to build an oriented orthonormal frame,
with third vector proportional to their cross product. Triple traces
supply the scalar triple products and thus all the remaining
coordinates in this frame. This is a local analytic inverse modulo
rotations, and the same construction identifies any two tuples
with equal data. The required traces are all polynomials in $t_a$.

Our correspondence for the commutator is
\begin{equation}\label{eq:comm}
 \left(\frac{\ii}{h}[F,L]\right)_0=\{f,l\}.
\end{equation}
The quotient on the left is a fixed skein by commutativity at
$h=0$. We give the sign calculation, since the sign will determine
the action in the final integral. For simple curves $\alpha,\beta$
in transverse position, orient them and base both at each crossing
in turn. At a positive crossing the difference of the two orders,
multiplied by $\ii/h$, has limiting contribution
\[
 \pi(f_{\alpha\beta}-f_{\alpha\beta^{-1}}),
 \qquad
 \frac{\ii}{h}(A_{\rm sk}-A_{\rm sk}^{-1})\longrightarrow\pi.
\]
A negative crossing gives the negative contribution. To see
additivity, switch crossings one by one, evaluating the rest of
the diagram at $-1$ in each difference.

For the comparison with \eqref{eq:marked-form}, take a collar of
$\alpha$ with coordinates $(x,y)$ oriented by $dx\wedge dy$, with
$x$ increasing along $\alpha$. Denote the holonomy based at a moving
point of $\alpha$ by $U$ and put $U^0=U-\tfrac12(\Tr U)1$. This
is a parallel adjoint section on the circle and extends to the
collar by parallel transport. With parallel transport satisfying
$\dot g=-A(\dot\gamma)g$, differentiating the holonomy gives
\[
 df_\alpha(a)=\int_\alpha\Tr(U^0a).
\]
Consequently $X_{f_\alpha}$ is represented by
$-2\pi U^0\,\rho(y)\,dy$, where $\rho$ has compact support in the
collar and integral one. Indeed the parallel integral against a
covariantly closed variation is the same on every parallel circle.
At a positive crossing with $\beta$ of holonomy $W$ this gives
$-2\pi\Tr(U^0W)=\pi(-\Tr(UW)+\Tr(UW^{-1}))$. This proves
\eqref{eq:comm} for curves, and the derivation rule gives the
general case. In particular if
$U=\cos(\pi p)+\sin(\pi p)Y$, $0<p<1$, then the Hamiltonian
field of $p$ is represented by $-Y\rho(y)\,dy$. Its time $t$
flow changes the gluing across the cut by $\exp(tY)$ in the
positive crossing direction. The speed here will fix the angle
periods.

\begin{lemma}\label{lem:ordered}
For every fixed skein $F$ there are ordered polynomials $Q_d$ in
$N$ noncommuting variables such that for every integer $r\ge1$
\begin{equation}\label{eq:poly}
 F=\sum_{d<r}h^dQ_d(T_1,\ldots,T_N)+O(h^r)
\end{equation}
in operator norm. The leading commutative polynomial represents
$f$ on the character variety. The coefficients are smooth functions
of any auxiliary parameters in $F$. In particular this applies to
$(\ii/h)[H,T_a]$ with $H$ a fixed skein.
\end{lemma}

\begin{proof}
Choose a polynomial for the classical value and lift each monomial
in some order. The difference is zero at $h=0$ in the multicurve
basis. Divide its coefficients by $h$ and repeat for the resulting
fixed skein. At each step one can make the polynomial choices on
the finite list of basis elements involved and use linearity for
varying parameters. The boundedness of the last fixed skein gives
the estimate, also after any fixed number of differentiations in
the continuous coefficients.
\end{proof}

\subsection{An initial chart and a fixed parity lattice}

Take the closed surface of genus $g+2$ obtained by attaching a pair
of pants to the three boundary circles. Choose a pants decomposition
with a planar ribbon graph as dual graph, the added pants
corresponding to a distinguished vertex with three distinct incident
edges. For example start with a planar theta graph and insert in an
edge two vertices joined by a double edge, repeating this operation
$g$ times. Keep an original vertex distinguished, with connected
complement. The complement of its pants has the required topological
type, so we may identify it with the surface obtained by deleting
the three disks. No compatibility with the Heegaard disk systems
is required.

Use the trivalent basis of the closed surface and fix the colors
on the three incident edges to be $j$. By colored splitting,
identifying the extra one-dimensional factor once for all vectors
gives an orthonormal basis $(e_c)$ of $V$ indexed by the remaining
$n$ colors $c$. A curve $\alpha$ in $\Sigma^\circ$ may be drawn off
the added pants, and its operator preserves the summand. Choose an
open box $P$ about $(1/2,\ldots,1/2)$ such that $\overline P\times I$
is contained in the strict pants region with the three specified
angles equal to $u$. We record the precise local input from
Detcherry \cite[Theorems 1.4 and 1.5]{Det}, in the planar form of
\cite[Theorem 3.1]{DetPair}. In the interior just specified,
\begin{equation}\label{eq:bands}
 T_\alpha e_c=\sum_\ell F^\alpha_\ell(hc,u,h)e_{c+\ell}.
\end{equation}
There are only finitely many shifts for each curve, bounded on
each edge by its intersection number with that pants circle.
In particular all three omitted shifts are zero. The functions
are smooth down to $h=0$ on compact subsets, their leading
coefficients are real analytic in $(p,u)$ with values in $\C$, and
\begin{equation}\label{eq:midpoint}
 F^\alpha_\ell(p,u,h)
    =F^\alpha_\ell(p+h\ell/2,u,0)+O(h^2).
\end{equation}
The last identity is the Fourier coefficient of the first-order
formula in those references. To compare crossing conventions, the
diagrams in \cite[Figure 1]{Det} and \cite[Figure 2]{CM1} interchange the
two smoothing coefficients for the same displayed crossing.
Passing to the conjugate matrices interchanges them, since
$\overline{A_{\rm sk}}=A_{\rm sk}^{-1}$. It preserves
\eqref{eq:midpoint} coefficient by coefficient. We use the matrices
in the convention of \eqref{eq:comm}.

There are two reasons for using the closed-surface version. The
planar ribbon graph eliminates the coloring-dependent signs in
\eqref{eq:bands}. Also $u$ occurs as three of the ordinary action
variables, so the formula and its expansion hold uniformly as $j$
varies. In particular we use no hypothesis of a fixed rational
boundary angle. The smooth expansion and real analyticity needed
here can also be read directly from the fusion calculation in
\cite[\S2]{Det}. For a fixed curve there are finitely many steps.
In the normalized coefficients the sine factors and their ratios,
the exponential factors, and the square roots with positive real
arguments at the interior values have analytic germs there. All
bounded shifts of the colors stay strictly inside for small $h$.

Let $\Lambda\subset\Z^n$ consist of the integral edge vectors whose
sum at every vertex is even, setting the three omitted entries to
zero and counting incidences with multiplicity. For odd $j$ the
allowed labels, subject to the inequalities, are
$\mathbf1+\Lambda$. Put
\[
 \Gamma=\{t\in\R^n:\ell\cdot t\in2\pi\Z\ \text{for all }\ell\in\Lambda\},
 \qquad \mathbb T=\R^n/\Gamma .
\]
Use the flat complex line on $\mathbb T$ whose sections satisfy
$w(q+t)=e^{\ii\mathbf1\cdot t}w(q)$ for $t\in\Gamma$. The multiplier
takes values in $\{\pm1\}$ since $2\Z^n\subset\Lambda$. We use
Lebesgue measure $dq$, and write $\mathcal H$ for the corresponding
$L^2$ space. The isometry
\begin{equation}\label{eq:initial-chart}
 J:V\longrightarrow\mathcal H,\qquad
 Je_c=\vol(\mathbb T)^{-1/2} e^{\ii c\cdot q}
\end{equation}
keeps the frequency equal to $c$ in every flat trivialization. The
projection $\Pi=JJ^*$ is the identity, up to $O(h^\infty)$, after
a semiclassical cutoff in $\mathbb T\times P$ on either side.
Indeed it includes every mode with $hc\in P$. In the ordering with
momentum operators on the right this proves the assertion for a
cutoff on the left of $\Pi$. For an input frequency
in a compact subbox a missing output frequency requires a jump
$\gtrsim h^{-1}$. Summing the rapidly decreasing matrix entries in
rows and columns gives the estimate. The other side follows by
adjunction.

We use coordinates $(q,p)$ and the form $\sum dp_a\wedge dq_a$.
A term $e^{\ii\ell\cdot q}F^\alpha_\ell(hD_q,u,h)$, with
$D_q=-\ii\partial_q$, has precisely the matrix entries in
\eqref{eq:bands} on interior modes. Insert a smooth momentum cutoff
supported in $P$ to define the multiplier globally. On any smaller
box where this cutoff is one the finite sum thus gives the full local
pseudodifferential symbol of $JT_\alpha J^*$. Finite bandwidth
also controls the output side. Its principal symbol is
\[
 \sigma_\alpha(q,p,u)
     =\sum_\ell e^{\ii\ell\cdot q}F^\alpha_\ell(p,u,0).
\]
In Weyl ordering a shift $\ell$ samples the multiplier at the
midpoint of the input and output momenta. Thus \eqref{eq:midpoint}
gives zero coefficient of $h$ in that ordering.

\begin{lemma}\label{lem:initial}
There is a real analytic symplectic parametrization
$\iota_u:\mathbb T\times P\to M_u$ of the indicated pants region,
analytic also in $u$, such that $\sigma_\alpha=f_\alpha\circ\iota_u$
for every simple curve.
\end{lemma}

\begin{proof}
This is the trace description of the principal symbol in
\cite{Det,DetPair} with fixed external angles. We verify the
identification to keep track of both the quotient torus and the
symplectic sign.

At each $(q,p,u)$ the principal symbols define a character of the
skein algebra at $-1$, by composition and the skein relations.
Equality of principal symbols follows from equality of the
operators, for example by testing in a coordinate ball on normalized
wave packets concentrated at $(q,p)$ with width $\sqrt h$ in both
variables, along any allowed sequence tending to $u$. Such sequences
exist for every $u\in I$. Simple curve values are real by
self-adjointness, hence all word traces are real by resolution at
$-1$. The pants circle values are $-2\cos(\pi p_a)$, and the
peripheral values are $-2\cos(\pi u)$, by \eqref{eq:annular}.

Here is a useful criterion for the complex character so obtained
to be compact. Suppose two group elements $U,W$ have traces, and
product trace, equal to those of a noncommuting pair in $G$ with
$U$ noncentral. After diagonalizing $U$ the two diagonal entries of
$W$ are fixed by $\Tr W$ and $\Tr(UW)$. The product of its
off-diagonal entries is fixed by the determinant and is nonzero
by comparison with the compact pair. Diagonal conjugation therefore
matches $W$ to that pair as well. Now $1,U,W,UW$ are a real basis
of the quaternions, since the two axes and their cross product span
the imaginary part. They are a complex basis of the full matrix
algebra. The trace pairing on this basis is real and nondegenerate.
If all word traces are real, every word matrix pairs really with
the basis, so its quaternion coordinates are real. Determinant one
then places it in $G$.

Every pair of pants in the strict region furnishes such a pair.
We obtain a map $\iota_u$ to $M_u$, real analytic by the trace
coordinates above. By \eqref{eq:comm} and the principal commutator
formula for $hD_q,q$, the map is Poisson on the $t_a$, hence on
all functions since their differentials span. A Poisson map to a
symplectic manifold has surjective differential, and here the two
dimensions coincide. Thus $\iota_u$ is locally symplectic.

It intertwines translation in $q_a$ with the flow of the corresponding
pants angle $p_a$. At fixed $p$ those flows are transitive on the
gluing parameters. Indeed they act on the individual centralizer
circles with parameter of period $2\pi$ by the collar calculation
following \eqref{eq:comm}. The only further identifications are by
the stabilizers $\{\pm1\}$ on the individual pants, since the
pants representations are irreducible. The resulting period lattice
is generated by $2\pi\Z^n$ and $\pi$ times each vertex incidence
vector on the interior edges. This is exactly $\Gamma$, as follows
by taking the annihilator of the parity equations over $\mathbb F_2$.
The map on the angle torus is consequently one-to-one and onto
the whole fiber. This proves the lemma.
\end{proof}

\subsection{One-sided estimates}

We describe the precision used below. A classical symbol is a
smooth function with an asymptotic expansion in nonnegative integer
powers of $h$, in all smooth seminorms on compact sets. The
coefficients in this proof are smooth in the continuous parameters,
including $u$. The symbol may always be realized to all orders by
smooth asymptotic summation, with cutoffs in a prescribed neighborhood
of the coefficient supports. Estimates on actual operators and
vectors are uniform for the allowed $(k,j)$ with $u\in I$.
The notation $O(h^\infty)$ means $O(h^r)$ for every $r$, in
operator norm or Hilbert norm unless otherwise indicated.

Suppose $J'$ is an isometry into $\mathcal H$ with $J'J'^*=\Pi$,
and $L$ is a uniformly bounded operator on $V$. We say it has a
\emph{local full symbol} on an open subset $\Omega$ of
$\mathbb T\times P$ in the chart $J'$ if there is a classical
symbol there with the following property. Given
$\Omega_0\Subset\Omega$, cut off the symbol smoothly to a
compactly supported symbol equal to it near $\overline{\Omega_0}$
and quantize it to obtain $L^{\rm mod}$. For every order-zero
pseudodifferential cutoff $C$ supported in $\Omega_0$ we require
\begin{equation}\label{eq:onesided}
 \|(J'LJ'^*-L^{\rm mod})C\|+
 \|C(J'LJ'^*-L^{\rm mod})\|=O(h^\infty).
\end{equation}
At finite order $r$, a symbol through degree $r-1$ is used and
the error is $O(h^r)$. These estimates are uniform on bounded
families of cutoff symbols with support in a fixed compact set.
We will also use them after local changes of coordinates.
The two estimates in \eqref{eq:onesided} ensure that a cutoff at
one end of a product suffices, even if the vector at the other
end is known only to be bounded.

We recall the local calculation behind this terminology. In flat
coordinates we can use
\[
 \operatorname{Op}_h(a)w(q)=(2\pi h)^{-n}
    \iint e^{\ii(q-y)\cdot p/h}a(q,p)w(y)\,dy\,dp .
\]
For symbols compactly supported in phase space the kernel is
$O_N(h^{-n}(1+|q-y|/h)^{-N})$ by integration by parts. This gives
uniform bounds by the integral test in both variables. Taylor
expansion in the product kernel gives the symbol
\[
 a\mathbin{\#}b\sim
 \sum_\nu \frac{(h/\ii)^{|\nu|}}{\nu!}
        (\partial_p^\nu a)(\partial_q^\nu b).
\]
Indeed after Fourier transformation in the relative base variable
one expands the shifted momentum $p+h\xi$ and integrates the Taylor
remainder against a rapidly decreasing Fourier transform. This
gives the bounds after any fixed number of symbol derivatives.
The same computation gives the adjoint expansion. A cutoff equal
to one near the symbol support of a second cutoff can therefore be
inserted next to it with error $O(h^\infty)$. These facts apply to
the flat torus line by working on coordinate balls, since away
from the diagonal the kernel is rapidly decreasing. They give the
usual product and adjoint rules for \eqref{eq:onesided}, by inserting
successively slightly larger cutoffs. Ellipticity at a point gives
a local inverse to all orders by first inverting the principal
symbol and then canceling each successive coefficient of the
error. We use these rules also for matrices of fixed size.

\subsection{Transport of the observables}

Let $H(s)$ be a self-adjoint fixed skein depending smoothly on
$s$ in a compact time interval starting at zero. Write
\[
 \ii h\,\partial_s U(s)=H(s)U(s),\qquad U(0)=1,
 \qquad
 \partial_s\phi_s=X_{H_0(s)}\circ\phi_s,\qquad \phi_0=1.
\]
We allow finite concatenations of such evolutions, including the
inverse given by the reversed negative Hamiltonian.

\begin{proposition}\label{prop:transport}
For every fixed skein $F$, the operator $U(s)^*FU(s)$ has a
local full symbol in the chart $J$ throughout $\mathbb T\times P$,
with
\begin{equation}\label{eq:egorov}
 \sigma_0\big(JU(s)^*FU(s)J^*\big)=f\circ\phi_s\circ\iota_u .
\end{equation}
All estimates are uniform in time and on compact sets of smooth
external parameters. The trajectory between its two endpoints
may leave the pants region.
\end{proposition}

\begin{proof}
It suffices to treat the finite list $T_a$, by
Lemma~\ref{lem:ordered} and the product rule. Put
$Y_a=JU(s)^*T_aU(s)J^*$. Differentiating, then using
\eqref{eq:poly} on $(\ii/h)[H(s),T_a]$, gives in global operator
norm
\begin{equation}\label{eq:matrix-ode}
 \partial_sY_a=\sum_{d<r}h^dQ_{ad}(s,Y)+O(h^r).
\end{equation}
The constant monomial on the right stands for $\Pi$. This is an
ordinary differential system with uniformly bounded coefficients
and unknowns. In particular there is no $h^{-1}$ left on the
right.

First solve the symbol equation obtained by using $\#$ in this
system and putting $1$ for $\Pi$. The leading solution at each
initial point $y$ is
\[
 y_{a0}(s,y)=t_a(\phi_s(\iota_u(y))).
\]
Indeed the ordinary polynomial differential system has this
solution by \eqref{eq:comm}, and its initial value is given by
Lemma~\ref{lem:initial}. The solution exists for the whole time
interval by compactness of the surface space. At degree $d>0$
the only occurrences of the degree $d$ unknown come from the
linearization of the leading commutative polynomial at this
solution. Derivatives from symbol products cost at least one
power of $h$. Thus each step is a linear inhomogeneous equation
at the same initial point, with initial coefficients supplied by
\eqref{eq:bands}. All solutions have smooth parameter dependence.

To justify the formal solution let $A_a$ be bounded models for it
through degree $r-1$, cut off beyond a relatively compact open
set on which the estimates are desired. They solve
\eqref{eq:matrix-ode} with $Y$ replaced by $A$ up to $O(h^r)$
after right multiplication by any interior cutoff $C$. Here we
use the estimate for $\Pi$ after \eqref{eq:initial-chart}. Put
$E_a=Y_a-A_a$. For a monomial in the difference of the two
right hand sides, telescope from one end so that all factors to
the right of an $E_b$ are model factors. After multiplying by $C$
each term is
\[
 D_{\rm left} E_b D C
  =D_{\rm left}E_b C D
    +hD_{\rm left}E_b D_1+O(h^\infty).
\]
All left factors are uniformly bounded, $D$ is a product of
models, and $D_1$ is a bounded family of pseudodifferential
cutoffs supported in a slightly larger interior open set. In
fact $D_1$ is the commutator $[D,C]/h$ localized there, by
symbol multiplication. The initial error times $C$ is $O(h^r)$.

For completeness, suppose that for every such larger cutoff
$C'$ we already have $\max_b\|E_b(s)C'\|=O(h^d)$, uniformly
on bounded symbol families. This holds for $d=0$ globally. Set
$e_C(s)=\max_a\|E_a(s)C\|$. The integral equation gives
\[
 e_C(s)\le C_1(h^r+h^{d+1})+
                       C_2\int_0^s e_C(t)\,dt .
\]
The constants can be chosen uniformly for the indicated families,
since the families of $D_1$ obtained from them are bounded as well.
Gronwall's inequality gives order $\min(d+1,r)$ on the smaller
set. Choosing $r$ nested neighborhoods proves the desired right
estimate. Taking adjoints supplies the left estimate. In detail,
the $Y_a$ are self-adjoint, and the local symbols of $A_a$ and
$A_a^*$ agree through degree $r-1$, as is seen by multiplying
the right estimate and its adjoint by cutoffs on both sides and
using uniqueness of the localized symbol. This proves
\eqref{eq:onesided}. The argument uses no estimates on the symbols
of $T_a$ at intermediate points of the trajectory.
\end{proof}

For a product $V'$ of the evolutions in the proposition, write
$\phi_{V'}$ for the corresponding product of flows. We use
$JV'^*$ as a chart with parametrization $\phi_{V'}\circ\iota_u$.
In particular $V'' F V''{}^*$ has a full symbol in this chart,
with principal value $f\circ\phi_{V''}^{-1}\circ\phi_{V'}\circ\iota_u$,
by applying the proposition to $V''{}^*V'$. If the coefficients
of the classical Hamiltonians are real analytic in $u$, with a
common local complex neighborhood on compact time intervals,
these parametrizations are analytic in the initial point and $u$.
This follows by solving the analytic ordinary differential equation
by Picard iteration on short intervals in complex neighborhoods
and composing a finite number of the solutions. Smooth time
dependence suffices. The Hamiltonian fields of the $t_a$ are
analytic by \eqref{eq:marked-form} and the trace charts.

\subsection{Spectral functions and global limits}

\begin{lemma}\label{lem:spectral-calculus}
Let $L$ be a uniformly bounded self-adjoint family with local
full symbol in a chart $J'$. Then for a smooth function $\eta$
on a neighborhood of a common spectral interval, $\eta(L)$ has
a local full symbol with principal term $\eta(l_0)$. Where $\eta$
is constant on a neighborhood of the principal values the full
symbol equals that constant. A uniformly positive family with
such a symbol has a local full symbol for its inverse, with
principal term $1/l_0$.
\end{lemma}

\begin{proof}
For the inverse, choose a model inverse near the cutoff and use
\eqref{eq:onesided} to multiply by the true operator. More precisely,
if $D$ is the local parametrix, then
$(J'LJ'^*)\Pi DC=C+O(h^\infty)$. Multiply by
$J'L^{-1}J'^*$ and use $\Pi DC=DC+O(h^\infty)$.
The adjoint gives the other estimate. The principal lower bound
follows by testing the operator on localized normalized wave packets.

For the smooth functional calculus extend $\eta$ compactly and use
the same argument on $z-L$, with $z$ in a compact set off the real
axis, allowing $|\operatorname{Im}z|$ to tend to zero. At each
finite order $r$ the inverse-symbol recursion starts with
$(z-l_0)^{-1}$. It gives finitely many powers of $(z-l_0)^{-1}$
times smooth coefficients. The product remainders in a fixed finite
number of seminorms thus cost at most a fixed power of
$|\operatorname{Im}z|^{-1}$, and the true resolvent costs one more
power. Integrate against
$-\pi^{-1}\partial_{\bar z}\widetilde\eta(z)\,d\Re z\,d\Im z$,
using a compactly supported almost analytic extension vanishing
to sufficiently high order under $\partial_{\bar z}$. The scalar
Cauchy formula and the spectral theorem identify the integral with
$\eta(L)$, and the error is $O(h^r)$. At degree zero this gives
$\eta(l_0)$. At positive degrees every denominator has power at
least two, so only derivatives of $\eta$ occur. This proves the
assertion on constant regions.
\end{proof}

We will also need a global statement retaining no lower order
terms. Fix a sequence $k\to\infty$ with $u=j/k\to u_*\in I$ and
form the unital $C^*$-algebra
\[
 \mathcal B=
 \prod\nolimits^{\rm bdd}\operatorname{End}(V_{k,j})
  \ \big/\ \{(D_{k,j}):\|D_{k,j}\|\longrightarrow0\}.
\]
Write $\mathcal A\subset\mathcal B$ for the closed unital algebra
generated by the classes of the $T_a$. It is a commutative
$C^*$-algebra by self-adjointness and \eqref{eq:comm}.

\begin{lemma}\label{lem:global-limit}
Every character of $\mathcal A$ determines an
$\mathrm{SL}_2(\C)$ character of $\pi_1\Sigma^\circ$ with real
word traces and peripheral traces $2\cos(\pi u_*)$. The classes
of $U^*T_aU$ from Proposition~\ref{prop:transport} belong to
$\mathcal A$. At a character represented by $x\in M_{u_*}$ their
values are $t_a(\phi_U(x))$. The corresponding assertions hold
for fixed skeins, products and continuous spectral functions of
self-adjoint operators so obtained.
\end{lemma}

\begin{proof}
The fixed diagrams give a homomorphism of the skein algebra at
$-1$ into $\mathcal A$, by the operator bounds and
\eqref{eq:poly}. Composing with a character gives a complex
character of the surface group as above. Resolution in the
self-adjoint simple curves at $-1$ gives real word traces and
\eqref{eq:annular} gives the prescribed peripheral values.

Before applying $J$, the equation \eqref{eq:matrix-ode} holds on
the original quantum spaces with constant monomial $1$. At order
zero it gives a uniform time Lipschitz bound on the conjugated
generators. Hence their integral equation passes to $\mathcal B$
by uniformly approximating the integrals by Riemann sums. Its
coefficients are the degree-zero polynomials at $u_*$. The
solution stays in $\mathcal A$ by Picard iteration there and
uniqueness in $\mathcal B$. The intervals of iteration can be
chosen uniformly short since the solution in $\mathcal B$ is
bounded. At a compact character the resulting scalar equations
have the indicated solution by \eqref{eq:comm}. The final assertion
follows from \eqref{eq:poly} and continuous functional calculus.
\end{proof}

\section{The two handlebody states}\label{sec:states}

The equations of Lemma~\ref{lem:slide} determine a local wave
up to a scalar. If we solved them independently in each chart and
on each side, every scalar could carry an unknown oscillation.
Instead we solve the equations once, at $b$ on the first side.
The mapping cylinders determine the wave on the second side at
the same point. A transport along either handlebody then involves
only a bounded order-zero equation.

\subsection{Coordinates at the common point}

Fix a point $y$ of $\mathbb T\times P$. There is a finite product
$U_*$ of evolutions generated by real linear combinations of simple
curves with
\[
 \kappa_u=\phi_{U_*}\circ\iota_u,\qquad \kappa_u(y)=b(u).
\]
To prove this at $u=1/2$, the orbits of the simple curve flows
are open. At every point we can choose $2n$ of the $X_{t_a}$
forming a basis and the endpoint map for their successive short
flows has invertible time derivative matrix there. Connectedness
of $M_u$ implies there is one orbit. Having found a product for
$u=1/2$, append $2n$ short flows with invertible endpoint
derivative at $b(1/2)$. The analytic implicit function theorem
chooses their times analytically in $u$, zero at $1/2$. We use
fixed time intervals with these times as coefficients of the
Hamiltonians.

Thus $J U_*^*$ is a chart at $b$. Locally translate $y$ to
$(0,0)$ and make a linear symplectic change so that both tangent
spaces to $\kappa_u^{-1}L_i$ at $y$ are transverse to the vertical
space. Indeed the planes transverse to either one form an open
dense set in the Lagrangian Grassmannian. Make the choice at
$1/2$ and shrink $I$. On a smaller neighborhood the two Lagrangians
in these coordinates are
\begin{equation}\label{eq:b-graphs}
 p=d_q S_i(q,u),\qquad S_i(0,u)=0,\qquad d_q S_i(0,u)=0 .
\end{equation}
They are analytic graphs of closed one-forms, so integration on
radial segments gives analytic $S_i$.

We specify how we use these coordinate changes. In a flat
trivialization we act on Lebesgue half-densities, suppressing
$|dq|^{1/2}$ in the notation. Translations in position and
multiplication by a linear phase implement translations in phase
space. Linear symplectic transformations can be implemented by
linear substitutions with the positive half-Jacobian, multiplication
by real quadratic phases $e^{\ii Q(q)/h}$, and partial Fourier
transforms with kernels
\[
              (2\pi h)^{-d/2}\exp(\mp\ii x\cdot\xi/h)
\]
in $d$ variables. The conjugation rule for Weyl symbols under these
linear transformations follows by substitution in the kernel with
symbol at $(q+y)/2$ and Fourier inversion. One may first localize
inside a coordinate ball, extend to Euclidean space, and use
slightly smaller cutoffs after the transformation. The choice of
extension has error $O(h^\infty)$ there by the same conjugation
rule. We use the same transformation on both arguments of each
pairing. We continue to write $J U_*^*$ and $\kappa_u$ in the
changed coordinates when the center is understood.

Equality of two vectors locally means equality modulo
$O(h^\infty)$ in $L^2$ after every cutoff supported in a
sufficiently small phase space neighborhood. A wave
$e^{\ii S/h}a$ in such an equality can be cut off smoothly in
the base beyond that neighborhood. When applying a local full
symbol to it, the result is a wave with the same phase, and the
leading amplitude is obtained by multiplying by the principal
symbol at $(q,dS)$. Indeed the kernel phase after removing $S(q)$
is $(q-y)\cdot p+S(y)-S(q)$, with a unique stationary point
$(y,p)=(q,dS(q))$, nonsingular Hessian of signature zero and
absolute determinant one. Nonstationary terms are rapidly decreasing.
This also shows that a cutoff constant near a piece of the graph
acts there by that constant to every order.

\subsection{Local propagation with a fixed center}

We record the propagation argument because some of the generators
used later are given only by their local calculus. Let $J'$ be a
transported chart as above, centered at the origin after local
coordinate changes.

\begin{lemma}\label{lem:center-evolution}
Suppose $K_s$ is a uniformly bounded self-adjoint family on $V$
with a local full symbol in $J'$ on a fixed neighborhood for
$0\le s\le1$. Assume the model symbols depend smoothly on $s$
and the principal Hamiltonian $k_s$ fixes the origin, that is,
$dk_s(0)=0$ for all $s$. The evolution $\ii h\dot w=K_sw$ carries
a local wave on a Lagrangian through the origin to one on its
Hamiltonian image. Whenever the initial and final projections
are transverse, the new wave has a classical amplitude and its
phase at the center increases by
\begin{equation}\label{eq:center-action}
                         -\int_0^1 k_s(0)\,ds .
\end{equation}
A nonzero leading amplitude at the center remains nonzero. The
output near the center depends, modulo $O(h^\infty)$, only on the
input there, for bounded global inputs.

For $\dot w=D_sw$ with $D_s$ uniformly bounded and having a smooth
local full symbol, the local evolution is pseudodifferential with
principal term $\exp(\int_0^1 d_{s,0}\,ds)$, where $d_{s,0}$ is the
principal symbol of $D_s$.
\end{lemma}

\begin{proof}
First work in the original torus chart. The actual generator on
$\mathcal H$ can be taken to be $J'K_sJ'^*$, extending the
evolution by the identity on the orthogonal complement of the
range. Choose a self-adjoint pseudodifferential model $\widehat K_s$
with the same full symbol near the center by cutting off and
symmetrizing. A sufficiently small compact neighborhood has its
flow tube inside the region of agreement for the entire time
interval, since the origin is fixed.

Here are details of localization for this model. Denote its
propagator by $\widehat U(s,t)$. For a cutoff $C$ inside the
initial neighborhood, construct $C_s$ by solving
\[
 \partial_s C_s+(\ii/h)[\widehat K_s,C_s]=O(h^\infty),
 \qquad C_0=C
\]
in symbols. The leading transport operator is
$\partial_s+X_{k_s}$. At each successive order the source is a
differential expression in lower order coefficients, supported
in the transported support. Integration along the flow and
asymptotic summation give models supported in an arbitrarily
small neighborhood of the tube. Differentiating
$\widehat U(s,0)^* C_s\widehat U(s,0)$ gives
$\widehat U(s,0)C=C_s\widehat U(s,0)+O(h^\infty)$.
By the right estimate in \eqref{eq:onesided},
\[
 (J'K_sJ'^*-\widehat K_s)\widehat U(s,0)C=O(h^\infty).
\]
Duhamel's formula and unitarity show that the two propagators
applied to $C$ agree to all orders. The factor $h^{-1}$ in
Duhamel's formula costs just one power. Run the same construction
backwards and take adjoints. It follows that a final cutoff near
the center can use the model on arbitrary bounded inputs and can
discard their parts away from the inverse tube. In particular
conjugation by the actual propagator in this neighborhood pulls
principal symbols back by the model flow. This follows by the
same cutoff transport applied to a localized observable, inserting
larger cutoffs on either side.

It remains to propagate a model wave. While its graph stays
transverse, the Hamiltonian image is described by the solution of
\[
 \partial_s S+k_s(q,d_qS)=0
\]
with the given initial phase. Locally this is constructed along
the Hamiltonian trajectories by integrating $p\cdot\dot q-k_s$.
Pulling the derivative of this integral back to the initial graph
gives the difference of the endpoint forms $p\,dq$, by Hamilton's
equations. Thus it supplies the required generating function.
Along the constant central trajectory the integral gives
\eqref{eq:center-action}. Substitute $e^{\ii S/h}a$ in the model
equation, using the kernel calculation after \eqref{eq:b-graphs}.
After the leading cancellation and division by $\ii h$, the
transport operator on the first amplitude is
\[
 \partial_s+\partial_p k_s(q,d_qS)\cdot\partial_q+b_s(q)
\]
for a smooth scalar $b_s$. The first-order derivative on $a$
comes from the term linear in $p-d_qS$ in the kernel. At each
higher degree the same operator has a source determined by lower
degrees. Ordinary integration along characteristics solves all
these equations and transports nonvanishing of the first
coefficient. Starting with a compactly supported piece of the
graph, the symbols can be supported close to its transport. Outside
the graph neighborhood integration by parts in the kernel gives
$O(h^\infty)$. The resulting approximate solution is valid for the
model by Duhamel's formula.

Divide time into finitely many intervals on each of which the
transported germ has a transverse linear projection. At an overlap,
a linear change of symplectic coordinates writes the same wave as
a graph in the new projection. For a partial Fourier transform the
critical equations specify the transformed graph and their
Jacobian is nonsingular precisely for a transverse projection.
The stationary phase factor in $d$ integration variables cancels
$(2\pi h)^{-d/2}$, leaving a nonzero multiple of the leading
amplitude and an integer-power expansion. For two vertical planes
with common directions, choose linear bases adapted to their
intersection. In the quotient of its symplectic orthogonal by
the intersection, the two remaining planes are transverse and
one exchanges their coordinates and momenta, up to quadratic
shears and linear substitutions. This reduces the comparison to
the indicated partial transform. All changes during propagation
are linear at the centered origin, so none changes the value of
the phase there.

For the bounded equation, solve $\dot A_s=D_s A_s$ locally by
symbol multiplication, starting with a cutoff. The degree-zero
solution is the cutoff times the stated exponential. Higher
coefficients solve inhomogeneous scalar equations and stay
supported on the original support. Upon substitution, the right
estimate of \eqref{eq:onesided} controls the error in the true
equation. The propagator is bounded by
$\exp(\int\|D_s\|\,ds)$, so Duhamel's formula again applies.
The backward adjoint equation gives the estimate with an output
cutoff. This proves both assertions, uniformly for compact
parameters after reducing the neighborhoods as necessary.
\end{proof}

\subsection{Only one undetermined scalar}

\begin{lemma}\label{lem:first-state}
In the centered chart of \eqref{eq:b-graphs} one has locally
\begin{equation}\label{eq:scalar}
 J U_*^*v_0=c_{k,j}\,e^{\ii S_0(q,u)/h}\,a_0(q,u,h)
                +O(h^\infty),
 \qquad a_0(0,u,h)=1,\qquad |c_{k,j}|=O(1).
\end{equation}
The amplitude is classical, with smooth coefficients in $u$
and with nonzero leading term near the center.
\end{lemma}

\begin{proof}
We include the regularity argument to make explicit what is
required of a solution of the disk equations. After localization
multiply the state by $e^{-\ii S_0/h}$, and call the resulting
bounded vector $W$. The equations $P_{aw}v_0=0$ in
\eqref{eq:slide} for the three peripheral words become a column
of local pseudodifferential equations on $W$. This follows from
\eqref{eq:onesided} and Proposition~\ref{prop:transport}. Conjugating
by the phase translates the momenta in the principal symbols
by $d_qS_0$, as is seen by writing
$S_0(y)-S_0(q)$ as $(y-q)$ times the average gradient along the
segment. The new principal column vanishes on $p=0$ and has
independent differentials there. It therefore has the form
$M(q,p,u)p$ with $M$ invertible near the center, by integrating
the derivative in $p$ along radial lines.

Multiply on the left by a matrix parametrix with principal symbol
$M^{-1}$. Subtracting the operators $hD_{q_a}$ leaves symbols
divisible by $h$. We obtain
\begin{equation}\label{eq:flat-equations}
 hD_{q_a}W=hB_a W+O(h^\infty),\qquad 1\le a\le n,
\end{equation}
microlocally, where the $B_a$ are classical operators of order
zero. The notation $B_a$ here refers to the flattened equations.
On a compact subset of this neighborhood off the zero section
one of the equations is elliptic locally, so all cutoffs there
applied to $W$ are $O(h^\infty)$.

Choose a momentum cutoff equal to one around zero and supported
in the coordinate neighborhood over a smaller base ball. Write
$w$ for the result of applying this cutoff to $W$ on the smaller
ball, using a base cutoff on a larger ball if necessary.
Then $w$ represents the same local vector near the zero section.
We claim that $w$ is uniformly bounded in every ordinary
$C^m$ norm on a still smaller ball. First, for any interior
pseudodifferential cutoff $C$, the norms
$\|C D_q^\nu W\|_{L^2}$ are bounded for each multi-index $\nu$.
Induct on $|\nu|$. For a final derivative $D_{q_a}$ replace
$D_{q_a}W$ by $B_aW$ in \eqref{eq:flat-equations}. This costs
only finitely many powers of $h^{-1}$ on a rapidly decreasing
error, since the preceding localized derivatives can be written
as $h^{-|\nu|+1}$ times operators with bounded compact symbols.
Commute the remaining ordinary derivatives past $B_a$. All
iterated commutators are order zero, since commuting with
$D_{q_b}$ differentiates a symbol in $q_b$. Each resulting term
is bounded by the induction hypothesis with a slightly larger
cutoff, using pseudolocality. This gives all ordinary Sobolev
bounds on $w$ and hence the claim by Sobolev embedding. This
argument also permits ordinary differentiation of localized
rapid errors at the cost of finitely many powers of $h^{-1}$.

On the smaller ball we may now replace $W$ by $w$ in the right
side of the localized equations. The difference where the
momentum cutoff changes is rapidly decreasing by ellipticity.
In the ordering with momenta on the right, Taylor expansion of
each $B_a$ at $p=0$ gives, for every $m,r$,
\begin{equation}\label{eq:ordinary-system}
 \partial_{q_a} w=b_a(q,u)w+
   \sum_{d=1}^{r-1}h^d B_{ad}(q,u,\partial_q)w+O_{C^m}(h^r),
\end{equation}
where each $B_{ad}$ is a differential operator of finite order.
Indeed the Taylor factors $p^\nu$ act as $h^{|\nu|}D_q^\nu$,
and the remainder is bounded using the uniform ordinary Sobolev
norms just obtained. One can localize the Taylor polynomials in
momentum as well, since the Fourier tail of a compactly supported
family bounded in all ordinary Sobolev norms is rapidly decreasing
at frequencies $\gtrsim h^{-1}$.

Set $c_{k,j}=w(0)$. On the ray $tq$, $0\le t\le1$, contract
\eqref{eq:ordinary-system} with $q$. The degree-zero homogeneous
solution with initial value one is
\[
 a_{00}(tq,u)=
   \exp\left(\int_0^t\sum_a q_a b_a(sq,u)\,ds\right).
\]
This gives $w(q)=c_{k,j}a_{00}(q,u)+O_{C^m}(h)$ for every $m$.
Inductively use the previously obtained terms in the positive
powers on the right, with sufficiently many extra derivatives.
Solve the same radial inhomogeneous equation with zero initial
value at each new degree. The integral formula can be differentiated
in $q$ any fixed number of times, so the new error gains a power
in every $C^m$ norm. All coefficients are smooth in the continuous
parameters, and the higher ones vanish at $q=0$. Smooth asymptotic
summation gives the claimed amplitude with the prescribed value.
This proof used only a bound on $c_{k,j}$ and never divided by it.
\end{proof}

\subsection{Twists at the common point}

For any twist in the word relating the two handlebodies, the curve
$\alpha$ is supported off the disk. Thus $f_\alpha(b)=-2$ and
$df_\alpha(b)=0$, since its holonomy is the identity. The function
\[
 F(z)=\frac{1}{2\pi}\arccos(-z/2)^2
\]
is real analytic at $-2$, as follows by inverting the power series
of $-2\cos\sqrt t$ at $t=0$. It vanishes there. Extend its germ to
a smooth real function on a neighborhood of $[-2,2]$. By
\eqref{eq:annular} a twist or inverse twist agrees on the spectral
subspace of $T_\alpha$ near $-2$ with
\begin{equation}\label{eq:twist-local}
             e^{\mp\ii\pi h/2}\exp\big(\pm\ii F(T_\alpha)/h\big).
\end{equation}
This agreement holds to every order locally at $b$, on either
side of the operator. In fact choose a smooth spectral cutoff
$\eta$ equal to one near $-2$ and supported in the interval of
agreement. The operator difference is killed on both sides by
$\eta(T_\alpha)$, which acts microlocally as the identity near
$b$ by Lemma~\ref{lem:spectral-calculus}. The difference itself
has bounded norm.

Use Lemma~\ref{lem:center-evolution} on \eqref{eq:twist-local}
with Hamiltonian $\mp F(T_\alpha)$. The flow fixes the center
and the increment \eqref{eq:center-action} is zero. The scalar
in front of the exponential is analytic in $h$ and belongs in the
amplitude. To identify the image graph, let $D$ be this twist
operator and $\delta$ the associated change of parametrization
of the surface. The exact naturality identity is
$D^*T_\beta D=T_{\delta^{-1}\beta}$, with all scalar weights
canceling. The principal conjugation rule in
Lemma~\ref{lem:center-evolution} identifies the pullback of each
$f_\beta$ by the local flow with $f_{\delta^{-1}\beta}$.
The trace embedding identifies this flow at time one with the
action of $\delta$ on the representation space near $b$.
In particular the word sends the first germ to the second.
It follows by finite composition, using the local input assertion
of the lemma at every step, that
\begin{equation}\label{eq:second-state}
 J U_*^*v_1=c_{k,j}\,e^{\ii S_1(q,u)/h}\,a_1(q,u,h)+O(h^\infty)
\end{equation}
locally, with a classical amplitude nonzero to leading order at
the center. The scalar is exactly the one in \eqref{eq:scalar}.

\subsection{Transport on one side}

Let $U_i(t)$ be an evolution along a path in $L_i$ starting at $b$,
given by \eqref{eq:side-path}, and set $U_i=U_i(1)$. With
$B(t)=\sum_r a_r(t)B_r$ using the operators of \eqref{eq:real-slide},
the fixed state satisfies the exact equation
\begin{equation}\label{eq:along}
 \partial_t(U_i(t)^*v_i)
    =\ii U_i(t)^* B(t) U_i(t)\,(U_i(t)^*v_i).
\end{equation}
Indeed differentiating the adjoint propagator gives
$(\ii/h)U_i(t)^*H(t)$, and $H(t)v_i=hB(t)v_i$.
Proposition~\ref{prop:transport} gives a full local symbol for
the bounded generator on the right in the chart $J U_*^*$, by
concatenating the two evolutions. The bounded part of
Lemma~\ref{lem:center-evolution} now shows that
$J U_*^* U_i^* v_i$ near the center is again of the form
\eqref{eq:scalar} or \eqref{eq:second-state}, with unchanged
phase and scalar and a new classical amplitude. Its first
coefficient is multiplied by a nowhere zero function.
Geometrically the parametrization of this chart is now
$\phi_{U_i}\circ\kappa_u$, sending the origin to the chosen
endpoint and taking the graph of $dS_i$ into $L_i$.
This gives the desired wave anywhere along a handlebody. To use
the two waves together we have to compare the two charts at a
common endpoint.

\section{The relative action of the two transports}\label{sec:area}

Fix $x\in\Hom(\pi_1X,G)$ and regard it as a point of the marked
intersection for every $u$. For $i=0,1$ choose a path $\gamma_i$
from $b$ to $x$ in the $i$th handlebody locus, with fixed
closed-surface matrices as $u$ varies. We will compute the phase
of $U_1^*U_0$ at $b$. Its classical path goes around the loop
$\gamma_0\overline{\gamma_1}$. We need a filling that both computes
its symplectic area and allows the entire loop of quantum evolutions
to be compared in the one chart at $b$.

\subsection{Filling the loop in closed-surface representations}

\begin{lemma}\label{lem:filling}
After a fixed number of stabilizations of any given Heegaard
splitting, the paths above can be chosen for every $x$ so that
there is a smooth square $z(s,t)$ in $M_u$ with
\[
 z(0,t)=z(s,0)=z(s,1)=b,\qquad
 z(1,t)=(\gamma_0\overline{\gamma_1})(t).
\]
It is obtained from a square of based representations of the
\emph{closed} surface, independent of $u$, by adjoining the fixed
peripheral triple. With orientation $ds\wedge dt$ one has
\begin{equation}\label{eq:disk-area}
       \int_{[0,1]^2} z^*\omega=2\pi\CS_X(x)
                                      \pmod {2\pi}.
\end{equation}
\end{lemma}

\begin{proof}
First take paths for the original genus $g_0$, using the
connectedness of $G^{g_0}$. Leave pauses at their endpoints and
concatenate the first with the reverse of the second. With the
peripheral triple fixed, these are actual tuples of matrices, and
the closed-surface relation holds along the loop. Write
\[
 P:G^{2g_0}\longrightarrow G,\qquad
 P(A_1,B_1,\ldots,A_{g_0},B_{g_0})=\prod_a[A_a,B_a].
\]
At first forget the relation $P=1$. Since $G$ is simply connected,
the loop bounds a smooth square in $G^{2g_0}$ with the other three
sides constant at the trivial tuple. The pauses allow an extension
constant in the normal direction in a collar of the boundary,
including the corners. We keep this collar fixed.

The value $-1$ is regular for $P$. Indeed at a tuple with product
$-1$ some commutator is nonidentity. Its two entries do not
commute, so the commutator differential in the proof of
Lemma~\ref{lem:surface-space} is onto. Relative transversality
therefore lets the square miss the codimension-three set
$P^{-1}(-1)$. We can take the principal logarithm of its product
throughout the square, with norm bounded by $\pi$.

Choose once and for all two noncommuting elements $a,a'\in G$.
The map
\[
 (v,w)\longmapsto [a,v][a',w]
\]
has surjective differential at $(1,1)$, since the images of
$\Ad_a-1$ and $\Ad_{a'}-1$ are two distinct planes. Choose a
smooth local section through $(1,1)$ at the identity. Choose a
positive integer $m$ large enough that the whole exponential of
the ball of radius $\pi/m$ lies in the domain of this section.
At each point of the square evaluate the section at
$\exp(-\log P/m)$ and add $m$ copies of the two new pairs
$(a,v),(a',w)$. The new product of commutators is identically
one. On the collar $v=w=1$, so there we can smoothly contract
$a,a'$ to $1$ as we approach the boundary without affecting the
product. For example use a smooth cutoff supported in the collar
and equal to one near its boundary with the square's exterior,
as parameter on fixed paths from $a,a'$ to $1$.

Take the standard $2m$ stabilizations and write $g=g_0+2m$.
For each new handle one of the two standard generating circles is
a meridian of the first side and the other of the second. Thus the
new based intersection has exactly the old tuples extended by
identity matrices, and the old paths extended in the same way
belong to the corresponding new handlebody loci. This proves the
filling assertion. The integer $m$ depended only on a local section
in $G$, so the same splitting works for all $x$. In particular
the construction applies to an original genus-zero splitting as
well. In what follows all quantum spaces and states are taken for
this stabilized splitting.

To compute the area, lift the closed-surface square to a smooth
family of flat connections $A(s,t)$ on $\Sigma$, zero on
$\Delta$ with a fixed framing at the basepoint. One construction
takes the quotient of the universal cover times $G$ times the
parameter square by the family of representations. The flat
trivialization over $\Delta$ is fixed by a lift of the basepoint.
At a single parameter it extends to a bundle trivialization on
the surface since $G$ is connected and simply connected. Transport
this trivialization on radial paths in the parameter square by
an auxiliary connection that preserves the chosen trivialization
on $\Delta$. This gives the required smooth family. The same
construction can use a slightly larger disk so all gluings have
product collars. For a fixed $u$ insert on $\Delta$ the same flat
three-puncture connection at every parameter, zero near the outer
rim. Such a connection exists since the peripheral product is one
and the framing on the outer circle extends. Its variations in
$s,t$ vanish. The pullback of $\omega$ is thus the exterior
derivative of the pullback of
\begin{equation}\label{eq:surface-primitive}
 \alpha_A(\dot A)=-\frac{1}{4\pi}
                         \int_\Sigma\Tr(A\wedge\dot A)
\end{equation}
on the affine space of closed-surface connections.

Split the oriented boundary of the square into two paths with
the same endpoints, traversing the second in reverse. Include
the three constant edges at the start of the first path. Their
connections have trivial holonomy and hence also extend over
$H_0$. In this way the lifted connections on the two paths agree
exactly at both endpoints, even if the family of connections
varies on a constant edge.

Each of the two boundary families extends as flat connections
on its handlebody. Indeed first lift the
given path of handlebody representations to a smooth flat family
by the same bundle construction. The based boundary holonomies
agree with those prescribed by the square. Comparison of parallel
transports gives a smooth path of based gauge transformations on
$\Sigma$ identifying the two boundary families. The initial
transformation extends over the handlebody since
$\pi_1 G=\pi_2 G=0$. To extend the path, divide by that initial
transformation and insert the resulting path in a collar, with
the path parameter cut off to zero towards the interior. Use
a constant collar near the boundary. This gives exact agreement
of the boundary connections, with product form in the normal
direction.

For a family of connections on an oriented handlebody $H$ the
variation of the real integral defining $2\pi\CS_H$ in a fixed
trivialization is
\[
 \frac{1}{2\pi}\int_H\Tr(\dot A\wedge F_A)
    -\frac{1}{4\pi}\int_{\partial H}\Tr(A\wedge\dot A).
\]
Thus on either flat family the variation is \eqref{eq:surface-primitive}.
In the boundary orientation $s=1$ is traversed in increasing $t$,
giving the first path minus the second. The two endpoint families
glue on $H_0\cup_\Sigma(-H_1)$, giving the representation $x$
at the final point and the trivial representation at the initial
point. Their action difference modulo $2\pi$ is precisely
\eqref{eq:disk-area} by Stokes' theorem. This computation on
families of based connections applies also when the corresponding
closed-surface characters are reducible.
\end{proof}

\subsection{A family of quantum loops}

Use the Hamiltonians \eqref{eq:side-path} for the two paths just
chosen. Write $\phi_i$ for their time-one classical flows and
$U_i$ for their time-one operators. We will connect the identity to
$U_1^*U_0$ by operators whose classical transformations fix $b$.
This permits an evaluation of the phase by
Lemma~\ref{lem:center-evolution}.

For each $s$ choose a self-adjoint skein $H_{s,t}$ with principal
symbol $f_{s,t}$ such that
\begin{equation}\label{eq:family-constraint}
 f_{s,t}(z(s,t))=0,\qquad X_{f_{s,t}}(z(s,t))=\partial_t z(s,t).
\end{equation}
At $s=0$ take the zero Hamiltonian. At $s=1$ prescribe exactly
the first path Hamiltonian followed by the negative of the
second in reverse order, with the time rescalings used in the
concatenation. These endpoint choices satisfy both constraints.

To construct the family, take a finite real coefficient space
for the identity, the $T_a$ and the $R_r$ of both sides. At
$z=z(s,t)$ the map from the coefficient space to
$\R\oplus T_zM_u$ given by $(f(z),X_f(z))$ is surjective, by
the trace embedding and the constant function. Fix a Euclidean
metric in the coefficient space. The restriction to the orthogonal
complement of the kernel gives a right inverse, smooth in $s,t$
and analytic in $u$ by constant rank. In local frames for the
target the matrix is $L^t(LL^t)^{-1}$ for the surjection $L$.
Apply this inverse to $(0,\partial_t z)$. On $s=0,1$ the difference
from each prescribed solution lies in the kernel. Extend these
two differences into the square as coefficient vectors, for
example by linear interpolation, and project back to the kernel
at each point. Adding the result gives the desired family with
the stated dependence. The coefficients are independent of $h$.
The operators $R_r$ themselves have the $h$ dependence given by
\eqref{eq:real-slide}.

Let $U(s,t)$ solve $\ii h\,\partial_t U=H_{s,t}U$ with
$U(s,0)=1$, and let $\phi_{s,t}$ be its classical flow from time
zero. Thus $\phi_{s,t}(b)=z(s,t)$. Put $W_s=U(s,1)$, so $W_0=1$
and $W_1=U_1^*U_0$. Variation of the propagator gives
\begin{equation}\label{eq:comparison}
 \ii h\,\partial_s W_s=W_sK_s,\qquad
 K_s=\int_0^1U(s,t)^*(\partial_s H_{s,t})U(s,t)\,dt .
\end{equation}
Indeed differentiate $U^*\partial_s U$ in $t$ and integrate.
The self-adjoint family $K_s$ is uniformly bounded.
Proposition~\ref{prop:transport} in the chart $J U_*^*$, applied
to $U(s,t)U_*$, gives a local full symbol for $K_s$. Termwise
integration is justified by the uniform estimates on the square.
In intrinsic coordinates near $b$ its principal term is
\[
          k_s=\int_0^1 (\partial_s f_{s,t})\circ\phi_{s,t}\,dt .
\]

\begin{lemma}\label{lem:action-comparison}
The operator $W_1$ carries a local wave at $b$ to a wave with
classical transformation $\phi_1^{-1}\phi_0$ and phase increment
$2\pi\CS_X(x)$ modulo $2\pi$ at the center.
\end{lemma}

\begin{proof}
Put $\Psi_s=\phi_{s,1}$. Differentiating the classical equation
for $\phi_{s,t}$ with respect to $s$ gives
\[
 (d\Psi_s)^{-1}\partial_s\Psi_s=X_{k_s}.
\]
In fact the derivative with respect to $t$ of
$(d\phi_{s,t})^{-1}\partial_s\phi_{s,t}$ is the pullback of
$X_{\partial_s f_{s,t}}$ by $\phi_{s,t}$, the Hamiltonian
field of the pulled-back function. The initial variation is
zero. Since $\Psi_s$ fixes $b$, we have $dk_s(b)=0$.
Differentiating the first constraint in \eqref{eq:family-constraint}
at the specified point gives
\begin{align*}
 k_s(b)
  &=-\int_0^1 df_{s,t}|_{z(s,t)}(\partial_s z)\,dt\\
  &=-\int_0^1\omega(\partial_s z,\partial_t z)\,dt .
\end{align*}

The generator in \eqref{eq:comparison} acts on the right.
Taking adjoints gives the left evolution
$\ii h\,\partial_s W_s^*=-K_s W_s^*$. Its classical flow is
$\Psi_s^{-1}$, as follows by differentiating the inverse using
the displayed variation formula. Apply
Lemma~\ref{lem:center-evolution} to this equation in reverse time
to obtain $W_1$. Its classical transformation is
$\Psi_1=\phi_1^{-1}\phi_0$ and its phase increment is
$-\int_0^1 k_s(b)\,ds$. This is the integral in
\eqref{eq:disk-area}.
\end{proof}

\subsection{A common chart at the intersection}

Take $V_x=U_1U_*$ and use the chart $JV_x^*$, which sends the
point $x$ to the center in the model. For the second state use
\eqref{eq:along} directly. For the first use
\[
           U_1^*v_0=W_1 U_0^*v_0 .
\]
The wave for $U_0^*v_0$ has the original first graph in the chart
at $b$. By Lemma~\ref{lem:action-comparison} its image has the
correct graph for $L_0$ in the new chart, since $\phi_0$ preserves
$L_0$ and the new parametrization is $\phi_1\circ\kappa_u$.
Make a further common linear symplectic change at the origin to
render the two graphs transverse to the vertical, as in
\eqref{eq:b-graphs}. The resulting local expressions, in which
we suppress the coordinate changes, are
\begin{align}
 JV_x^*v_0
  &=c_{k,j}\,e^{2\pi\ii k\CS_X(x)}
       e^{\ii S_{0,x}(q,u)/h}a_{0,x}(q,u,h)+O(h^\infty),
       \nonumber\\
 JV_x^*v_1
  &=c_{k,j}\,e^{\ii S_{1,x}(q,u)/h}a_{1,x}(q,u,h)+O(h^\infty).
 \label{eq:common-waves}
\end{align}
Both leading amplitudes are nonzero near the center. We have
used integrality of $k$ to retain just the action modulo one.
The primitives of the graph one-forms are chosen to vanish at
the origin. In particular
\begin{equation}\label{eq:phase}
 \Phi_x=S_{0,x}-S_{1,x},\qquad
 \Phi_x(0,u)=0,\qquad d_q\Phi_x(0,u)=0 .
\end{equation}
These are real analytic functions of $(q,u)$. Indeed the
parametrization $\phi_1\circ\kappa_u$ is real analytic in both the
initial point and $u$, by the parameter assertion after
Proposition~\ref{prop:transport} and the choice of paths.
The Lagrangian germs are analytic in this parametrization and
the constants of the primitives have been fixed. In particular
the phase in \eqref{eq:phase} requires no analytic dependence of
the amplitudes or of the time parametrization of the paths.

\section{Localization and normalization}\label{sec:localize}

We now construct a finite decomposition of the exact pairing.
Two issues remain. The local expressions were obtained after
cutoffs and could in principle account for only part of the norm.
Also the scalar $c_{k,j}$ in \eqref{eq:common-waves} still depends
on the two integers. A single positive operator will resolve both
issues. In the proof of its lower bound we use the disk equations
for additional words, so that they detect even the complex
characters of the global algebra.

\subsection{Cutoffs with a prescribed small support}

At each point $x$ of $L_0(1/2)$ use the corresponding tuple in
$G^g$ as center for nearby $u$. If it is in the intersection use
the chart $JV_x^*$ of \eqref{eq:common-waves}. Otherwise take
$V_x=U_0U_*$ using a path on the first side as in
\eqref{eq:along}. Shrink this second kind of chart to miss $L_1$
throughout the parameter interval. In it the first state has a
local wave with the same scalar, while the second state is
$O(h^\infty)$ locally. Indeed some second-side meridian $m$ has
nonidentity holonomy at the center. Its simple curve operator
acts on $v_1$ by the trivial-circle scalar $-2\cos(\pi h)$,
since it bounds a disk disjoint from the tripod, with the disk
framing. The principal symbol of $T_m+2\cos(\pi h)$ is nonzero
at the center, and a local inverse proves the assertion on a
smaller chart.

For each choice we work first in the initial torus model, before
the local linear coordinate changes. Denote its point
$\iota_u(y)$ by $y_u$ and the transported parametrization by
$\phi_{V_x}\circ\iota_u$. Choose a real momentum cutoff that is
one near the momentum of $y$ and is supported in a compact subbox
of $P$. We may take it to be a product of one-variable functions.
Its operator $\chi$ on $V$ is defined by the corresponding product
of smooth functions of the pants curve operators, using
$p=\arccos(-z/2)/\pi$ on the support. By \eqref{eq:annular}
this is the exact diagonal cutoff at $hc$. With $\eta$ smooth
nonnegative, equal to one near zero and with sufficiently small
compact support, put
\begin{equation}\label{eq:cutoffs}
 B_x=\chi\,\eta\left(\sum_a(T_a-t_a(y_u))^2\right)\chi,
 \qquad A_x=V_xB_xV_x^* .
\end{equation}
We allow the choices of $\chi,\eta$ to depend on the patch.
These operators are positive and uniformly bounded.

In the initial chart $JB_xJ^*$ agrees in \emph{global} operator
norm modulo $O(h^\infty)$ with a pseudodifferential operator whose
symbol is supported in any prescribed neighborhood of $y$. In
fact $J\chi J^*$ is precisely the compactly supported Fourier
multiplier on $\mathcal H$ for all sufficiently large levels.
Every frequency in the subbox with the prescribed parity is
admissible. Hence the two-sided sandwich reduces the calculation
to the interior by \eqref{eq:onesided}. By
Lemma~\ref{lem:spectral-calculus} the symbol of the middle factor
vanishes to all orders outside the inverse image of
$\operatorname{supp}\eta$ under
\[
  (q,p)\longmapsto
      \sum_a\big(t_a(\iota_u(q,p))-t_a(y_u)\big)^2 .
\]
This function has just one zero in the compact momentum region,
by the trace embedding and Lemma~\ref{lem:initial}. It has a
uniform positive lower bound outside any neighborhood of that zero
after shrinking $I$. This proves the support assertion, with
room for larger cutoffs still inside the prescribed patch. The
principal value of $B_x$ at $y$ is one.

Each $A_x$ has a local full symbol in \emph{every} transported
chart. To see this, conjugate the individual $T_a$ in
\eqref{eq:cutoffs} by the entire product of evolutions for the
two charts, then use Proposition~\ref{prop:transport} and
Lemma~\ref{lem:spectral-calculus}. On $M_u$ the principal function
$\chi_x$ of $A_x$ is the classical expression on the right of
\eqref{eq:cutoffs} for $B_x$ composed with $\phi_{V_x}^{-1}$.
It is nonnegative and equals one at $x$. The support of this
principal function is in the chosen chart, since the inverse
pants region over the subbox is precisely the image described
in Lemma~\ref{lem:initial}. Its values at compact characters in
Lemma~\ref{lem:global-limit} are given by the same expression.

At $u=1/2$ take a finite set of centers for which the open sets
$\{\chi_x>0\}$ cover $L_0$. We can require the wave formulas in
each chosen chart on a neighborhood of the full support used
above. The same cover works throughout a smaller common $I$ by
compactness and the parametrization $L_0\simeq G^g$. In particular
all local smallness conditions can be imposed \emph{before} taking
the subcover.

\subsection{A uniform lower bound on the whole space}

Take the first-side slides \eqref{eq:slide} for the words in a
finite set $\mathcal W$ consisting of the empty word and all
positive words of length at most three in fixed generators of
$\pi_1\Sigma^\circ$.

\begin{proposition}\label{prop:positive-Q}
There is an $\epsilon>0$ such that, for all sufficiently large
levels and all allowed auxiliary colors,
\begin{equation}\label{eq:positive-Q}
 Q=\sum_x A_x+
      \sum_{a=1}^g\sum_{w\in\mathcal W}P_{aw}^*P_{aw}
                               \ \ge\ \epsilon\,1_V .
\end{equation}
\end{proposition}

\begin{proof}
Suppose otherwise. Take a sequence of levels going to infinity
on which the smallest eigenvalue tends to zero and $u\to u_*$.
In the quotient $\mathcal B$ of Lemma~\ref{lem:global-limit},
the class of $Q$ belongs to $\mathcal A$ and is noninvertible.
Indeed a bounded inverse modulo norm-null errors is precluded
by testing on the smallest eigenvectors. It is therefore
noninvertible also in $\mathcal A$. By the commutative
$C^*$-algebra representation theorem there is a character
annihilating this class. Positivity implies that all summands
vanish at the character. In particular all its $p_{aw}$ are zero.

Let $\rho$ be a corresponding complex representation from
Lemma~\ref{lem:global-limit}. It is irreducible by the signed
peripheral angle obstruction in Lemma~\ref{lem:surface-space}.
The matrices of its words span the full matrix algebra. In
dimension two this follows at once by diagonalizing $C_1$, which
has distinct eigenvalues. Both eigenprojections are in the
algebra, and irreducibility supplies a nonzero entry in each
off-diagonal position among the generators. Multiplication on
the two sides by the projections gives both off-diagonal matrix
units. To bound the word length, start with the span of the
identity and adjoin at each step the right
multiples of the preceding span by all generators. If the
dimension stops increasing the span is stable. Thus three steps
suffice to reach dimension four.

The equations $p_{aw}=0$ give
\[
 \Tr\big((\rho(m_a)-1)\rho(w)\big)=0
                 \qquad(w\in\mathcal W).
\]
By nondegeneracy of the trace pairing all $\rho(m_a)=1$.
Consequently $C_1 C_2 C_3=1$, and the traces of $C_1,C_2,C_1C_2$
are those of the chosen noncommuting compact pair. The criterion
in the proof of Lemma~\ref{lem:initial} applies since all word
traces are real. Thus $\rho$ is conjugate into $G$, and its point
is in $L_0(u_*)$. At least one of the $\chi_x$ is positive there,
contradicting the vanishing of all the classes of $A_x$ at this
character.
\end{proof}

This argument requires the classical description of the spectrum
only on the common zero set of the slide equations. In particular
it controls possible mass at any degeneration of the original
pants coordinates. By \eqref{eq:positive-Q} and
Lemma~\ref{lem:spectral-calculus}, $Q^{-1}$ has a full symbol in
all our charts. On $M_u$ write
\[
       q_Q=\sum_x\chi_x+\sum_{a,w}|p_{aw}|^2
\]
for the principal function of $Q$. The principal function of
the inverse is $1/q_Q$. On $L_0$ the weights $\chi_x/q_Q$
sum to one.

\subsection{Recovery of the scalar and the pairing}

The first-side equations give $Qv_0=\sum_x A_xv_0$. For every
$v\in V$ we therefore have the exact identity
\begin{equation}\label{eq:partition}
 \langle v_0,v\rangle
     =\sum_x\big\langle B_x V_x^*v_0,\,
                              V_x^*Q^{-1}v\big\rangle .
\end{equation}
In each term the second vector is
$(V_x^*QV_x)^{-1}V_x^*v$. After applying the isometry $J$ to
both arguments the first is localized to the chosen patch by
$JB_xJ^*$. We can insert an additional smooth cutoff in the
second argument, equal to one on a neighborhood of this support,
with error $O(h^\infty)\|v\|$. The one-sided estimates then use
only the local expression for $JV_x^*v$ on a slightly larger
patch. This is where it matters that the symbol of $Q^{-1}$ is
available in each of the different charts.

First take $v=v_0$ and apply the graph formulas in the chosen
projections. The two phases in every inner product cancel,
including any constant action at its center. We obtain
\begin{equation}\label{eq:norm-symbol}
 1=|c_{k,j}|^2\,d(u,h)+O(h^\infty),\qquad
 d(u,h)\sim\sum_{\nu\ge0}h^\nu d_\nu(u),\qquad d_0(u)>0 .
\end{equation}
Indeed if $z_0(q)$ denotes the point of $L_0$ above $q$ in the
patch and $a_{0,x,0}$ the first amplitude coefficient with
$c_{k,j}$ and the action removed, its contribution to $d_0$ is
\[
       \int\frac{\chi_x(z_0(q))}{q_Q(z_0(q))}
                               |a_{0,x,0}(q,u)|^2\,dq .
\]
All these terms are nonnegative and positive near their centers,
by the nonvanishing in Lemma~\ref{lem:first-state}, the
propagation lemmas and \eqref{eq:cutoffs}. Higher coefficients
come from the ordinary product of classical amplitudes with
compact support. We may take the real part in
\eqref{eq:norm-symbol}. Compactness gives a uniform lower bound
on $d_0$ and hence
$|c_{k,j}|^2=d(u,h)^{-1}+O(h^\infty)$, with a smooth classical
expansion on the full interval. In particular $|c_{k,j}|$ is
bounded away from zero.

\begin{proposition}[Integral formula for the pairing]\label{prop:pair-integral}
For a finite set of centers $x\in\Hom(\pi_1 X,G)$ there are
real analytic phases satisfying \eqref{eq:phase} and classical
amplitudes $a_x$ with smooth coefficients $a_{x,\ell}(q,u)$,
compactly supported in the corresponding graph patches, such that
\begin{equation}\label{eq:pair-integral}
 \langle v_0,v_1\rangle
 =\sum_x e^{2\pi\ii k\CS_X(x)}
       \int_{\R^{3g}}e^{\ii\Phi_x(q,u)/h}\,a_x(q,u,h)\,dq
       +O(h^\infty).
\end{equation}
The coefficients are defined for continuous $u\in I$ and the
error is uniform on the allowed mesh. Each patch may be required
to lie in a prescribed neighborhood of its center before the
finite cover is chosen. The statement holds with the same phases
for $\langle Fv_0,v_1\rangle$ for any fixed surface skein $F$.
\end{proposition}

\begin{proof}
Take $v=v_1$ in \eqref{eq:partition}. A patch disjoint from $L_1$
contributes $O(h^\infty)$ by the meridian equation at the start
of this section. In every other patch use \eqref{eq:common-waves}
and apply the local operators separately to the two graph waves.
The phases are unchanged. The ordering of the Hermitian pairing
gives the positive sign for the action on the first state and the
phase difference in \eqref{eq:phase}. The only remaining factor
involving the common scalar is its squared modulus. Absorb the
inverse symbol from \eqref{eq:norm-symbol} into the amplitudes.
This proves \eqref{eq:pair-integral}. For an insertion use
$v=F^*v_1$ in the partition. Its additional local operator
has a full symbol by Proposition~\ref{prop:transport}. After
complex conjugation in the pairing the added principal factor
is $f$ on the second graph, in particular $f$ at the common
point on the intersection.
\end{proof}

\section{From the pairing to a full expansion}\label{sec:expansion}

At each level the auxiliary color can be chosen in many ways.
The ratio in \eqref{eq:ball} is exactly the same for all these
choices. We use this freedom to put the integrals in
\eqref{eq:pair-integral} on a fixed continuous parameter space.
This step is useful even if one only wants the expansion at the
trivial representation. Taking the nearest odd integer to $k/2$
would by itself produce a dependence on $k$ modulo four.

\subsection{Averaging over auxiliary colors}

Set $h=1/k$. Each phase in \eqref{eq:pair-integral} has been
centered as in \eqref{eq:phase}. With $x$ fixed, its value at the
origin of the $q$-coordinates is zero for \emph{all} the parameters
$u$ under consideration. Its $u$-derivative therefore vanishes there.
We may use a smaller common interval about $1/2$ and take all the
supports in the construction of the partition small enough that
\begin{equation}\label{eq:nofold}
                      |\partial_u\Phi_x|<\pi/2 .
\end{equation}
This is a choice of the neighborhoods before taking the finite
subcover. In particular it places no requirement on how the
resulting inverse in \eqref{eq:partition} varies when a cutoff is
changed.

Choose $\rho\in C^\infty_c(\operatorname{int} I)$ supported in
this smaller interval, nonnegative, with integral one. For
$f\in C^\infty_c(\R)$, Poisson summation reads
\begin{equation}\label{eq:odd-poisson}
 2h\sum_{j\ {\rm odd}} f(jh)=
   \sum_{m\in\Z}(-1)^m\int_{\R} f(u)e^{-\ii\pi m u/h}\,du.
\end{equation}
For $f=\rho$ the right hand side is $1+O(h^\infty)$. At large
$k$ all the colors that enter the sum are admissible. Multiply the
pairing by $2h\rho(jh)$ and sum. The uniform norm bound on the
pairing shows that the normalization error is rapidly decreasing.
Any scalar weight in \eqref{eq:ball} is independent of $j$.

The coefficients of the amplitudes in \eqref{eq:pair-integral} are
smooth functions of a continuous parameter $u$, whereas the error
estimate for the pairing need only hold on the allowed mesh. Apply
\eqref{eq:odd-poisson} to the successive coefficients, with the
exponential included. For $m\ne0$, the phase in $u$ is
$\Phi_x(q,u)-\pi m u$. Its derivative has modulus at least
$\pi |m|/2$ by \eqref{eq:nofold}. Repeated integration by parts
gives $O_L(h^L |m|^{-L})$ for each $L$, uniformly on the compact
$q$-support. The estimates sum absolutely for $L>1$. The discarded
amplitude remainder is bounded on the mesh by $O(h^J)$ if $J$
terms are retained. The weights have bounded total mass. In
particular no parameter derivatives of that remainder are needed.

Thus, apart from the scalar in \eqref{eq:ball}, each center $x$
gives its action exponential times a sum of the integrals
\begin{equation}\label{eq:averaged}
 h^\ell\int_{\R^{3g}\times\R}
 e^{\ii\Phi_x(q,u)/h}\,a_{x,\ell}(q,u)\rho(u)\,dq\,du ,
             \qquad 0\leq\ell<J,
\end{equation}
up to $O(h^J)$. The same argument works with any fixed finite
skein insertion supported away from the auxiliary ball, using the
local symbol calculus on the appropriate side of the pairing.

\subsection{Real analytic phases}

We record the precise analytic fact we will apply. It includes the
sign in the residue rule, needed when leading terms on different
sides of a singularity cancel. For the use of signed local zeta
functions in this setting see also \cite[\S9]{AGeo}. We write a compactly supported
smooth density in Euclidean coordinates as $b(z)\,|dz|$, or simply
as $b$.

\begin{lemma}\label{lem:analytic}
Let $F$ be real analytic in a neighborhood of $0\in\R^s$ with
$F(0)=0$. For $b$ supported sufficiently close to zero the integral
$\int e^{\ii k F} b$ has an all-orders expansion. If the germ is
identically zero the integral is constant. Otherwise the terms are
$k^{-\lambda}$ times polynomials in $\log k$ of degree at most $s-1$,
where $\lambda$ ranges over a finite union of progressions of positive
rational numbers. The progressions and the degree bound can be
chosen independently of $b$.

More explicitly, in the nonconstant case put
\begin{align}
 P_\pm(w;b)&=\int_{\{\pm F>0\}}|F|^{-w} b, \nonumber\\
 L(w;b)&=\Gamma(w)\big(e^{\ii\pi w/2}P_+(w;b)+
                         e^{-\ii\pi w/2}P_-(w;b)\big).
 \label{eq:signed-zeta}
\end{align}
The term at $\lambda>0$ is
\begin{equation}\label{eq:mellin}
 -k^{-\lambda}\sum_{a\geq1}
      \big[(w-\lambda)^{-a}\big]L(w;b)
                 \frac{(-\log k)^{a-1}}{(a-1)!}.
\end{equation}
Every coefficient in this expansion is a distribution of finite
order on the fixed compact support.
\end{lemma}

\begin{proof}
We include the argument to specify the required uniformity in
the amplitude. Apply real analytic principalization to $(F)$,
with simultaneous normal crossings for the Jacobian
\cite[Theorem~5.9]{BM}. The resulting proper map is a composition
of blowups, a diffeomorphism off the centers and their transforms
up to null sets. The exceptional locus and the total transform of
$F=0$ have measure zero. In coordinates around a point of the
fiber over zero we can write
\[
 F\circ\pi=U(x)\prod_{i=1}^s x_i^{N_i},
 \qquad
 |\det d\pi|=V(x)\prod_{i=1}^s|x_i|^{\nu_i-1}
\]
with $N_i\geq0$, $\nu_i\geq1$ integral, $U$ a nonvanishing analytic
function and $V>0$ smooth. There is at least one $N_i>0$ with
$x_i=0$ at the specified point. Multiplying that coordinate by
$|U|^{1/N_i}$ gives an analytic coordinate change and removes
$|U|$ from the phase. Shrink the charts and take a finite cover
of the fiber. By properness its union contains the preimage of
a neighborhood of zero. This specifies how small to take the
support of $b$.

Use a smooth partition and decompose each chart into orthants,
reflecting each orthant into the positive one. The sign of the
phase in an open orthant is fixed. Either integral $P_\pm$ is a
finite sum of terms
\begin{equation}\label{eq:orthant}
 \int_{(0,\infty)^s}\prod_i x_i^{\nu_i-N_i w-1}\,B(x)\,dx
\end{equation}
with $B$ smooth up to the faces and compactly supported. Start on
a line $\Re w=\delta$ strictly between zero and the minimum of
$\nu_i/N_i$ for $N_i>0$. For any integer $m_i\geq0$, integration
by parts $m_i$ times in coordinate $i$ replaces $B$ by
$(-1)^{m_i}\partial_i^{m_i}B$, increases the corresponding
exponent by $m_i$, and divides by
\[
       \prod_{a=0}^{m_i-1}(\nu_i+a-N_iw).
\]
There are no boundary terms on the initial line. Carry this out
in all the coordinates with $N_i>0$. This continues
\eqref{eq:orthant} across any prescribed bounded vertical strip and
shows that the only candidate poles there are
\[
                    w=(\nu_i+a)/N_i,\qquad a\in\Z_{\geq0}.
\]
At a specified pole each coordinate contributes at most one
vanishing factor. Enlarging the $m_i$ gives rapid decay for large
$|\Im w|$ in a fixed strip and bounds on pole coefficients by
finitely many derivatives of $B$. All operations used to obtain
$B$ from $b$ preserve such estimates.

For $\epsilon>0$, replace the exponential by
$\exp(\ii k F-\epsilon k|F|)$. Mellin inversion of the decaying
exponential expresses the integral as the upward integral of
$k^{-w}L_\epsilon(w;b)/(2\pi\ii)$ along $\Re w=\delta$, where
the factors $e^{\pm\ii\pi w/2}$ in \eqref{eq:signed-zeta} are
replaced by $(\epsilon\mp\ii)^{-w}$ with principal arguments.
Fubini on that line follows from local integrability and exponential
decay for fixed $\epsilon$. In any fixed strip in $\Re w>0$,
Stirling's estimate for $\Gamma$ bounds the product with either
of these factors by a polynomial in $1+|\Im w|$ at infinity,
uniformly for $0<\epsilon\leq1$. The rapid decay just proved
allows us to pass to $\epsilon=0$ and shift the line of integration
to any $\Re w=R>\delta$ avoiding the candidate poles. The new
integral is $O(k^{-R})$. Moving the upward contour to the right
subtracts the residues. Expanding $k^{-w}$ at each pole gives
\eqref{eq:mellin}.
\end{proof}

\subsection{Proof of the expansion theorem}

\begin{proof}[Proof of Theorem~\ref{thm:expansion}]
Use Lemma~\ref{lem:analytic} for the germ of $\Phi_x$ at
$(0,1/2)$ in \eqref{eq:averaged}. Analyticity and the centering
hold on neighborhoods in the joint variables by
Section~\ref{sec:area}. We can first take each neighborhood small
enough for the lemma, then pass to a finite cover and choose the
weight $\rho$. In particular, nonisolated critical points are
included. If a phase is constant on a neighborhood it simply gives
an integral of the amplitude at each order. In the other charts
the same finite set of progressions works for every $\ell$. The
bound on the logarithmic degree is $3g$, since there are $3g+1$
variables.

In \eqref{eq:ball} the factor $\D_k^g$ is $k^{3g/2}$ times an
analytic unit in $h$, and the weight correction is also an analytic
unit. For $Z_k$ one uses $\D_k^{g-1}$ instead. For any fixed target
order we may take $J$ in \eqref{eq:averaged} beyond that order
plus the loss from the prefactor. Each progression from the lemma
has bounded denominator. Clearing these finitely many denominators
and the factor two gives one integer $N$ for the whole expansion.
The only exponentials outside the integrals are the actions at
the intersection points. Collect them modulo one and apply
Section~\ref{sec:unique}.
\end{proof}

The extra integration variable used here will disappear from the
analysis of the coefficients. We next identify a normal form of
the phase in which $u$ occurs only in the amplitude after the
change of variables. That identification also replaces the genus
bound just obtained by a bound intrinsic to the flat connection.

\section{The real phase on cohomology}\label{sec:effective}

The phases in \eqref{eq:pair-integral} are functions of $3g$ variables
and an auxiliary parameter. We identify their singular parts with germs
defined on the closed manifold alone. Two facts will be useful in
applications. The equations of the critical space retain their
multiplicities, and the value of the phase to high order can be determined
by gluing connections that agree only to finite order along a surface.

There are two related constructions in the literature. Abouzaid and
Manolescu \cite{AM} use complex Heegaard intersections and their sheaves
of vanishing cycles, including a framed version on the representation
space. In perturbative Chern--Simons theory the effective action lives on
cohomology, as in Cattaneo and Mnev \cite{CMnev} and Mnev and Wernli
\cite{MW}. For the integer-level pairing we need a comparison of
\emph{real analytic functions}, with signs and with the scale of the
action fixed. We prove it by interpolating across a collar. The resulting
error in the function belongs to the square of the ideal of its critical
equations. After the quadratic directions have been split off, a change
of variables tangent to the identity removes this error.

\subsection{Eliminating the coexact variables}

Use $A$ for a flat connection on $X$ and also, after fixing a frame
at the base point, for its holonomy representation. Write
\[
 H^i_A=H^i(X;\Ad A),\qquad h^i_A=\dim H^i_A,\qquad
 d(A)=\tfrac12(h^1_A-h^0_A).
\]
Cohomology here and below has real coefficients in the adjoint local
system. We identify $\mathfrak g=\mathfrak{su}(2)$ with the imaginary
quaternions and use the inner product $-\Tr(xy)/2$. Fix a Riemannian
metric on $X$ and identify $H^i_A$ with the harmonic forms. Locally lift
the action to $\R$ and set
\begin{equation}\label{eq:slice-action}
 \mathcal S(a)=2\pi\big(\CS(A+a)-\CS(A)\big)
 =\frac{1}{4\pi}\int_X
 \Tr\left(a\wedge d_Aa+\frac23 a\wedge a\wedge a\right).
\end{equation}
The curvature is denoted by $\mathcal F$. Thus
$D\mathcal S(a)\dot a=(2\pi)^{-1}\int_X\Tr(\dot a\wedge
\mathcal F_{A+a})$.

Take Sobolev order $s>5/2$ for one-forms and $s+1$ for gauge
transformations. The Coulomb slice $d_A^*a=0$ consists of
\[
 a=z+v,\qquad z\in H^1_A,\qquad v\text{ coexact for }d_A.
\]
To put a connection in this slice use a gauge $\exp\xi$ with
$\xi\perp H^0_A$. The gauge-fixing equation takes values in the same
orthogonal complement in order $s-1$, and its linearization there at
$A$ is, up to sign, $d_A^*d_A$. This is an isomorphism by elliptic
theory. Sobolev multiplication and the analytic implicit function
theorem give an analytic choice near $A$, including at reducible $A$.
The tangent directions of the slice and of the gauge action span all
one-forms throughout a smaller neighborhood, by the same invertibility.

Denote by $\Pi$ the coexact projection on one-forms. The equation
for stationarity in $v$ is
\[
 \mathcal E(z,v):=\Pi *\mathcal F_{A+z+v}=0 .
\]
Its linearization in $v$ at zero is $*d_A$, an isomorphism of the
coexact subspaces from order $s$ to order $s-1$. Indeed it preserves
these subspaces and its square there is the Hodge Laplacian.
Consequently the solution is analytic, $v=V_A(z)=O(|z|^2)$.
Define the \emph{reduced action}
\begin{equation}\label{eq:reduced-action}
 F_A(z)=\mathcal S(z+V_A(z)),\qquad
 F_A(z)=\frac{1}{6\pi}\int_X\Tr(z\wedge z\wedge z)+O(|z|^4).
\end{equation}
The formula for the cubic follows by orthogonality to the kernel
of the quadratic form. All higher Taylor coefficients can be found
by solving the coexact equation recursively. Gauge invariance and the
spanning property just proved show that $dF_A(z)=0$ precisely when
$A+z+V_A(z)$ is flat.

For an analytic germ $f$ let $J_f$ denote the ideal of its first
partial derivatives. For any finitely generated analytic ideal $I$ we
also use the notation $b\in I$ for a Banach space valued analytic map
if it is a sum of generators times analytic maps into that space.

\begin{lemma}[Quadratic error in the action]\label{lem:square-error}
Let $\mathcal A(\lambda)$ be an analytic family of connections through
$A$, in finitely many parameters near zero. Suppose
$\mathcal F_{\mathcal A(\lambda)}\in I$. In the above gauge write
$\mathcal A(\lambda)$ as $A+z(\lambda)+v(\lambda)$. Then
\begin{equation}\label{eq:square-error}
 v(\lambda)-V_A(z(\lambda))\in I,\qquad
 2\pi\big(\CS(\mathcal A(\lambda))-\CS(A)\big)
       -F_A(z(\lambda))\in I^2.
\end{equation}
If the first variation of the family in some direction is closed,
the derivative of $z$ in that direction represents its cohomology class.
\end{lemma}

\begin{proof}
Curvature changes by an analytic adjoint action under the gauge change.
Subtract the equation at $V_A(z)$ from $\mathcal E(z,v)$. The result is
the operator
\[
 \int_0^1 D_v\mathcal E\big(z,V_A(z)+t(v-V_A(z))\big)\,dt
\]
applied to $v-V_A(z)$. This operator has analytic inverse near the
origin. This gives the first assertion. Taylor expansion of $\mathcal S$
in the same direction has zero linear term at $V_A(z)$ and gives the
second. At the center the linearized gauge change adds an exact form,
which proves the claim about the derivative.
\end{proof}

We will use the following elementary observation twice. If $f$ has
order at least three and $E\in J_f^2$, then $f+E$ is analytically
right equivalent to $f$ by a map tangent to the identity. In fact, in
column notation,
\[
 \nabla(f+tE)=(1+tM)\nabla f,\qquad M(0)=0.
\]
To see this, differentiate a sum of analytic multiples of
$\partial_i f\,\partial_j f$ and use $f''(0)=0$. Write
$E=a^{\mathsf T}\nabla f$ with $a_i\in J_f$. The vector field
$W_t=-(1+tM)^{-\mathsf T}a$, with $\mathsf T$ denoting transpose,
solves $d(f+tE)W_t=-E$ and vanishes to second order. Its flow for $0\le t\le1$ on a sufficiently small neighborhood
gives the assertion. This construction works with analytic parameters
if the ideal expressions and vanishing orders hold in the family.

In particular the right equivalence class of \eqref{eq:reduced-action}
is independent of the metric. To check this, first note that the
curvature of the eliminated family belongs to $J_{F_A}$. For
$a=z+V_A(z)$ write
\[
 *\mathcal F_{A+a}=H+d_A\xi,\qquad H\in H^1_A,\quad \xi\perp H^0_A.
\]
The coordinates of $H$ are those of $dF_A$ up to a fixed invertible
linear transformation, by the first variation and the coexact equation.
The Bianchi identity gives
$d_{A+a}^*d_A\xi=-d_{A+a}^*H$. After projection to $(H^0_A)^\perp$
the operator on the left is invertible for small $a$, so $\xi$ also
belongs to the ideal. Apply Lemma~\ref{lem:square-error} to this
family using the second metric. Its new harmonic coordinate has
derivative the identity on cohomology. The two functions, pulled back
to the first coordinate system, thus differ by an element of $J_{F_A}^2$.
The observation above proves the claim.

\subsection{The critical equations of the two graphs}

Return to the marked surface of \eqref{eq:based}, with $n=3g$.
In a common graph projection at $A$ write $p=d_q S_i(q,u)$ and
$\Phi=\Phi_A=S_0-S_1$ as in \eqref{eq:phase}, subtracting its central
value. We first hold $u$ fixed. The \emph{based representation space}
$\mathcal R(X)=\Hom(\pi_1 X,G)$ will be given its real analytic
structure defined by the relators. In coordinates this means taking
the quotient by the ideal generated by the entries of each relator
minus the identity, without taking a radical.

\begin{lemma}\label{lem:critical-algebra}
The analytic germ defined by $J_\Phi$ at the origin is isomorphic to
the germ of $\mathcal R(X)$ at $A$. In particular
\begin{equation}\label{eq:kernel}
 K_A:=\ker\Phi''(0)\simeq Z^1(\pi_1 X;\Ad A),\qquad
 r:=\dim K_A=h^1_A+3-h^0_A.
\end{equation}
Here derivatives of the phase are taken in the graph variables.
The identification is induced by the two graph embeddings.
\end{lemma}

\begin{proof}
In coordinates $(q,p)$ the intersection is defined by the two systems
$p-d_qS_i=0$. Eliminating $p$ gives $J_\Phi$. Each graph ideal is also
generated by the equations $m_a=1$ for the corresponding meridians,
since their differentials have full rank along that handlebody by
Lemma~\ref{lem:slide}. More explicitly, three local coordinates of each
$m_a$ at the identity form a submersion jointly, so any analytic
function vanishing along the graph belongs to their ideal by integration
in these normal coordinates.

Set the first meridians to the identity. The remaining surface relation
makes the product of the three peripheral matrices equal to $1$.
Their product map in the three prescribed conjugacy classes is a
submersion at this triple. The fiber there is one conjugation orbit
with stabilizer the center, so fixing the triple leaves the $g$ free
generator matrices on the first side. The second meridians now give
exactly the relators of the closed manifold, since their paths and
curves lie outside the marking disk. This calculation consists of
analytic coordinate changes and eliminations of regular coordinates.
It works for any finite presentation of $\pi_1 X$. Adjoining a generator
specified by a word eliminates one free matrix by substitution, and
adjoining a consequence of the relators leaves their ideal unchanged.
Indeed the differences from the identity for products, inverses and
conjugates lie in the ideal of the original differences. These are the
Tietze moves.

Right translation of an infinitesimal representation gives a cocycle
by the product rule. Conversely a cocycle specifies variations of the
generators annihilating all the linearized relators. Coboundaries are
infinitesimal conjugations, of dimension $3-h^0_A$, and degree-one
group cohomology agrees with $H^1_A$ by the cellular description using
generators and relators. This proves \eqref{eq:kernel}.
\end{proof}

In particular the action is locally constant on the underlying
intersection. One can see this using flat families along piecewise
smooth semialgebraic paths of representations and the first variation
of \eqref{eq:slice-action}. Local flat lifts along such paths can be
constructed as below. There are only finitely many connected components
by compact semialgebraicity.

\begin{theorem}[Normal form of the pairing phase]\label{thm:effective}
For $u$ in a neighborhood of $1/2$ there are real analytic changes of
the graph variables, analytic also in $u$, in which
\begin{equation}\label{eq:normalform}
 \Phi_A \simeq Q(y)+F_A(z),\qquad
 (y,z,w)\in\R^{n-r}\times H^1_A\times\R^{3-h^0_A}.
\end{equation}
Here $Q$ is a fixed nondegenerate real quadratic form, and $w$ does
not enter the phase. On $K_A$ the differential of the $z$-coordinate
is the natural quotient onto $H^1_A$.
\end{theorem}

First split off the nondegenerate Hessian directions. For this, choose
a complement to the kernel at $u=1/2$. The rank is constant by
\eqref{eq:kernel}. The equation for stationarity in the complement
can be solved analytically, and translation by the solution leaves
a quadratic form in the complementary variables with analytic matrix
depending on all the variables. An analytic congruence reduces this
matrix to its value at the center, for instance by symmetric
elimination with nonzero pivots in a fixed diagonalizing basis.
The resulting substitution is locally invertible. We have obtained
\[
 \Phi_A=Q(y)+f(v,u),\qquad v\in\R^r,\qquad f(v,u)=O(|v|^3).
\]
On $y=0$ the components of the original $d_q\Phi_A$ generate the ideal
$J=J_{f(\cdot,u)}$ in the $v$ variables, by the chain rule. We seek a
family of connections on $X$ whose curvature lies in this ideal and
whose action is $f$ modulo $J^2$.

\subsection{Interpolation through the marked surface}

We detail the choice of flat representatives, since the intermediate
points of a vertical segment between the graphs generally have
nontrivial holonomy around the marking disk. Replace the punctures by
small boundary circles. On the marked surface choose flat representatives
$B$ on a neighborhood of the intersection point, analytic in the
parameters, with the following properties for fixed $u$.
\begin{enumerate}
\item The connection is fixed on collars of the three boundary circles.
\item On either $L_i$ it is obtained from a flat connection on the closed
surface, zero on the marking disk, by inserting there the same fixed
three-point connection.
\item The resulting closed surface connections on $L_i$ are restrictions
of flat connections on $H_i$, in product gauge near the boundary.
\end{enumerate}

Here is a construction. Base the $2g$ generators of the complement of
the disk at a point of its boundary. Their matrices determine the
required peripheral product $R$, with $R=1$ at the intersection.
Choose a local analytic section of the product map of the three
conjugacy classes through the fixed triple at $1$. Use its value at
$R$ to prescribe the three matrices. This gives local coordinates
on the marked moduli space. Indeed at $R=1$ the section is transverse
to the orbit in the space of triples, so these prescriptions cut out
a slice for simultaneous conjugation by $G/\{\pm1\}$. On the dividing
circle use a common constant connection determined by $\log R$ in a
based frame, with the sign corresponding to its orientation. When
$R=1$ the outside connection can be capped by zero. The inside
connection depends only on $R,u$ and can be fixed near each inner
circle for variations of $R$, since the individual holonomies there
remain in prescribed conjugacy classes.

For clarity, local analytic dependence here means analyticity as maps
into spaces of smooth connections of any prescribed finite regularity.
For a family of based matrices, the flat bundles can be built in a
finite good cover with constant transition functions given by words
in the matrices. To identify nearby bundles with the central one, use
the quaternionic line representation. Average local quaternionic linear
identifications by a partition of unity and divide the resulting
fiber maps by their norms. The identifications can be chosen to agree
at the central parameter, so the average stays invertible. The
normalization makes it unitary. One can prescribe the identification
on a smaller collar by giving only the collar chart weight there.
The collar identification itself is obtained by parallel transport
from a frame in which the boundary holonomy has the prescribed
logarithm. Such frames are available analytically locally by the
submersion from $G$ to each noncentral conjugacy class. The reference
bundles on the surfaces are trivial, and collar frames extend after
shrinking the collars since $\pi_1G=0$. This proves the first two
properties, with base frame fixed on the dividing circle.

Apply the same flat-bundle construction in each handlebody. The
boundary representatives have the same based holonomies as the
prescribed closed surface connections. The required based gauge is
given by comparing parallel transports and is analytic in the
parameters. At the central parameter it extends over the handlebody
by $\pi_1G=\pi_2G=0$. For nearby parameters extend the difference
from the central gauge by taking its logarithm and using a cutoff
in a collar. This gives the last property. We can use the same
construction for varying $u$ with analytic dependence on $u$, choosing
the outside and handlebody data at the central representation
independent of $u$.

On the marked representatives consider the one-form
\[
 \alpha_B(\dot B)=-\frac1{4\pi}\int_{\Sigma^\circ}
                              \Tr(B\wedge\dot B).
\]
Its differential at fixed $u$ is \eqref{eq:marked-form}, since the
variations vanish near the holes. In the common graph coordinates
$\alpha=p\,dq+d\psi$ for an analytic function $\psi$. On $L_i$ it is
the differential of the handlebody action $\mathcal S_i=2\pi\CS_{H_i}$
evaluated in the chosen trivialization. Indeed the interior variation
vanishes by flatness and the marking disk contributes zero to the
boundary variation. Let $\ell_q$ run vertically from $(q,d_qS_0)$
to $(q,d_qS_1)$. Then
\begin{equation}\label{eq:vertical}
 \mathcal S_0(q)-\mathcal S_1(q)+\int_{\ell_q}\alpha
       =\Phi_A(q,u)+\text{constant}.
\end{equation}
In fact $\mathcal S_i=S_i+\psi|_{L_i}+\text{constant}$, and the
integral cancels the two extra terms.

Now restrict to $y=0$. The endpoint displacement in $p$ is
$-d_q\Phi_A\in J$. Along the vertical segment the difference of the
connection from its initial value belongs to $J$, as does its
derivative along the segment. This follows by integrating the
differential of the analytic map $B(q,p)$, and holds in every fixed
spatial differentiability norm. Use a smooth parametrization stationary
near both ends. Replace this path by the affine interpolation of its
endpoint connections with the same time parametrization. The integral
in \eqref{eq:vertical} changes by an element of $J^2$. To see this,
write either path as $B_0+D(t)$. The integral containing
$B_0\wedge\dot D$ depends only on the endpoints, while
$D\wedge\dot D$ contains two factors from $J$. The affine interpolation
is constant on the marked disk. Replacing the fixed inner connection
by zero therefore leaves its integral unchanged and gives a path of
connections on the closed surface.

Insert this last path on $[0,1]\times\Sigma$ between the two
handlebodies with zero time component. With orientation $dt$ followed
by that of $\Sigma$, the cylinder action equals the integral of
$\alpha$, directly from $\Tr(B\wedge dt\wedge\dot B)$. Its curvature
belongs to $J$ since its difference from the initial flat connection
belongs to $J$ and both spatial and time derivatives preserve the
displayed ideal expressions. The handlebody connections themselves are
flat. The pause at the ends ensures smooth gluing. Thus we have a
family $\mathcal A(v,u)$ on $X$, with $\mathcal A(0,u)=A$, such that
\begin{equation}\label{eq:interpolation}
 \mathcal F_{\mathcal A(v,u)}\in J,\qquad
 2\pi\big(\CS(\mathcal A(v,u))-\CS(A)\big)=f(v,u)\pmod{J^2}.
\end{equation}
All action differences use continuous local lifts with value zero at
the center.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:effective}]
Lemma~\ref{lem:square-error} and \eqref{eq:interpolation} give
$F_A(z(v,u))=f(v,u)+E(v,u)$ with $E\in J^2$. Since $J\subset (v)^2$,
the two endpoint connections already agree to first order. The
first variation of the glued connection is closed and restricts on
the first handlebody to the infinitesimal representation given by the
first graph. These generator values determine the cocycle in
\eqref{eq:kernel}. Passing to the slice changes it by a coboundary,
so $D_vz(0,u)$ is the quotient $K_A\to H^1_A$. In particular it is
surjective. Complete $z$ to coordinates $(z,w)$ by adjoining
$3-h^0_A$ linear functions of $v$. The flow removing $E$ constructed
after Lemma~\ref{lem:square-error} has identity derivative at zero.
Composing the two changes gives \eqref{eq:normalform} with the
claimed differential. All ideal decompositions used in this
argument were obtained with analytic coefficients also in $u$, so
the flow and the changes of variables can be taken on one smaller
parameter neighborhood.
\end{proof}

\section{The principal density and its phase}\label{sec:density}

We determine the part of the amplitude needed before applying
singular stationary phase. There are three steps. The first-order
curve-operator formula controls the argument of each wave. Moments
of the normalized state determine its absolute square on a handlebody.
The determinant in ordinary stationary phase then turns the two
handlebody densities into torsion. Until the end of the section we
work at fixed auxiliary parameter and suppress $u$.

\subsection{Transport of the argument}

Use Weyl symbols acting on half-densities in the initial angle
coordinates. Locally trivialize the flat line in
\eqref{eq:initial-chart} by a parallel section, so the frequency of a
basis vector is $c$. We will track phases in
\[
 \mu_8=\{\exp(\ii\pi a/4):a\in\Z\}.
\]
The terms of order $h$ in the Weyl symbols are essential for this
precision.

\begin{lemma}\label{lem:weyl}
Suppose a finite skein combination has coefficients in the
multicurve basis real and even in $h$, analytic near zero. In the
initial coordinates and in coordinates transported by evolutions
generated by such combinations, its Weyl subprincipal symbol vanishes.
Real coefficients may also depend smoothly on time and on $u$.
\end{lemma}

\begin{proof}
In the initial coordinates a Fourier mode
$e^{\ii\ell\cdot q}a(p)$ in a Weyl symbol sends frequency $c$ to
$c+\ell$ with coefficient $a(hc+h\ell/2)$. Thus
\eqref{eq:midpoint}, the first-order formula of \cite{Det}, gives
the assertion for multicurves. The shifts on the three edges held
fixed are zero. A conjugation of the matrix entries in the choice of
crossing convention conjugates both sides of the midpoint identity.

We verify preservation under the transport of
Proposition~\ref{prop:transport} directly in its finite system of
symbol equations. A reflection in the surface reverses the order of
a product and replaces $h$ by $-h$ in its structure coefficients.
Those coefficients at $-h$ are the complex conjugates of the ones
at $h$. For a generator $H$ as in the statement and a simple curve
$T_a$, it follows that $(\ii/h)[H,T_a]$ also has real even
coefficients. In \eqref{eq:poly} represent its value at zero by a
real polynomial in the trace generators and lift each monomial by
averaging all orders of its factors. Real polynomials suffice by
taking real parts in the multicurve basis at $h=0$. The symmetrized
lift again has real even coefficients. Its difference from the
commutator expression is therefore $O(h^2)$ in that basis and in
operator norm.

The order-$h$ Poisson terms in a symmetrized Weyl product cancel
in pairs. Hence, if the leading system for the transported generators
is $\dot t=P(t)$, the system for their Weyl subprincipal coefficients
is $\dot t^{(1)}=DP(t)t^{(1)}$. The initial data are zero. The same
symmetrization for the skein being transported proves the lemma.
\end{proof}

All the generators needed for the marked-surface construction can be
taken as in Lemma~\ref{lem:weyl}. They are real combinations of
simple curves, the identity and the real parts $R$ from
\eqref{eq:real-slide}. For the latter, taking the real part averages
the coefficients of a diagram and its reflection. The coefficients in
the interpolation of Hamiltonians across the filling disk are
independent of $h$. In particular, in \eqref{eq:comparison} the
integrand defining the generator of the comparison has zero Weyl
subprincipal symbol, hence so does the integral. A smooth real
function of a simple curve operator has the same property. For
example, the first-order equation for the symbol of its resolvent
has zero source since the Poisson bracket of the principal symbol
with a function of itself vanishes. This applies to the twist
Hamiltonians near the common point.

\begin{lemma}\label{lem:root}
After extracting the common scalar $c_{k,j}$ and the actions in the
two local waves of \eqref{eq:pair-integral}, their principal
half-densities can be taken positive up to constant factors whose
ratio lies in $\mu_8$.
\end{lemma}

\begin{proof}
Start with \eqref{eq:scalar}. Write $\eta$ for the momentum and
$p$ for the principal symbol of $R$ as in \eqref{eq:real-slide}.
On the graph $\eta=dS$ the coefficient of $h$ in the application of
$R$ to a wave with principal half-density
$\sigma$ is
\[
 \frac1{\ii}\mathcal L_{X_p}\sigma ,
\]
since the derivative part on the graph is
$\partial_\eta p(q,dS)\cdot\partial_q$ and the zero-order part is
one half of the divergence of this vector field, both multiplied by
$1/\ii$. These follow by Taylor expansion in the Weyl kernel, with
the subprincipal term zero by Lemma~\ref{lem:weyl}. The principal
symbol vanishes along the graph. Equation \eqref{eq:real-slide}
therefore gives
\[
 \mathcal L_{X_p}\sigma=\ii B_0\sigma.
\]
Here $B_0$ is purely imaginary since $B^*=-B$. To obtain the
identity for the principal wave, divide the equations by the common
scalar, whose modulus is bounded below by \eqref{eq:norm-symbol},
and compare the terms of order $h$ along meshes tending to each
fixed $u$.
The fields span the tangent space. With the normalization at the center the imaginary part of the
half-density solves a homogeneous real equation along each such
field and starts at zero. The half-density is consequently positive
on a connected neighborhood.
The scalar transport in \eqref{eq:along} likewise multiplies the
principal amplitude by a positive function, since its generator has
real principal symbol.

For a unitary evolution $\ii h\dot w=K_sw$ with vanishing Weyl
subprincipal symbol, the same computation after solving the
Hamilton--Jacobi equation gives transport of the half-density by
the classical flow. While the image stays graphical in one projection
this introduces just the positive square root of the absolute
Jacobian of the inverse map. This accounts for the short pieces of
the twist evolutions and of the adjoint comparison evolution.
The changes of projection can be made with linear substitutions,
real quadratic phases and partial Fourier transforms having positive
normalization $(2\pi h)^{-d/2}$ in $d$ variables. Whenever one graph
is written in a new transverse projection, ordinary stationary phase
then introduces a positive Jacobian factor and
$\exp(\ii\pi\,\sgn H/4)$ for a real nonsingular Hessian $H$.
For instance a partial Fourier transform has phase $S(q)-q'\cdot
\eta'$ in the transformed variables $q'$, and transversality is
exactly invertibility of $S_{q'q'}$. A general pair of transverse
graph projections can be compared this way by choosing linear bases
adapted to the intersection of their vertical spaces, then using a
quadratic shear to align the complementary directions. In these bases
one only exchanges coordinates and momenta in the transverse block.
The common translation to the central point and the initial linear
coordinates are used on both states. All subsequent changes at a
fixed center have phase zero there in centered coordinates.

For precision, two products of these elementary unitary changes
implementing the same centered linear map can differ only by a
factor in $\mu_8$. Indeed their quotient commutes with all
translations and modulations by direct conjugation of the Weyl
operators. It is therefore scalar, since commuting with modulations
makes it a multiplication operator and translation invariance
makes that multiplier constant. Choose a linear Lagrangian whose
images under all the partial products of this quotient are graphs.
This is a finite set of open dense transversality conditions. Apply
the quotient to the exponential of the corresponding homogeneous
quadratic phase with amplitude one, as a tempered distribution.
Every Fourier step is a nonsingular Fresnel integral and gives
exactly a positive multiple of an eighth root times the new
quadratic exponential. The final quadratic form is the initial
one and the scalar has modulus one. This proves the assertion
and covers inverse evolutions as well.

The scalar corrections to the twist exponentials tend to $1$.
The center actions have been accounted for by \eqref{eq:disk-area}
and \eqref{eq:phase}. In the pairing the two copies of $c_{k,j}$
give $|c_{k,j}|^2$. The remaining signatures are locally constant,
including in the auxiliary parameter after shrinking the chart.
This proves the claim.
\end{proof}

\subsection{The probability measure of a handlebody state}

Let $\lambda_i$ on $L_i\simeq G^g$ be product Haar probability
measure in free generator coordinates. The choice of free basis does
not affect this measure, by invariance under permutations, inversions
and elementary Nielsen multiplications. We determine the measure
of a state by testing against fixed diagrams. The only
level-dependent colors left after the calculation enter through
three ordinary meridian eigenvalues.

\begin{lemma}\label{lem:haar}
Let $T$ be a fixed surface skein, with principal function $t$. For
any sequence of admissible colors with $j/k\to u_*$,
\begin{equation}\label{eq:haar}
 \lim_{k\to\infty}\langle T v_i,v_i\rangle
          =\int_{L_i(u_*)}t\,d\lambda_i .
\end{equation}
In any of the local graph representations of the normalized state,
the absolute square of its principal half-density, including the
leading value of $|c_{k,j}|^2$, is $\lambda_i$.
\end{lemma}

\begin{proof}
By linearity and resolution into ordinary strands it suffices to use
a fixed link in the surface collar. The moment is the ratio of two
evaluations on the double of the same handlebody, with and without
the link, both with the doubled tripod. Cut the double along the
$g$ spheres obtained by doubling a complete meridian disk system
disjoint from the tripod. The numbers $m$ of ordinary strands
crossing the various spheres are fixed. The cut manifold is a
three-sphere with $2g$ balls removed.

We spell out the contractions used in regluing. On each cut sphere
the vacuum space with $m$ ordinary ends is zero for odd $m$. For
$m=2a$ and sufficiently large $k$ the dimension is the number of
noncrossing pairings of $2a$ ends. Indeed by the colored splitting
and three-point rules \cite[Theorems 1.14 and 1.15]{BHMV} it counts
paths with steps $\pm1$ from zero to zero staying nonnegative, and
the upper level constraint is inactive for fixed $m$. The noncrossing
pairings in a ball give states indexed by these paths. Gluing two
balls evaluates their pairing as the empty three-sphere factor times
the bracket of the closure. In compatible opposite boundary
coordinates write
\[
 G_m(h)_{PQ}=\big(-2\cos(\pi h)\big)^{\,b(P,Q)},
\]
where $b(P,Q)$ counts the circles of the planar closure. Any
boundary parametrizations can be chosen for the two copies provided
they match under regluing. We verify below that $G_m(0)$ is
nonsingular. Thus the states form a basis for large $k$.
The sewing axiom inserts the inverse pairing, which amounts to
capping the two copies by $P,Q$ and summing with coefficients
$(G_m(h)^{-1})_{PQ}$. The empty three-sphere factors cancel in
the moment, since the same rule for $m=0$ uses the one-by-one
matrix $(1)$. The pairing here is the contraction of opposite
boundary states, so any scalar from the gluing of the underlying
manifolds is common to the numerator and denominator.

After capping, the ordinary strands form a fixed link in the
complement of the planar theta graph in $S^3$. Removing small
balls about its vertices leaves $S^2\times[0,1]$ with the edges
running vertically at three points. Removing tubes about the edges
therefore gives a pair of pants times an interval. Resolve the
link in that thickened surface. Each essential
simple curve runs around one leg, and its action on that leg is
$-2\cos(\pi j/k)$ by the meridian eigenvalue
\cite[\S5.8]{BHMV}. Contractible curves give $-2\cos(\pi h)$.
The evaluation of the theta graph itself cancels. The resulting
finite formula has a limit obtained by using the bracket at $-1$
and evaluating the three peripheral curves at $-2\cos(\pi u_*)$.
On the pair of pants this is the negative-trace evaluation at the
prescribed triple. Indeed the trace identity
$\Tr U\,\Tr V=\Tr(UV)+\Tr(UV^{-1})$ gives the crossing relation
with negative traces at $-1$, and the values on the simple curves
determine all evaluations.

To identify the inverse pairings at the limit use $W=\C^2$ with
its determinant alternating form $\epsilon$. Taking $\epsilon$ as
cap and its inverse tensor as cup gives a circle of value $-2$
and the two straightening identities. The tensors of noncrossing
pairings form a basis of $(W^{\otimes m})^G$. For independence expand
them in words in the two basis vectors. The lexicographically first
word of a pairing puts the first vector at each left end and the
second at each right end. These words are distinct since matching
parentheses recover a noncrossing pairing. The dimension is the
same path count by
\[
 W\otimes\operatorname{Sym}^b W\simeq
 \operatorname{Sym}^{b+1} W\oplus\operatorname{Sym}^{b-1} W
\]
with the last summand omitted for $b=0$. The cap tensors similarly
form a basis of invariant covectors. Their pairing with the cup
tensors is perfect by complete reducibility, and has matrix $G_m(0)$
by planar contraction. This proves the needed invertibility.

In particular the sum of cups times inverse matrix times caps is
the equivariant projection onto $(W^{\otimes m})^G$. This is exactly
$\int_G U^{\otimes m}\,dU$ for Haar probability. To see how it
enters the negative-trace evaluation, cut out a short product
neighborhood of each sphere. In frames fixed on the two faces the
parallel transport across the product is a single matrix $U$ on
all $m$ strands, or $U^{-1}$ in the reverse direction. Use the
dual representation for reversed strands, identified with $W$ by
$\epsilon$, so that the operator across the product is
$U^{\otimes m}$.

For an explicit sign check, draw the remaining arcs in the plane
with their transport matrices indicated along them. Matrices slide
past cups and caps with inversion by $U^{\mathsf T}\epsilon U=\epsilon$.
Use minus the flip at crossings. This is minus the sum of the two
smoothings since the operator cup times cap is the flip minus the
identity. Hence the contraction agrees with negative traces on
all closed diagrams. Indeed the trace identity gives the same
crossing reduction, and a planar closed strand with total transport
$U$ contracts to $-\Tr U$. We can therefore replace each
$U^{\otimes m}$ under Haar integration by the sum of cups times
inverse Gram matrix times caps. This gives exactly the capping
formula obtained in the limit, including zero if any $m$ is odd.
The $g$ independent integrations, one
per sphere, are precisely over the holonomies of the free generators
dual to the disk system. In the ball containing the tripod the
three meridians have the prescribed product-one holonomies. This is
the parametrization of $L_i$ in \eqref{eq:based}, which proves
\eqref{eq:haar}.

To read off the density in a given chart, use one of the positive
cutoffs \eqref{eq:cutoffs} there, denoted by $A_x$. The limit
\eqref{eq:haar} extends to $A_x T A_x$. Indeed the classes of
these operators belong to the commutative $C^*$-algebra of the
trace generators in the norm quotient of Lemma~\ref{lem:global-limit}.
The vector state on any converging subsequence of moments is determined there by the dense trace
polynomials. More explicitly, the limit functional on those
polynomials is integration against the image of $\lambda_i$ in
the compact box of trace coordinates. It is supported on the joint
spectrum, since it extends with norm one in the quotient norm.
Polynomial approximation and the transported principal functions
therefore give the integral of $\chi_x^2t$, with $\chi_x$ the
principal function of $A_x$. On the other hand, using the local
wave on both sides of the same pairing gives the integral of
$\chi_x^2t$ against the absolute square of the principal
half-density of the state. The cutoff localizes both arguments
to the chart. Trace polynomials separate points of the marked
space, hence the measures agree where $\chi_x>0$. We can choose
such cutoffs about any point of the graph patch. This proves the
last assertion.
\end{proof}

\begin{proposition}[Phase and modulus in a graph chart]\label{prop:phase-density}
In a common graph projection, let $\lambda_i=\ell_i(q)|dq|$
denote the projected handlebody probabilities. At a point of the
intersection the principal density in the integrand of the
normalized pairing, including the leading anomaly but before the
factor $\D_k^{g-1}$, is
\begin{equation}\label{eq:graph-density}
 \zeta\,\chi\,\sqrt{\ell_0\ell_1}\,|dq|,\qquad \zeta\in\mu_8 .
\end{equation}
Here $\chi$ is the product of the principal functions of the
localization and any insertion. The root $\zeta$ is constant in a
sufficiently small connected chart. Without insertion the
partition of \eqref{eq:partition} gives a nonnegative weight
which is positive at the center. The principal density throughout
the graph projection, even off the intersection, has this constant
phase wherever its weight is positive.
\end{proposition}

\begin{proof}
Apply Lemmas~\ref{lem:root} and \ref{lem:haar}. The anomaly in
\eqref{eq:ball} has leading value in $\mu_8$. For a term of
\eqref{eq:partition} the two local multipliers are the symbol of
$A_x$ on the first graph and the reciprocal symbol of the positive
operator in \eqref{eq:positive-Q} on the second. They are real
nonnegative and their product is positive at the center. This
description distinguishes the two points over $q$ when the graphs
have yet to meet. At a common point any additional operator with
the local calculus contributes its principal function there.
\end{proof}

\subsection{Torsion on the kernel}

Use the inner product $-\Tr(xy)/2$ fixed above, so that the
bi-invariant metric on $G$ has volume
\[
 V_G=2\pi^2.
\]
We give the density convention explicitly. If $D(E)$ denotes the
one-dimensional space of densities on a real vector space $E$, take
the cellular Euclidean element of
$\bigotimes_i D(C^i(X;\Ad A))^{(-1)^{i+1}}$, with exponent $-1$
meaning the dual line. Transfer it to
$\bigotimes_i D(H^i_A)^{(-1)^{i+1}}$ by the determinant isomorphism,
that is, cancel each space of coboundaries against the quotient
mapping isomorphically to it in the preceding degree. This is the
absolute Reidemeister torsion. We use the convention of
\cite[\S3]{CM2} with half their Lie algebra inner product. Use the
Euclidean density of $H^0_A\subset\mathfrak g$ and its dual under
Poincar\'e duality to trivialize the factors for $H^0_A,H^3_A$.
Identifying $H^2_A$ with $(H^1_A)^*$ leaves a positive element of
$D(H^1_A)^{\otimes2}$. Write $\tau_A^{1/2}$ for its positive square
root.

By \eqref{eq:kernel} there is a natural exact sequence
\begin{equation}\label{eq:kernel-sequence}
 0\longrightarrow\mathfrak g/\mathfrak g_A
 \longrightarrow K_A\longrightarrow H^1_A\longrightarrow0,
 \qquad \mathfrak g_A=H^0_A .
\end{equation}
Let $|d\xi|$ denote quotient Euclidean density in the first term.
The sequence makes $|d\xi|\,\tau_A^{1/2}$ a density on $K_A$.

\begin{theorem}[Principal density on the Hessian kernel]\label{thm:torsion}
Apply ordinary stationary phase in the $y$ variables of
\eqref{eq:normalform} and include the factor $\D_k^{g-1}$ for
$Z_k$. Remove $e^{2\pi\ii k\CS_X(A)}k^{d(A)}$. Before integrating in
the remaining variables, the principal density at the center, with
localizing symbol one and empty insertion, is
\begin{equation}\label{eq:torsion}
 \zeta_A\, V_G^{(1-r)/2}\,|d\xi|\,\tau_A^{1/2},
 \qquad \zeta_A\in\mu_8 .
\end{equation}
Here the remaining tangent space is identified with $K_A$.
In particular the formula includes directions which are obstructed
as deformations of the representation.
\end{theorem}

\begin{proof}
We first identify the bilinear form controlling the Gaussian
determinant. In right-translated free generator coordinates put
$E_i=T_A L_i=\mathfrak g^g$, and define
\[
 B:E_0\longrightarrow E_1^*,\qquad B(x)(y)=\pi\omega(x,y).
\]
We claim that the cellular cochain complex of the handle decomposition,
in isometric identifications of the cells and up to orientation signs,
is
\begin{equation}\label{eq:heegaard-complex}
 \mathfrak g\xrightarrow{\delta_0}E_0
   \xrightarrow{B}E_1^*\xrightarrow{\ \pm\delta_1^*\ }\mathfrak g^* ,
\end{equation}
where $\delta_i$ differentiates simultaneous conjugation on side $i$.

Take the zero- and one-handles from $H_0$, the two-handles from the
meridian disks of $H_1$ and the three-handle from its remaining ball.
The corresponding dual zero- and one-handles are those of $H_1$.
Use base paths in each cut ball from the marking disk to the faces
of its meridian disks. Free generators crossing the respective disks
once give the cellular one-cochain coordinates, up to an orientation
and an adjoint rotation for each edge. Their coboundary from degree
zero is $\delta_i$ up to sign. Pairing primal and dual cells by their
single intersections, using parallel transport to identify the
coefficient fibers there, gives the dual bases in complementary
degrees. The incidence maps are transposes up to sign, since reversing
an incidence path inverts its orthogonal transport. This gives the last
arrow in \eqref{eq:heegaard-complex} and induces the ordinary twisted
Poincar\'e pairing on cohomology.

The middle coboundary applied to $x$ differentiates the attaching
holonomies, namely the second meridians, at the identity. Indeed the
product rule for an attaching word adds the edge variations transported
by the preceding segments, which are the twisted incidences in the
cellular differential. To see the normalization in $B$, choose disjoint
bicollars of the second meridian disks and parallel frames on them.
In such a collar a variation in the second handlebody can be represented
by $y_j\rho(t)\,dt$ in the parallel frame, where $t$ is the transverse
coordinate, the function $\rho$ is supported in the interior of the
transverse interval and $\int\rho=1$. Extend by zero and sum over
the disks. These forms are covariantly closed. A dual generating loop
crossing one collar once measures exactly its vector $y_j$, with the
sign and parallel transport of the chosen generator. Paths to the
collars can be taken in the cut ball outside the supports. This realizes
arbitrary second-side variations in the based coordinates.

On the boundary annulus pair this form with a first-side variation
representing $x$. Integrating the latter around the meridian in the
parallel frame gives its linearized holonomy up to the common sign
for differentiating parallel transport. It is independent of $t$
by covariant closedness on the annulus. Transverse integration
therefore gives the pairing of this differential with $y_j$.
This is precisely the identification with the dual cell, using the
same parallel frame. Both variations can be taken zero on the marking
disk, and
$\pi\omega(x,y)=-\tfrac12\int_\Sigma\Tr(x\wedge y)$
in the form representatives. Thus the inner product used in this
calculation is exactly the cellular one. Choosing compatible
orientations, or reversing the overall incidence sign, proves the
claim.

The two kernels of $B$ and its transpose identify with the same
space $K_A$ through their respective graph embeddings, since both
tangent spaces are Lagrangian. Their quotients by the images of
$\delta_i$ identify with the same $H^1_A$ by restriction from $X$.
Choose a basis $\mathbf k$ of $K_A$, and complete its images in
$E_i$ by lists $\mathbf e_i$. Write $J_i$ for the absolute Euclidean
volume of $(\mathbf k,\mathbf e_i)$ in $E_i$ and $B_\perp$ for the
square pairing matrix $B(\mathbf e_0,\mathbf e_1)$. Then
\begin{equation}\label{eq:torsion-determinant}
 (|d\xi|\,\tau_A^{1/2})(\mathbf k)
       =\left(\frac{J_0J_1}{|\det B_\perp|}\right)^{1/2}.
\end{equation}
For the determinant calculation take $\mathbf k$ first to consist
of the images of an orthonormal basis of
$\mathfrak g/\mathfrak g_A$, followed by lifts of a basis of $H^1_A$.
In degree one the adapted volume is $J_0$. In degree two take the
basis dual to $(\mathbf k,\mathbf e_1)$ in reverse blocks. The
first block, dual to $\mathbf e_1$, spans the image of $B$.
Replace it by $B\mathbf e_0$, multiplying the volume by
$|\det B_\perp|$. The next block projects to the cohomology basis
dual to the chosen one in degree one. The last maps to the dual
of the orthonormal quotient basis in degree three. Thus the adapted
volume in degree two is $|\det B_\perp|/J_1$. The degree-zero and
degree-three volumes are one after the specified trivializations.
The alternating product gives \eqref{eq:torsion-determinant} after
taking the square root. Both sides have the same basis covariance.

Finally, in graph coordinates the symplectic pairing of
$(a,S_0''a)$ with $(b,S_1''b)$ is $\Phi''(a,b)$ in the convention
$dp\wedge dq$. Use the same complementary base vectors for the two
lists $\mathbf e_i$, and put $m=n-r$. The complementary Hessian
has absolute determinant $\pi^{-m}|\det B_\perp|$ in this basis.
By \eqref{eq:graph-density} the two normalized probabilities
give $V_G^{-g}\sqrt{J_0J_1}$ on the full basis. Ordinary stationary
phase multiplies this by
\[
 k^{-m/2}(2\pi)^{m/2}
 \frac{\pi^{m/2}\exp(\ii\pi\,\sgn Q/4)}{\sqrt{|\det B_\perp|}} .
\]
The outer factor $\D_k^{g-1}$ has leading term
$k^{(n-3)/2} V_G^{(1-g)/2}$. Thus the power is $(r-3)/2=d(A)$,
and after \eqref{eq:torsion-determinant} the numerical factor is
\[
 V_G^{-g} V_G^{(1-g)/2} (2\pi^2)^{(n-r)/2}
          =V_G^{(1-r)/2}.
\]
The signature contributes an eighth root. The last assertion of
Theorem~\ref{thm:effective} identifies the quotient coordinate with
the cohomology coordinate without further linear rescaling.
\end{proof}

On a clean component of constant orbit type, integration over
conjugations in \eqref{eq:torsion} contributes
$\vol(G/G_A)$, with $G_A$ the stabilizer. Indeed the density on
the first term of \eqref{eq:kernel-sequence} translates to the
invariant quotient density and the torsion factor is equivariant
under conjugation. For irreducible, noncentral abelian and central
representations these volumes are $\pi^2,\pi,1$, respectively.
For example, if $h^1_A=0$, the moduli of the coefficients for the
three types, with the factor $k^{d(A)}$ removed, are respectively
\[
 \tfrac12\tau_A^{1/2},\qquad 2^{-1/2}\tau_A^{1/2},\qquad
 \sqrt2\,\pi\,\tau_A^{1/2}.
\]
To use this calculation over an entire component we still need the
agreement of the argument on overlapping charts. We prove that
agreement below, also for some singular contributions.

\section{Residues and the size of a contribution}\label{sec:poles}

The change of variables \eqref{eq:normalform} removes the auxiliary
parameter from the phase. We first perform the remaining integrations
that are regular in this model. This gives a formula on cohomology
at every order. We then address two issues in using the formula,
the agreement of local coefficients and the detection of a term that
survives summation.

\subsection{The local integral and the auxiliary parameter}

\begin{proof}[Proof of Theorem~\ref{thm:model}]
Apply \eqref{eq:normalform} to \eqref{eq:pair-integral}, with the
outer factor $\D_k^{g-1}a(h)$ of \eqref{eq:ball} in the normalization
\eqref{norm}. Choose the support of each chart in the domain of the
normal form and small enough for Lemma~\ref{lem:analytic} applied to
$F_A$. Use ordinary stationary phase in $y$, with $(z,w,u)$ as
parameters. The Hessian in $y$ is constant and invertible. Its
stationary phase expansion has smooth compactly supported coefficients
in the parameters and uniform remainders with any prescribed number
of derivatives. For example, after Fourier transforming the
$y$-amplitude, the exact Gaussian integral contributes the signature
and determinant factor of Theorem~\ref{thm:torsion} and the multiplier
$\exp(-\ii h\,\eta^t(Q'')^{-1}\eta/2)$ in frequency $\eta$.
Taylor expansion under the integral is justified by uniform rapid
decay with all parameter derivatives.

Integrate the resulting densities in $w$. At a mesh value of $u$
we have obtained a contribution
\begin{equation}\label{eq:local}
 e^{2\pi\ii k\CS_X(A)} k^{d(A)}
 \int_{H^1_A}e^{\ii k F_A(z)}\, b_A(z,u,h),\qquad
 b_A(z,u,h)\sim\sum_{j\geq0}h^j b_{A,j}(z,u).
\end{equation}
The power follows from $(n-3)/2-(n-r)/2=d(A)$.
The index $j$ inside the amplitude expansion counts orders in $h$.
As usual,
an identity with such symbols can be read by truncation at arbitrary
orders, or with smooth asymptotic sums of the compactly supported
coefficients. The signature and change of variables have constant
phase at principal order. By Proposition~\ref{prop:phase-density},
with the positive partition and empty insertion the resulting
$b_{A,0}$ is an eighth root of unity times a nonnegative density
strictly positive at zero after removing that root. Its value
\emph{before} integration in $w$ is given by \eqref{eq:torsion}
times the localizing weight. To obtain a localized pairing with weight
one at a specified point, use a single cutoff of
\eqref{eq:cutoffs} equal to one there in place of the partition.
More generally one can multiply either argument in this pairing
by any operator with the transported local calculus. The same
calculation uses only the waves in the cutoff chart.

One may now average the amplitude in $u$ with $\rho(u)\,du$ as in
\eqref{eq:odd-poisson}. This proves the asserted local form.
Equivalently one may compute all the collected coefficients by
setting $u=1/2$ in the amplitudes. We justify this latter rule since
it allows direct use of the centered density. Before averaging, apply
Lemma~\ref{lem:analytic} to $F_A$ in \eqref{eq:local}. The candidate
powers and logarithmic degrees are independent of $u$. The coefficients
are smooth in $u$ and the remainders uniform, by the finite-derivative
estimates in that lemma. For any two interior parameters $u_0,u_1$,
at every level take admissible odd colors with ratios tending to
$u_0,u_1$, respectively. The two sums represent the same closed
invariant. Order the pairs (power, logarithmic degree)
lexicographically from largest to smallest. Divide the difference
by the largest monomial. The exponential sum of the differences
of its limiting coefficients at $u_0,u_1$ tends to zero, hence each
difference is zero by Section~\ref{sec:unique}. Since the two targets
were arbitrary, these coefficients are constant throughout the
interval and can be subtracted \emph{exactly} on both meshes.
Continue by induction. Only finitely many steps precede any fixed
order. Thus the sum of the fixed-parameter integrals has the same
expansion to all orders, and hence differs by $O(k^{-\infty})$
from the invariant. The proof works unchanged with a fixed skein
away from the auxiliary ball. This completes the proof, including
the freedom to compute at a fixed parameter.
\end{proof}

We use $u=1/2$ below and omit it from \eqref{eq:local}. For
$F_A\not\equiv0$ the explicit rule for its $j$-th amplitude at a
positive pole $\lambda$ is
\begin{equation}\label{eq:local-residue}
 -e^{2\pi\ii k\CS_X(A)} k^{d(A)-j-\lambda}
   \sum_{a\geq1}\big[(w-\lambda)^{-a}\big]L(w;b_{A,j})
                          \frac{(-\log k)^{a-1}}{(a-1)!},
\end{equation}
with $L$ from \eqref{eq:signed-zeta} for the reduced action.
For $F_A\equiv0$ we simply use $\int b_{A,j}$ at power $d(A)-j$.
Both rules involve only finitely many operations on the amplitudes
at any specified order. In particular the calculation for an
identically zero residual phase is the ordinary clean calculation.
Indeed in the coordinates of \eqref{eq:normalform} the critical set is
$\{y=0,\ dF_A(z)=0\}$. Its tangent space in the linearized equations
at the center is the entire $(z,w)$ space. If it is a smooth
submanifold with this tangent space it contains a neighborhood in
$\{y=0\}$, so $F_A$ vanishes identically as a germ. The converse
follows from the same coordinates.

\subsection{Agreement on a stratum and symmetry}

We give a local comparison that also applies when a logarithmic
coefficient is a measure on a stratum of a singular intersection.
At $u=1/2$ the critical space is naturally identified with
$\mathcal R(X)$ via \eqref{eq:based}. The comparison uses all
marked surface traces, which separate points even before quotienting
the representations of $X$ by conjugation.

\begin{lemma}\label{lem:overlap}
Suppose $S\subset\mathcal R(X)$ is a connected smooth stratum of
constant action $c$. Suppose that in neighborhoods covering $S$
the leading local rule, after removing the exponential, is of the
same order $k^\alpha(\log k)^d$ for all charts, in the following
sense. For an operator localized in the chart the coefficient at
that order is
\[
                   \int_S t\,\sigma ,
\]
where $t$ is its principal function on the intersection and
$\sigma$ is a smooth positive density times a locally constant unit
complex number on the part of $S$ in the chart. There are no higher local
terms for such operators. Then the densities agree on overlaps,
and the phase of the resulting density is constant on $S$.
The partition \eqref{eq:partition} integrates this density with
total weight one wherever the rule applies to all contributing
charts.
\end{lemma}

\begin{proof}
In two charts take cutoffs $A_x,A_y$ of \eqref{eq:cutoffs}, with
principal functions $\chi_x,\chi_y$ positive about a point of
overlap. Within each chart they can be centered at the preimage
of any such point by changing the centers in the trace and pants
cutoffs while keeping the transporting operator fixed. The supports
can be taken in arbitrarily small neighborhoods of that point.
For any fixed marked surface skein $T$ compare
the two computations of
\[
 \D_k^{g-1}a(h)\langle A_y T A_x v_0,v_1\rangle .
\]
In the $x$ chart use $A_x$ to localize the pairing and transport
$T^*A_y$ on the other argument. In the $y$ chart use $A_y$ to
localize and transport $T A_x$ on the first argument. All these
operators have the local calculus there by concatenation of the
evolutions. In both calculations only the waves in the chart
are needed, by the one-sided estimates for a localized operator.
Divide by $e^{2\pi\ii kc}k^\alpha(\log k)^d$ and take the limit
along $k=4a+2$, $j=2a+1$, so that $u=1/2$ exactly. This single
progression suffices since the localized pairing has only the
action $c$.

The two results integrate $\chi_x\chi_y t$ against their respective
densities. The skein $T$ may involve the markings in this comparison,
which only uses equality of two computations of a matrix element.
Trace polynomials are dense in the continuous functions on the
compact marked space. Therefore the two weighted measures agree.
The cutoffs may be chosen positive near each point of the overlap,
and positivity of the underlying densities then identifies the
constant arguments. Connectedness propagates the equality of
arguments. Finally, on the intersection all the slide symbols in
\eqref{eq:positive-Q} vanish. The principal factors of the partition
are consequently $\chi_x/\sum_y\chi_y$, summing to one.
\end{proof}

For a nonclosed stratum one can first apply this argument in small
charts about its interior points. In any larger chart with a leading
measure extending to the frontier, the same double localization
identifies its restriction to $S$ with the density just constructed.
Thus to extend the integration rule to the larger charts it suffices
to check local integrability and absence of additional mass at the
frontier.

\begin{corollary}[Orientation-preserving symmetry]\label{cor:symmetry}
Suppose a leading order at action $c$ for all fixed framed link
insertions is given by integrating their principal functions against
a finite measure as in Lemma~\ref{lem:overlap}, or a finite sum of
such measures. Its pushforward to $\mathcal R(X)/G$ is invariant
under orientation-preserving self-homeomorphisms of $X$. In
particular two compact components exchanged by such a symmetry,
with disjoint images in the quotient separated from the other
contributions, have equal integrals.
\end{corollary}

\begin{proof}
Isotope the link off the two handlebody spines and into the
Heegaard collar, and choose the auxiliary ball away from it.
Indeed each handlebody with its spine deleted is a boundary collar.
One may fix the splitting and the auxiliary disk in advance by
moving the link in the collar away from a small vertical ball.
Its principal function on the intersection is the product of the
negative holonomy traces of the components. Changes of framing
have leading factor one by \eqref{eq:annular}. Naturality of the
closed invariant with link and uniqueness of its expansion give
equality of the integrals for the link and its image under the
homeomorphism. Any finite list of group words can be realized by
disjoint framed circles, by general position in dimension three.
The resulting trace polynomials separate conjugacy classes. For
example the scalar parts, pairwise inner products and scalar triple
products of the quaternionic generators determine their imaginary
parts up to a simultaneous rotation and are recovered from traces of
words of length at most three. The Stone--Weierstrass theorem now
gives equality of the pushed-forward measures.
\end{proof}

\subsection{Bounds at a fixed action}

\begin{theorem}\label{thm:bounds}
Fix $c\in\CS(X)$ and set $D_c=\max_{\CS_X(A)=c}d(A)$. Every term
of $Z_k$ at $c$ has exponent at most $D_c$. At $D_c$ there are no logarithms,
and only clean components with $d(A)=D_c$ contribute. Each such
connected component contributes a nonzero coefficient. In particular
the bound is attained if there is exactly one such component. At
every order the logarithmic degree at $c$ is at most
\begin{equation}\label{eq:log-bound}
 \max\big(\{0\}\cup
   \{h^1_A-1:\CS_X(A)=c,\ F_A\not\equiv0\}\big).
\end{equation}
Consequently
\[
 |Z_k(X)|=O_X(k^{\max_A d(A)}),\qquad
 D(X)\leq\max(0,3g_H(X)-1).
\]
If every point at $c$ is clean, the entire series at $c$ has only
half-integral powers and no logarithms.
\end{theorem}

\begin{proof}
For a nonzero reduced action every $\lambda$ in
\eqref{eq:local-residue} is strictly positive, and $a\leq h^1_A$
by Lemma~\ref{lem:analytic}. For $F_A\equiv0$ the local rule
is an integer inverse-power series after extracting $k^{d(A)}$.
These facts prove the exponent and logarithmic bounds locally.
The compact representation space has only finitely many action
values, so neighborhoods can be taken to separate these values.
Summing the local bounds proves the asserted estimates at $c$ and
the global growth estimate. The kernel dimension $r$ in
\eqref{eq:kernel} is intrinsic. A presentation from a splitting of
minimum genus uses $g_H(X)$ generators. A cocycle is determined by
its values on those generators, so $h^1_A\leq r\leq3g_H(X)$,
which gives the last logarithmic bound.

It remains to check that the maximal clean pieces close up and that
each has nonzero coefficient. On a connected part of the clean locus
the dimension $r$ is locally constant. Let a component of this locus
with $r=2D_c+3$ have a limit point $A$. The kernel dimension at
$A$ is at least $2D_c+3$ by upper semicontinuity and at most this
number by maximality at the same action. In the normal form centered
at $A$, the nearby clean piece therefore contains an open subset
of the $r$-dimensional space $\{y=0\}$. Analyticity forces $dF_A$
to vanish on the whole connected coordinate neighborhood. The
intersection is clean there and $A$ belongs to the same component.
Thus that component is compact and open in the representation
space. On it ordinary stationary phase gives the rule of
Lemma~\ref{lem:overlap} with density \eqref{eq:torsion} and with
no higher terms in the ordering. The density has constant phase
and positive modulus everywhere. Its integral is nonzero. One
can cover these components separately from the remaining points,
since they are connected components of a compact semialgebraic set.
This also proves the uniqueness case.
\end{proof}

There is a sharper local estimate which uses unsigned integrability.
For a nonzero germ $F_A$ let $\lambda_A$ be the local integrability
threshold of $|F_A|^{-w}$ at zero for real $w$, and let $m_A$ be the
order of the first pole of $P_++P_-$, using a nonnegative smooth
density supported sufficiently near zero and positive there.
In a resolution as in Lemma~\ref{lem:analytic}, $\lambda_A$ is the
minimum of $\nu_i/N_i$ over divisors with $N_i>0$ having a real point
over the origin. The number $m_A$ is the maximum number of these
minimizing divisors meeting at one point over the origin. To verify
this, choose charts around the compact fiber so that only the
divisors through each chart center occur in that chart. Properness
allows restriction to their union by shrinking the original support.
The integrals \eqref{eq:orthant} converge for $w<\lambda_A$ and are
$O((\lambda_A-w)^{-m_A})$ as $w$ increases to $\lambda_A$. At a
point realizing the maximum, bound the positive smooth factor from
below on a smaller box and keep the nonminimizing variables in fixed
interior subintervals. The integral in each minimizing coordinate
gives a lower bound proportional to $(\lambda_A-w)^{-1}$. This proves
both claims and independence from the cutoff.

Put $(\lambda_A,m_A)=(0,1)$ at a clean point. Let $\mathcal U_c$
be the centers of a finite cover at $c$ chosen as above. In
lexicographic order, the leading pair of exponent and logarithmic
degree at $c$, if present, satisfies
\begin{equation}\label{eq:threshold}
 (\alpha,d)\ \leq\
 \max_{A\in\mathcal U_c}\big(d(A)-\lambda_A,\,m_A-1\big).
\end{equation}
This follows by applying \eqref{eq:local-residue} at each center
and observing that higher amplitudes only lower the bound on the
power. For empty insertion and the positive localization, the local
term achieves its own pair whenever $\lambda_A$ is not an odd integer.
In the nonclean case, remove the constant phase of the principal
density. The order-$m_A$ coefficients on the two sides, written
in powers of $(\lambda_A-w)^{-1}$, are nonnegative and at least
one is positive. Their factors $e^{\pm\ii\pi\lambda_A/2}$ can be
opposite only at an odd integer. At such an integer the signed
formula is necessary. For example $xyz$ has threshold one with
multiplicity three, and cancellation between the two sides leaves
a first power of $\log k$. There can also be cancellation between
different centers of the same action.

\subsection{One nonreduced transverse coordinate}

A useful case of the residue calculation can be recognized in the
relations of a presentation of $\pi_1 X$ alone. In this criterion
we keep the based space, so the free coordinates include the
conjugation directions.

\begin{proposition}\label{prop:thick}
Let $C$ be a compact connected component of $\mathcal R(X)$. Suppose
its real analytic local ring at every point is isomorphic, as an
analytic algebra, to
\begin{equation}\label{eq:thick-ring}
 \R\{x_1,\ldots,x_b,t\}/(t^m),\qquad m\geq2.
\end{equation}
Then the contribution of $C$ to $Z_k$ has no logarithms at any order.
Writing $l=m+1$, its leading power, before addition with other
components at the same action, is
\[
                         \frac{b-2}{2}-\frac1l .
\]
Its coefficient for the empty insertion is nonzero. In coordinates
where the residual phase is $\varepsilon t^l$,
$\varepsilon=\pm1$, the factor from the last transverse integration is
\begin{equation}\label{eq:one-variable}
 \frac{2\Gamma(1/l)}{l}
 \begin{cases}
  \exp(\varepsilon\ii\pi/(2l)),& l\ \text{even},\\
  \cos(\pi/(2l)),&l\ \text{odd}.
 \end{cases}
\end{equation}
The remaining phase after extracting the action and this factor
belongs to $\mu_8$.
\end{proposition}

\begin{proof}
Split off the nondegenerate quadratic variables in
\eqref{eq:normalform}. Denote the remaining function, including the
variables absent from it, by $f$ on $\R^r$. Its Taylor expansion
has order at least three, so the cotangent space of its critical
algebra has dimension $r$. By Lemma~\ref{lem:critical-algebra}
and \eqref{eq:thick-ring} this is $b+1$. Lift the images of $x_i,t$
under the local ring isomorphism to analytic germs in the ambient
variables. Their differentials are independent, since they give a
basis modulo the square of the maximal ideal. The inverse function
theorem realizes the isomorphism in ambient coordinates, and the
chain rule now gives $J_f=(t^m)$ in these coordinates.

The function is constant, hence zero, along $t=0$. Integration of
$\partial_t f$ gives $f=t^{m+1}v(x,t)$. The $x$ derivatives are
divisible by $t^{m+1}$, so generation of $(t^m)$ forces $v$ to be
a unit. Replacing $t$ by $t|v|^{1/l}$ gives the claimed form.
For even $l$ the sign is intrinsic, since the first nonzero
homogeneous term on the transverse line has even degree.
For odd $l$ a change of orientation reverses the sign.

Integrate in the free $x$ variables and apply
\eqref{eq:local-residue} in one variable. On the two half-lines the
substitution $s=|t|^l$ gives simple candidate poles
$(a+1)/l$, $a\geq0$, from the Taylor coefficients of the amplitude.
At $1/l$ the two factors are $\Gamma(1/l)/l$ times the phases for
the respective signs of the monomial. Their sum is
\eqref{eq:one-variable}. Equivalently for a phase starting with
$c t^l$ in an unscaled transverse coordinate this multiplies the
density in that coordinate by $|c|^{-1/l}$, with sign determined
by $c$. In the even case the odd Taylor coefficients cancel.
Including the power $(r-3)/2$ gives the stated exponent. For any
insertion the coefficient at this order depends only on its
principal function restricted to $C$. The leading density is
\eqref{eq:torsion} in these coordinates times
\eqref{eq:one-variable}, with the transverse differential removed.
Thus Lemma~\ref{lem:overlap} applies on $C$ and gives a constant
argument and positive modulus. This proves the nonvanishing and
the assertion on the phase.
\end{proof}

\subsection{Smooth functions of a holonomy angle}

We record the localization property used to separate contributions
with different angles. Consider a framed knot $\gamma$ in $X$.
For a flat connection let $Q_\gamma\in[0,\pi]$ be determined by
$\Tr\operatorname{Hol}_\gamma=2\cos Q_\gamma$. On the boundary of
a tubular neighborhood take the parallel specified by the framing.
For $f\in C_c^\infty(0,\pi)$ weight the channel $l$ of this
\emph{parallel curve} by $f(\pi l/k)$, using the basis in which
its curve operator is diagonal. This specification of the curve
matters when the two generators of a gluing torus are exchanged.

\begin{proposition}\label{prop:spectral}
For this insertion there is an expansion as in
Theorem~\ref{thm:expansion} with coefficients that are distributions
in $f$ on $(0,\pi)$. At action $c$ the coefficients are supported
on the angles of representations of action $c$. Coefficients with
non-half-integral power or positive logarithmic degree are supported
on the closure in $(0,\pi)$ of the angles of nonclean representations
of that action. In the leading density rules above the insertion
multiplies the density by $f(Q_\gamma)$.
\end{proposition}

\begin{proof}
One can realize the framed curve as a surface-framed simple curve
in a Heegaard splitting. Start with its solid torus neighborhood
and use a relative handle decomposition of the exterior, with
one-handles attached at disks avoiding a chosen parallel on the
torus that represents the framing. The solid torus and one-handles
form one handlebody and the reversed two- and three-handles form
the other. The parallel survives on their common boundary with
the prescribed framing. Put the auxiliary disk and all stabilizations
away from it.

Let $T_\gamma$ be the ordinary curve operator. By \eqref{eq:annular}
the desired insertion is $g(T_\gamma)$, where
$g(t)=f(\arccos(-t/2))$ on $[-2,2]$, extended by zero outside.
This is smooth since $f$ has compact interior support. At each
fixed $k$ a polynomial taking the specified values on the finite
spectrum gives the same operator. It is represented by a linear
combination of parallel copies in the framed annulus, so the
insertion agrees with the analogous spectral prescription on the
torus and the ball ratio is independent of the auxiliary color.

For uniform asymptotics use the smooth function itself.
Lemma~\ref{lem:spectral-calculus} applies in each transported
chart. The principal function is $f(Q_\gamma)$ on the intersection.
Each coefficient of its operator symbol is linear in finitely many
derivatives of $g$ at the classical trace coordinate, with smooth
coefficients. The symbols vanish to all orders where $g$ vanishes
in a neighborhood of that coordinate. Apply this calculus on the
second argument of \eqref{eq:partition} using the adjoint, so that
the pairing remains linear in $f$. Equation \eqref{eq:local} and
Lemma~\ref{lem:analytic} now give the expansion. At each order the
coefficient functionals are bounded by finitely many seminorms of
$f$ on every fixed compact test support. The operations after the
spectral calculus consist of finite differentiations, integrations
on compact sets and the finite-order Laurent coefficient functionals
of that lemma. This proves the distribution assertion.

If the test support avoids the angles at action $c$, take each
chart there small enough for its spectral symbol to vanish to all
orders. If the support avoids only the angles of nonclean points
at $c$, use such small charts around those points and clean charts
at the others. These covers may be chosen before forming the
partition. Uniqueness of the expansion identifies the resulting
coefficients with those for the original cover. The clean rule after
\eqref{eq:local-residue} gives the claimed support restrictions.
\end{proof}

\section{Logarithmic degree and Heegaard genus}\label{sec:degree}

The proof by resolution gives a finite set of candidate powers of
$\log k$ in any bounded range of powers of $k$. We now measure the
largest degree that survives all cancellations, over the entire
expansion. We use the all-orders bound in
Theorem~\ref{thm:bounds}. We also give an argument using only the
first construction of the expansion that removes the stabilization
cost in the bound of Section~\ref{sec:expansion}.

\begin{proposition}\label{prop:power}
For $m\geq1$ and any closed connected oriented $X$,
\[
                    D(\#^m X)=mD(X).
\]
\end{proposition}

\begin{proof}
Use $\WRT$ so that connected sum is multiplication. The upper
bound follows from multiplication of Poincar\'e expansions.
For clarity, if each factor is $O(k^B)$, truncating each with
error $o(k^{-R-(m-1)B})$ suffices for a product with error
$o(k^{-R})$ when $R$ is large. This also treats degree zero.

Write $D=D(X)>0$. Among the terms with logarithmic degree $D$,
choose the largest power $k^a$ that occurs with nonzero coefficient
at some frequency. The coefficient of $k^a(\log k)^D$ is a
finite exponential sum $P(k)$. The only way to obtain
$k^{ma}(\log k)^{mD}$ is to use this term in every factor. Thus
its coefficient is $P(k)^m$. By the mean square identity in
Section~\ref{sec:unique}, $P$ is nonzero on some integers. Hence
the collected exponential sum for $P^m$ is nonzero. This argument
uses powers of a single manifold. Two different exponential sums
can have disjoint supports on the integers.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:growth}]
Theorem~\ref{thm:bounds} gives the growth statements and
$D(X)\leq\max(0,3g_H(X)-1)$. Alternatively,
Lemma~\ref{lem:filling} stabilizes by a number $s$ of handles
bounded independently of the input genus. Apply the construction
of Section~\ref{sec:expansion} to the connected sum of $m$
copies of a splitting of minimal genus. Stabilize once after
taking this sum. Proposition~\ref{prop:power} gives
\[
             mD(X)\leq 3(mg_H(X)+s).
\]
Letting $m$ increase yields the slightly weaker estimate
$D(X)\leq3g_H(X)$ directly.

Now use $Y$ from Section~\ref{gluing}, for which $D(Y)=1$.
For $g\geq g_H(Y)$ we have
\[
 \left\lfloor\frac{g}{g_H(Y)}\right\rfloor
       \ \leq\ \max_{g_H(X)\leq g}D(X)\ \leq\ 3g-1 .
\]
The lower bound uses the explicit connected sum splitting.
This proves the asserted order of growth.
\end{proof}

\section{The singularity carrying the logarithm}\label{flat}
We compute the generic exponents independently of the quantum
calculation. Write $G=\SU$ and identify $G$ with the unit quaternions.
In this section $u$ denotes a commutator, and the auxiliary
color ratio has been fixed at $1/2$. The holonomies of two free generators on each punctured torus give
pairs $(a,b)$ and $(c,d)$. Put $u=[a,b]$ and $w=[c,d]$. The two
fibers are identified up to inversion with the opposite boundary
commutators. Eliminating them, van Kampen gives the representation
space
\begin{equation}\label{rep}
 R=\{(a,b,c,d)\in G^4 : [a,w]=[b,w]=[c,u]=[d,u]=1\}.
\end{equation}
The moduli space is $R/G$ under simultaneous conjugation. We
will use $\mathcal S$ for a stratum in $R$ and work with densities
there before passing to the quotient.

\subsection{The two action values}
A noncommuting pair in $G$ has centralizer $\{1,-1\}$. Thus if
both pairs are noncommuting, $u=w=-1$. A pair with commutator $-1$
consists of anticommuting unit quaternions, equivalently an ordered
orthonormal pair of purely imaginary quaternions. Indeed conjugating
either to its negative forces its real part to vanish, after which
anticommutation is orthogonality. Such pairs form a copy of
$\mathrm{SO}(3)$ and are connected.

All other points of $R$ are connected to the trivial representation.
If, say, $u=1$, then $a,b,w$ commute pairwise, so $a,b$ can be contracted
to $1$ in a common maximal torus with $w$. The remaining pair $c,d$
is then unrestricted. The case $w=1$ is symmetric. The two loci are
separated by the commutator traces, so the component containing the
trivial representation has action zero and there is just one more
action to compute.

\begin{lemma}\label{action}
The component $u=w=-1$ has Chern--Simons value $1/2$ modulo $\Z$.
\end{lemma}

\begin{proof}
We compute the action using a projectively flat extension. Plumb two
copies of $T^2\times D^2$ by interchanging the base and fiber disks in
a product chart, and call the resulting oriented four-manifold $P$.
Its boundary is $Y$. Indeed, in the two positively oriented product
pieces of the boundary the plumbing identifies
$(x,y)\mapsto(-y,-x)$ since the boundary of a punctured base has
the opposite orientation to the boundary of the removed disk.
Precomposing on the second piece with a base reflection
$(x,y)\mapsto(-x,y)$ gives \eqref{manifold}.
The two disk bundles meet in a contractible chart, so $P$ has the
homotopy type of the wedge of their zero sections. Their intersection matrix is
$\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$.
In particular $H^2(P,\partial P;\Z)\to H^2(P;\Z)$ is an isomorphism.

Project a representation with $u=w=-1$ to $\mathrm{SO}(3)$.
The projection kills both fibers and the two projected holonomies
on each base torus commute. It therefore descends to
$\pi_1(P)=\Z^2*\Z^2$.
The associated flat bundle has nonzero second Stiefel--Whitney
class on each torus, since any lifts of these two holonomies
anticommute. This is the obstruction evaluated on the commutator
attaching the two-cell.

Lift the projective bundle to a rank-two unitary bundle $E$ on $P$.
Indeed $P$ has the homotopy type of a two-complex, and
$\pi_1(\mathrm U(2))\to\pi_1(\mathrm{SO}(3))$ is reduction modulo
two, as seen on $\operatorname{diag}(e^{\ii t},1)$.
Thus the clutching classes lift to integers $a_1,a_2$, both odd,
giving the Chern numbers of $\det E$ on the two tori.
Since $c_1(E)$ restricts to zero on the boundary, trivialize
$\det E$ there. Lift the flat projective connection by choosing
a determinant connection trivial in this trivialization on a collar.
The resulting connection $B$ induces a flat $\SU$ connection on the
boundary. Its holonomy lies in the required component, since the
lifts of the two pairs still anticommute.

Extend the boundary determinant frame to a unitary frame of
$E|_{\partial P}$, possible since $\SU$ bundles on a three-manifold
are trivial. By Chern--Weil transgression the boundary action is
\[
 \frac{1}{8\pi^2}\int_P\Tr(F_B\wedge F_B)\pmod{\Z}.
\]
Indeed, cap the boundary by a trivial bundle on $-P$ and extend the
boundary connection over that copy. The integral over the closed
double represents $c_2-\tfrac12 c_1^2$, with $c_1^2$ even by the
intersection calculation below. On the cap, Stokes' theorem gives
the negative of the Chern--Simons integral over $\partial P$.
Now $F_B=\tfrac12\Tr(F_B)I$ by projective flatness. Thus the
displayed integral is $-\tfrac14$ times the relative square of
$c_1(E)$, computed using the determinant trivialization. The inverse
intersection matrix gives that square as $2a_1a_2$, also the square
on the double since the determinant is trivial on the cap.
The value is therefore $1/2$ modulo $\Z$.
\end{proof}

\subsection{The generic cohomology dimensions}
For any representation $\rho$ of a three-manifold group write
$z(\rho)$ for the dimension of the solution space of the linearized
relations in generator coordinates. Then
\begin{equation}\label{tangent}
 h^1_\rho-h^0_\rho=z(\rho)-3.
\end{equation}
Indeed, using right translation to the Lie algebra, an infinitesimal
variation of holonomy satisfies
$D(xy)=D(x)+\Ad_{\rho(x)}D(y)$. The linearized relations say exactly
that this cocycle on the free group descends to the presented group.
First cohomology with the given local system is this space modulo
coboundaries, as one sees from the one- and two-cells of a presentation.
Infinitesimal conjugations, the coboundaries, have dimension
$3-h^0_\rho$. We keep the linearized equations even at singular points.

The differential of the commutator map $G^2\to G$ is surjective
at every noncommuting pair. To see this, differentiate
$ab=uba$. In right-translated coordinates the variation of $u$
corresponding to variations $A,B$ of $a,b$ is
\[
 (I-\Ad_{ub})A+(\Ad_a-\Ad_u)B .
\]
If $v$ is perpendicular to the image in the invariant inner product,
then $\Ad_{ub}v=v$ and $\Ad_{a^{-1}}v=\Ad_{u^{-1}}v$.
Writing $v=\Ad_a v'$ and using $ub=aba^{-1}$ gives
$\Ad_b v'=v'$ and $\Ad_u v'=\Ad_a v'$. Substituting
$u=aba^{-1}b^{-1}$ then gives $\Ad_a v'=v'$.
For a noncommuting pair this forces $v'=0$.
For a commuting pair with at least one noncentral member, $u=1$,
and the image of the differential is the plane perpendicular to
the common axis, as also follows from this linear expression.

If $u=w=-1$, the linearized relations force both commutator
variations to vanish, since each would have to be fixed by the
opposite noncommuting pair. Thus $z=3+3=6$ everywhere on that component.

Suppose $u$ is noncentral. Then $c,d$ lie in its centralizer circle.
We can vary $a,b$ freely and vary $c,d$ in this smoothly varying
circle, giving eight parameters. The linearized equations give exactly
these variations. For fixed $a,b$ the two relations with $u$ allow
only one infinitesimal direction each for $c,d$, and the eight
parameters already realize this upper bound. Hence $z=8$ on this
nonempty Zariski open locus, defined by $(\Tr u)^2\ne4$. The same
holds with $u,w$ exchanged.

It remains to check that larger values do not persist on an open
part of the zero-action component. If $u=-1$ and $w=1$, choose an
axis fixed by $c,d$ and perturb $u$ along the corresponding circle,
keeping $c,d$ fixed. Surjectivity of the commutator differential
lifts this perturbation locally to $a,b$. This approximates the point
by ones with $z=8$, and works symmetrically for $w=-1$.
If $u=w=1$, approximate by commuting pairs, each with a noncentral
member, whose axes are not perpendicular. The variation of $u$ is
perpendicular to the first axis and must lie along the second by
\eqref{rep}. Hence it vanishes, and so does the variation of $w$.
Both commutator differentials have rank two, giving $z=4+4=8$.
Consequently points with $z=8$ are dense in the ordinary topology
on the zero-action component and meet every nonempty Zariski open
subset. Equation~\eqref{tangent} now gives the two values in
Theorem~\ref{growth}.

Combining these dimensions with Lemma~\ref{full} proves
Theorem~\ref{growth}. We next locate the part of the critical
set responsible for the logarithm. This also gives a geometric
test of the local formula at a singular component.

\subsection{The locus of perpendicular axes}

Call a pair \emph{central} if both entries belong to $\{1,-1\}$.
A noncentral commuting pair has a unique common unoriented axis
in $\R^3=\operatorname{Im}\mathbb H$. Put
\[
 \mathcal S=\{u=w=1,\ \text{both pairs noncentral, with
                         perpendicular axes}\}\subset R .
\]
One can choose two ordered perpendicular unit vectors and, for
each of the two circles about these axes, a pair of angles off
the four central pairs. Forgetting the axis orientations is a
finite quotient by a free action. Hence $\mathcal S$ is connected
of dimension seven. Its image in the moduli space has dimension
four, since a rotation fixing both pairs is the identity.

\begin{theorem}\label{thm:perp}
The coefficient of $k^{5/2}\log k$ at action zero is integration
over $\mathcal S$ against a smooth positive density of total mass
$1/(2\sqrt2\,\pi)$. More precisely, an insertion with smooth
principal symbol multiplies that density by the restriction of
the symbol to $\mathcal S$. The density is integrable at the
boundary of this stratum and the boundary carries no extra mass.
After quadratic splitting, the phase along $\mathcal S$ is
analytically equivalent to $xyz$ with seven unused variables in
the based model.
\end{theorem}

The rank of the commutator derivative drops twice, first on the
commuting pairs and then on the central pairs. It is important to
check the second drop even though $\mathcal S$ avoids it. A measure
on an open stratum need not account for the whole leading
coefficient of an oscillatory integral near its closure.

\subsection{Computing the critical ideal}

When either commutator is noncentral, the eight parameters already
constructed give a clean intersection. The anticommuting component
is also clean. It remains to consider points where both commutators
are central. In neighborhoods of such points take
\[
 U=\log(\pm u),\qquad W=\log(\pm w),\qquad P=U\cdot W ,
\]
choosing each sign to center the logarithm at the identity. The
dot is the Euclidean inner product on the imaginary quaternions.

\begin{lemma}\label{lem:graphideal}
In local analytic coordinates on $G^4$ the partial derivatives
of $P$ generate exactly the ideal of the relations in \eqref{rep}.
\end{lemma}

\begin{proof}
Write $D$ for the differential of $(a,b)\mapsto u$ in right
translations. For any vector $Z$, the components of $D^tZ$
generate the ideal of the two vector equations
\[
        \Ad_{ub}Z=Z,\qquad \Ad_{ua^{-1}}Z=Z.
\]
Indeed the second component is
$(\Ad_{a^{-1}}-\Ad_{u^{-1}})Z$, to which we apply $\Ad_u$.
The words $ub=aba^{-1}$ and $ua^{-1}=(ub)(ab)^{-1}$ generate
$a,b$. The equations therefore generate the same ideal as
$\Ad_a Z=Z$ and $\Ad_b Z=Z$. For this ideal assertion, expand the
difference for a product by
$(\Ad_{AB}-I)Z=\Ad_A(\Ad_B-I)Z+(\Ad_A-I)Z$ and similarly for
inverses.

For differentiation of $P$ the vector $Z$ above is the transpose
of the right-trivialized logarithm derivative applied to $W$.
That transpose is an analytic function of $\mathrm{ad}\, U$
with constant term $I$, as is its inverse. Since
$\Ad_u=\exp(\mathrm{ad}\, U)$, both are of the form
$I+(\Ad_u-I)T(\Ad_u)$ with $T$ analytic near the identity.
It follows from the word calculation for $u$ that $Z-W$ belongs
both to the fixed-vector ideal for $W$ and to the one for $Z$.
Thus replacing $Z$ by $W$ preserves that ideal. Conjugation
commutes with the local logarithm, so these equations say
$[a,w]=[b,w]=1$, also at the level of analytic ideals. Indeed an
analytic diffeomorphism preserves the ideal of the diagonal in
the product of its coordinate neighborhoods. Differentiating
in $(c,d)$ gives the other two relations.
\end{proof}

We give the coordinates needed to put $P$ in normal form.
At a noncommuting pair $U$ is a submersion, with three further
free coordinates. At a noncentral commuting pair the local model
is a vector in a moving plane. To see this, assume that $b$ is
noncentral and write $b=b_0+\mathbf b$, $u=u_0+\mathbf u$. The
identity $ub=aba^{-1}$ implies
\[
 \mathbf u\cdot\left(\mathbf b+
                \frac{b_0\mathbf u}{1+u_0}\right)=0 .
\]
Normalize the vector in parentheses to get a unit normal $n$.
Then $U\in n^\perp$. On the commuting locus $n$ and the two
angles are coordinates. The derivative of $U$ fills the plane
$n^\perp$ by the commutator calculation. Hence the two components
of $U$ in a moving orthonormal frame of that plane, together
with $n$ and those two angles, are analytic coordinates. If
necessary interchange $a,b$, reversing $U$.

At a central pair multiply by central signs to work near $(1,1)$.
There are coordinates $X_1,X_2\in\R^3$ in which
$U=X_1\times X_2$. Here are details ensuring the identity beyond
the first nonzero jet. Write
\[
 ab=t+v+C,\qquad ba=t+v-C,\qquad
 C=\operatorname{Im}(a)\times\operatorname{Im}(b),
 \qquad v\cdot C=0 .
\]
Multiplication gives $\operatorname{Im}(u)=2(t C+v\times C)$.
On $v^\perp$, $tI+v\times$ equals $\sqrt{t^2+|v|^2}$ times the
rotation
\[
 \exp\left(\frac{\arctan(|v|/t)}{|v|}\,v\times\right).
\]
This is analytic at $v=0$ since $t$ is near one. The logarithm
multiplies the imaginary part by another positive analytic unit.
Rotate both original imaginary parts by this rotation and rescale
both by the square root of the total scalar. Their cross product
is $U$, and their joint derivative at the center is invertible.

With $Q_j$ denoting a nondegenerate quadratic form in $j$
variables, the resulting list is as follows. Variables absent
from a formula are free. Interchanging the two pairs gives the
symmetric cases.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Location & Local model for $P$\\
\midrule
$u=w=1$, neither pair central, axes not perpendicular & $Q_4$\\
$u=w=1$, neither pair central, axes perpendicular & $Q_2+xyz$\\
$u=w=1$, one pair central & $x^t B y$\\
$u=w=1$, both pairs central & $(X_1\times X_2)\cdot(X_3\times X_4)$\\
$u=-1$, $w=1$, second pair noncentral & $Q_4$\\
$u=-1$, $w=1$, second pair central & $\det(X_1,X_2,X_3)$\\
\bottomrule
\end{tabular}
\end{center}
For the first two rows the matrix pairing two planes has
determinant equal up to sign to the inner product of the normals.
At perpendicular axes this determinant is a regular parameter
and the matrix has rank one. Eliminating a unit entry gives
the second form. In the third row $x,y\in\R^2$ and the four
entries of $B$ are independent coordinates. Indeed, rotate the
moving plane to the horizontal plane and apply the same rotation
to the two vectors of the central pair. The dot product of their
cross product with $(y_1,y_2,0)$ is bilinear in their two vertical
entries and in $y$, with coefficients the four horizontal entries
up to signs and permutations. The last two rows pair a free
three-vector with a moving plane vector or with a cross product.

\subsection{Recovering the residual phase from the ideal}

Equality of critical ideals requires an additional argument to
identify phases. We provide it for all the models in the table.
The argument only uses the ideals after splitting off the
nondegenerate quadratic variables. Their signatures are accounted
for by stationary phase.

\begin{lemma}\label{lem:multi}
In each row, let $H$ be the part of the displayed model left
after removing its nondegenerate quadratic form. Count also the
unused variables. The remaining phase of the Heegaard pairing
in based coordinates is real analytically right equivalent to $H$.
\end{lemma}

\begin{proof}
By Lemmas~\ref{lem:critical-algebra} and~\ref{lem:graphideal}
the critical analytic spaces agree. Splitting off a nondegenerate
quadratic form eliminates the corresponding variables from the
critical algebra. In both minimal presentations the remaining
ideal is contained in the square of the maximal ideal. Thus the
number of variables equals the dimension of the cotangent space
of the local algebra. Lift the images of the coordinates under
an isomorphism of the two algebras to analytic germs. Their
linear parts form a basis by the cotangent space assertion.
The inverse function theorem realizes the isomorphism by a
coordinate change. By the chain rule the actual remaining phase
$f$ now satisfies $J_f=J_H$, where $J$ denotes the gradient
ideal. If $H=0$ the centered function $f$ vanishes.

Otherwise $H$ is a multilinear form of degree $d=3$ or $4$
in $d$ groups of variables. Comparing the first homogeneous
parts of the ideals shows that $f$ starts in degree $d$ and
that the partial derivatives of $f_d$, its homogeneous part of
that degree, span the same real vector space as those of $H$.
Every derivative of $f_d$ is therefore independent of the
unused variables and has degree at most one in each group.
Since $d\geq3$, this forces $f_d$ itself to be multilinear in
the indicated groups. In fact, from a monomial with two factors
in one group one could differentiate away a third factor and
leave both repeated factors. A fixed partial derivative cannot
cancel such a monomial against a different monomial. The same
argument excludes unused variables.

We check that $f_d=cH$ with $c\ne0$.
\begin{itemize}
\item For $xyz$ there is only one monomial.
\item For the determinant, differentiation in any group leaves
an alternating bilinear form in the other two. Thus $f_d$ is an
alternating three-form.
\item For $x^t B y$, differentiation in $x$ and in $y$ gives
$f_d=x^t R B y=x^t B T y$ for constant matrices $R,T$.
The identity $RB=BT$ for every $B$ forces both to be scalar.
\item For the quartic, differentiating outside either pair shows
alternation within that pair. Thus $f_d=(X_1\times X_2)^tR
(X_3\times X_4)$. Differentiation in $X_1$ implies
$X_2\times Rv=T(X_2\times v)$ for every $X_2,v$ and a fixed
matrix $T$. Taking $X_2=v$ shows that $R$ is scalar.
\end{itemize}
In these comparisons the group missing from a derivative is
determined by its multidegree, so derivatives in other groups
cannot enter.

Let $E=f-cH$ and let $\mathfrak m$ denote the maximal ideal.
Since $dE=M\,dH$ and the degree-$d$ term of $E$ vanishes, we
may subtract the constant part of $M$ and assume $M(0)=0$.
Integrating the derivative of $E(tv)$ from $0$ to $1$ and using
homogeneity of $dH$ gives $E\in\mathfrak m^2 J_H$. Consequently
the equation
\[
                 d(cH+tE)\,V_t=-E
\]
has an analytic solution vector field vanishing to second order,
since $cI+tM$ is invertible on a common neighborhood for
$0\leq t\leq1$. Its flow removes $E$. Rescaling one group absorbs
the nonzero real scalar $c$.
\end{proof}

\subsection{The measure at logarithmic order}

\begin{proof}[Proof of Theorem~\ref{thm:perp}]
We first reduce the estimates to twelve variables. If the
Hessian kernel has dimension $r$, the power remaining after
ordinary stationary phase in the based model is $k^{(r-3)/2}$.
In the twelve-variable table the same power is obtained by
starting with $k^{9/2}$ and integrating a nondegenerate quadratic
form of rank $12-r$. Thus we may use the table with the common
prefactor $k^{9/2}$. More explicitly, any missing quadratic
directions can be added with a cutoff equal to one near the
origin. The integral in these extra variables is its nonzero
Gaussian constant times $k^{-(12-r)/2}$ modulo $O(k^{-\infty})$.
One divides by the Gaussian constant. All the estimates below
hold with bounds by finitely many smooth seminorms of the
amplitude, so the same reductions work for classical symbols and
insertions.

On $\mathcal S$, $r=10$, and the three active variables of the
remaining phase give, for a smooth compactly supported amplitude,
\begin{equation}\label{eq:xyz}
 \int_{\R^3}e^{\ii kxyz}a(x,y,z)\,dx\,dy\,dz
       =\frac{4\pi\log k}{k}a(0,0,0)+O(k^{-1}).
\end{equation}
Indeed the interval $|z|\leq k^{-1}$ gives $O(k^{-1})$ directly.
For $|z|>k^{-1}$ integrate in $x,y$ by stationary phase with
parameter $k|z|$. The leading term is
$2\pi a(0,0,z)/(k|z|)$ and the error is $O((kz)^{-2})$.
Its integral is $O(k^{-1})$, and replacing $a(0,0,z)$ by its
central value in the leading term costs the same. Formula
\eqref{eq:xyz} remains valid with smooth parameters. The other
seven variables parametrize the stratum. In particular, the
coefficient at $k^{5/2}\log k$ on its interior is a smooth
density, strictly positive up to a locally constant phase by
Proposition~\ref{prop:phase-density}. At a clean point with
$r=8$ the local order is $O(k^{5/2})$.

We estimate the remaining models at the scale $k^2/\log k$
before the prefactor $k^{9/2}$. For the determinant, Fourier
transformation in $X_3$ bounds the absolute integral by a
constant times
\[
    \iint_{|X_1|,|X_2|\leq C}
           (1+k|X_1\times X_2|)^{-N}\,dX_1\,dX_2 .
\]
For fixed $X_1$ integrate first in the two directions perpendicular
to it. This gives the bound
$C_N\min(1,(k|X_1|)^{-2})$ for $N>2$. Integration in $X_1$
gives $O(k^{-2})$.

For $x^t B y$, Fourier transformation in the four entries of
$B$ gives $(1+k|x|\,|y|)^{-N}$. On bounded sets of $x,y\in\R^2$
the integral is $O((1+k)^{-2}\log(2+k))$, by integrating $y$
first and splitting the radial integral in $x$ at $1/k$. Use
a cutoff supported on $|B|<2\epsilon$, obtained by rescaling
a fixed cutoff equal to one on the unit ball. Changing variables
to $B=\epsilon B'$ gives the bound
\begin{equation}\label{eq:Bsmall}
     C\epsilon^4(1+k\epsilon)^{-2}\log(2+k\epsilon).
\end{equation}
The constant is uniform since the Fourier transform now uses
only derivatives in $B'$. The upper limit after multiplying by
$k^2/\log k$ is $O(\epsilon^2)$. Off $B=0$ an invertible $B$
gives a clean critical set, and at rank one we can eliminate a
unit entry. The result is a quadratic pair plus $xyz$, with
$\det B$ a regular parameter. The triple intersection of the
critical branches is the stratum with $r=10$. To check the other
possibilities, the critical equations include $x_i y_j=0$ for
all $i,j$. At $x\ne0$ (or $y\ne0$) the two coordinates of
$B^t x$ (or $By$) can be taken as independent variables, giving
a clean critical point. At $x=y=0$ the Hessian rank is twice the
rank of $B$.

For the quartic model let $\delta$ denote distance to the
origin up to a factor of two. On a fixed unit annulus its
critical points have the models already estimated. Indeed,
if one cross product is nonzero, the vectors in the other
pair must be parallel to it. These are eight smooth parameters
and the linearization gives no others. If both cross products
vanish, each nonzero pair of parallel vectors admits the
moving-plane coordinates obtained by taking the normal to be
the direction of a nonzero member of the pair and using the cross
product as the two coordinates in the plane. At most one of the
pairs is zero. If both are nonzero we reduce by the inner product
of their normals. If one is zero the model is $x^t B y$.
A finite cover and nonstationary phase off the critical set
therefore give $O((1+k)^{-2}\log(2+k))$ on the unit annulus.
Dilation to the annulus of radius $\delta$ gives
\[
         C\delta^{12}(1+k\delta^4)^{-2}\log(2+k\delta^4).
\]
All amplitude seminorms for the rescaled estimate are uniform.
For $\delta\leq1$ and $k\geq2$ the normalized bound is at most
$C'\delta^4$. A dyadic sum over $\delta\leq\epsilon$ is
$O(\epsilon^4)$.

These bounds also show that the limit density is integrable.
For detail, first localize off the quartic origins. In each of
the finitely many matrix charts remaining on a compact support,
remove a small neighborhood of $B=0$. On what remains the
normalized limit is integration over the $r=10$ stratum, by
\eqref{eq:xyz}. At the excluded sets the normalized error tends
to zero by \eqref{eq:Bsmall} and the annular estimate. The same
bounds apply to differences of nested cutoffs. In any one
normal form chart, the density obtained on the regular part of
this stratum has constant phase on each piece because the quadratic
pair in the plane reduction has signature zero, and the
Jacobians in \eqref{eq:xyz} are absolute. Equivalently the
local densities agree on overlaps by Lemma~\ref{lem:overlap},
and the phase is constant on the connected stratum $\mathcal S$.
One may therefore pass to the limit with increasing nonnegative
cutoffs and obtain finite total variation. The estimates show
that no extra contribution is supported over the excluded sets.
The classification above characterizes $\mathcal S$ intrinsically
as the locus $r=10$ in the fiber of action zero.

Finally the partition in \eqref{eq:partition} has weights summing
to one at the critical points. An insertion multiplies the
density there by its principal symbol. For the empty insertion
Lemma~\ref{full} gives total coefficient $1/(2\sqrt2\,\pi)$.
This fixes the constant phase to be $1$ and completes the proof.
\end{proof}

\section{A rational homology sphere with leading power three quarters}
\label{sec:quarter}

Let $E$ be the exterior of the figure-eight knot in $S^3$, with
meridian $\mu$ and preferred longitude $\lambda$. Form
\begin{equation}\label{eq:quartermanifold}
 X=E\cup_A(-E),\qquad
 A=\begin{pmatrix}9&40\\2&9\end{pmatrix}.
\end{equation}
The columns give the images of the second peripheral basis in the
first, in coordinates taken before reversing orientation. The
meridians generate the homology of the two exteriors. The gluing
relations are $\mu_2=9\mu_1$ and $40\mu_1=0$, so
$H_1(X;\Z)=\Z/40$.

\begin{theorem}\label{thm:quarter}
For $X$ in \eqref{eq:quartermanifold} one has
\begin{align*}
 Z_k(X)&=(-1)^k C k^{3/4}+O(k^{1/2}),\\
 \WRT_k(X)&=(-1)^k \frac{C}{\sqrt{2}\,\pi} k^{9/4}+O(k^2).
\end{align*}
Both expansions are free of logarithms to all orders and have
least common denominator four for their exponents. With
\[
 s=2\sqrt5,\qquad L=9+2s,\qquad b=\frac{16}{3s},
 \qquad a=\frac{b(1-L^{-4})}{4\pi},
\]
the leading constant satisfies
\begin{equation}\label{eq:quarterconstant}
 |C|=\frac{\Gamma(1/4)s}{20\pi\sqrt L\,a^{1/4}}
     =0.109757919\ldots .
\end{equation}
The leading term comes from two circles of irreducible characters
with $h^1=2$. Each circle has one obstructed transverse direction.
\end{theorem}

The matrix $A$ preserves two tangent lines at a double point of the
peripheral curve of $E$. It changes the cubic term of each branch.
This gives two intersections of multiplicity three, hence two
quartic phases. We first verify that these account for every
nonclean intersection. We then determine their action and use a
symmetry of the gluing to add their leading terms. Finally we compute
the quartic coefficient and the density on the Hessian kernel. The
calculation keeps the two representations over the double point
separate throughout.

\subsection{Peripheral coordinates and the choice of the gluing}

Use $p\mu+q\lambda$ in $H_1(\partial E;\R)$, modulo the integer lattice
and simultaneous change of sign. It represents the torus character
obtained by evaluating the intersection form against $p\mu+q\lambda$
and exponentiating with generator
$2\pi\operatorname{diag}(\ii,-\ii)$. Thus, up to simultaneous sign,
the meridian and longitude angles are $2\pi q$ and $-2\pi p$.
The advantage of these coordinates is that transport of a character
by a determinant-one matrix acts by that same matrix on columns.
The symplectic form has absolute density $4\pi|dp\,dq|$.

We recall the classical figure-eight data from
\cite[\S\S5.1--5.2]{CM1} and \cite[\S\S3, 5]{CM2}.
The abelian arc maps to $p=0$. The irreducible characters form a
circle of regular representations with $h^1(E)=1$. Their
restriction to the torus is an immersion with one double point,
\[
 o=(0,1/4).
\]
The image is the real curve
\begin{equation}\label{eq:figcurve}
 \cos(2\pi p)=\cos(8\pi q)-\cos(4\pi q)-1
\end{equation}
with the isolated points $p\in 1/2+\Z$, $q\in\frac12\Z$ omitted.
The intersection with the abelian image consists of $o$. The
figure-eight knot state theorem of \cite[\S5]{CM2} works off the
abelian image. At $o$ we will apply the closed-manifold local formula
\eqref{eq:local} to the actual representation spaces of the pieces.

We need smoothness for the analytic spaces defined by the relations.
To see this for $E$, first take an irreducible representation.
Its conjugation orbit has dimension three. Together with the regular
character curve this gives a smooth four-dimensional family of based
representations, of the same dimension as the kernel of the
linearized relations. Local lifts exist by taking a conjugation
slice, since the effective action there is free. At a noncentral
abelian representation the adjoint system splits into a trivial
axis and a plane rotated by twice the meridian angle. The latter
has vanishing $H^1$ by the Alexander module calculation, since
$\Delta_{4_1}(u)=3-u-u^{-1}$ has no roots on the unit circle. One
can evaluate the Alexander matrix with a meridian column deleted
at the nontrivial eigenvalue on the complexified plane, where it
has full rank. Thus $h^1=1$, the orbit has dimension two, and
the abelian family parametrized by the meridian matrix exhausts
the tangent dimension three. At a central representation the
adjoint system is trivial, again giving tangent dimension three.
In all cases an independent subset of the relations cuts out a
real analytic manifold of the indicated dimension by the implicit
function theorem. The smooth family is open in that manifold,
so every further relation vanishes there. In particular the
relations define smooth analytic germs even over the crossing of
the peripheral images.

Put $P=2\pi p$ and $t=2\pi(q-1/4)$. Near $o$ the equation becomes
$\cos P=\cos4t+\cos2t-1$. It has two analytic branches
\begin{equation}\label{eq:figjets}
 P=\pm F(t),\qquad F(t)=st+bt^3+O(t^5).
\end{equation}
Indeed $1-\cos P=2\sin^2(P/2)$, and the right hand side of
$1-\cos P=2-\cos4t-\cos2t$ is $t^2$ times a positive analytic
unit. Taking an odd analytic square root gives the two branches.
Comparing the terms of degrees two and four gives $s^2=20$ and
$sb=16/3$.

For a matrix of the form
$\left(\begin{smallmatrix}u&20v\\v&u\end{smallmatrix}\right)$,
preservation of the two lines $P=\pm st$ is automatic, and the
determinant condition is $u^2-20v^2=1$. The solution $(9,2)$
also satisfies $Ao=o+(10,2)$. After removing this translation, on
the branch with slope $\sigma\in\{s,-s\}$ one has
\[
 t'=(9+2\sigma)t+O(t^3),\qquad
 P'-\sigma t'=(9-2\sigma)(P-\sigma t).
\]
Writing $L_\sigma=9+2\sigma$, the cubic coefficient as a function
of $t'$ is multiplied by $L_\sigma^{-4}$, since
$9-2\sigma=L_\sigma^{-1}$. In particular the two matches of equal
slope have multiplicity exactly three. The two matches of opposite
slope are transverse.

We will also use a slope bound on the whole irreducible image.
Set $z=\cos2t$. Then $\cos P=2z^2+z-2$ and $1/2\le z\le1$ on
the nonisolated real curve. Differentiation gives
\begin{equation}\label{eq:figslope}
 \left(\frac{dP}{dt}\right)^2-20
   =\frac{16(1-z)(z+4)}{(2z+3)(2z-1)} .
\end{equation}
At $z=1$ use the branch derivatives and at $z=1/2$ the tangent has
$dt=0$. The abelian line and its image are transverse. The slopes
of $A^{\pm1}\{p=0\}$ have absolute value $40/9<2\sqrt5$, so
\eqref{eq:figslope} proves transversality of every match involving
exactly one irreducible representation.

\subsection{The other irreducible matches}

We give a finite calculation on the complexified torus to rule out
any other tangency. Its use of a norm accounts also for ramification
of either angular projection.

\begin{lemma}\label{lem:figmatches}
There are finitely many matches of irreducible characters, and
every match away from $o$ is transverse.
\end{lemma}

\begin{proof}
Use $x=e^{2\pi\ii p}$, $y=e^{4\pi\ii q}$ and $w=y+y^{-1}$.
The curve equation and the action of $A$ become
\[
 x^2-Tx+1=0,\quad T=w^2-w-4,\qquad
 (x',y')=(x^9y^{20},x^4y^9).
\]
The map to $(x,y)$ is a local change of variables on the covering
angle plane. Replacing $q$ by $q+1/2$ leaves both curve equations
unchanged. In the rank-two algebra over $\C[y,y^{-1}]$ given by
the quadratic in $x$, the equation for the transformed point to
lie on the curve is $\Psi=0$, where
\[
 \Psi=2+\sum_{i=1}^3\epsilon_i
       (x^{n_i}y^{m_i}+x^{-n_i}y^{-m_i}),\qquad
 (n_i,m_i,\epsilon_i)=(9,20,1),(8,18,-1),(4,9,1).
\]
Its norm $D=\Psi(x,y)\Psi(x^{-1},y)$ belongs to $\Z[w]$.
The following computation shows that all its zeros as a function
of $y\ne0$ outside $y=\pm1$ are simple.

For clarity we include the arithmetic certificate. Write
$C_0(u)=2$, $C_1(u)=u$ and $C_{j+1}(u)=uC_j(u)-C_{j-1}(u)$, so
$C_j(v+v^{-1})=v^j+v^{-j}$. Put $U_j=C_j(T)$ and $V_j=C_j(w)$.
Expanding the norm in pairs gives
\begin{align*}
 D={}&4+\sum_i\bigl(2\epsilon_i U_{n_i}V_{m_i}
                         +U_{2n_i}+V_{2m_i}\bigr)\\
    &+\sum_{i<j}\epsilon_i\epsilon_j
          \bigl(U_{|n_i-n_j|}V_{m_i+m_j}
               +U_{n_i+n_j}V_{|m_i-m_j|}\bigr).
\end{align*}
The recurrence through $U_{18}$ and $V_{40}$ and monic division give
\[
 D=(w-2)^2(w+2)^4 H(w),\qquad
 \deg H=33,\quad [w^{33}]H=2,\quad H(2)=4144,\quad H(-2)=-2880 .
\]
We check squarefreeness by exhibiting the inverse $J$ of $H'$
modulo $H$ over $\F_{13}$. In order of increasing powers, the
coefficient lists for $H$ and $J$ are
\[
\begin{aligned}
 H:\ &2,0,9,3,10,5,12,9,0,10,9,7,2,8,3,8,12,\\
     &8,12,8,10,11,3,8,2,2,1,7,5,12,2,2,4,2,\\
 J:\ &4,6,4,8,9,5,8,0,2,2,5,1,10,12,5,9,5,\\
     &2,4,1,11,11,0,1,11,1,12,7,0,12,12,7,3.
\end{aligned}
\]
The congruence $JH'\equiv1\bmod H$ follows by convolution with
the derivative and reduction from the highest degree using $2^{-1}=7$.
Since the leading coefficient survives reduction, $H$ is squarefree
over $\Q$. The map $y\mapsto w$ is unramified on $\C^\times$
away from $y=\pm1$, as required.

To relate this check to intersection numbers, localize the base
ring at a point $y_0\ne0$. Multiplication by $\Psi$ on the free
rank-two algebra has determinant $D$. Since $D$ is nonzero as a
polynomial, the cokernel has finite length, equal to the order
of $D$ at $y_0$ by diagonal reduction over the local discrete
valuation ring. This length is the sum of the lengths of the
two-equation local rings over $y_0$, including at a double root of
the quadratic. A simple zero therefore gives a single transverse
intersection. At $y=1$ one gets $x=-1$, the omitted isolated
points. At $y=-1$ one gets $x=1$, which gives precisely $o$
modulo the lattice and sign. The nonzero norm also proves finiteness.
\end{proof}

\subsection{The based representation space and the two leading terms}

We use the analytic fiber product of the based representation
spaces over the boundary torus, with base point on that torus.
This computes the full ideal of relations by van Kampen. At a
noncentral peripheral pair the local torus coordinates consist
of two angles and an axis in $G/T_0$, with $G=\SU$ and $T_0$ a
maximal torus. Indeed one noncentral element determines an axis
analytically after making a local choice of sign. The commutation
equations force the perpendicular component of the other element
to vanish, also as an ideal, because the adjoint action of the
first minus the identity is invertible on that plane.

For each branch of an irreducible character curve, choose an
analytic lift with the axis fixed. All other lifts over the same
boundary matrices are obtained by conjugation by $T_0$, with
stabilizer $\{\pm1\}$. Thus there is one circle parameter. An
abelian character has just one lift for fixed boundary matrices.
On matching two sides, the axis contributes two free variables,
and each irreducible side contributes one more. The remaining
equations equate the angles on the two parametrized arcs. At a
transverse match these eliminate the two arc parameters, giving
clean intersections of dimensions four, three and two according
as two, one or neither of the sides are irreducible. A central
boundary forces both representations to be central, since the
meridian normally generates the knot group. Then the adjoint
coefficients are trivial and $H^1(X;\R)=0$, so these points too
are clean, of dimension zero. By \eqref{eq:local} a clean based
component of dimension $d$ starts at most at $k^{(d-3)/2}$, with
integer steps and no logarithms. All these terms are $O(k^{1/2})$.

At a match of equal slopes at $o$ we can use $t$ as a common
coordinate. Equality of $P$ on the branches gives a unit times
$t^3$ by \eqref{eq:figjets} and the transformation law after it.
Thus the analytic local ring of the based representation space is
\begin{equation}\label{eq:quarterring}
 \R\{x_1,x_2,x_3,x_4,t\}/(t^3).
\end{equation}
The underlying components $B_+$ and $B_-$ are each a bundle over
$G/T_0$ with fiber $(T_0/\{\pm1\})^2$. For instance one can use
the oriented axis for the eigenvalue $\ii$ of the meridian on
the first side. This fixes the boundary matrices on both sides
and leaves the two conjugating circles. Local sections of
$G\to G/T_0$ give the bundle charts. Each component is compact
and connected. Their quotients by overall conjugation are disjoint
circles, distinguished already by the restricted character on the
first side. The based tangent dimension is five, hence $h^1=2$
and $h^0=0$.

By Lemma~\ref{lem:critical-algebra} and
Proposition~\ref{prop:thick}, \eqref{eq:quarterring} gives a
quartic residual phase and a nonzero leading coefficient on each
component. In the local formula the power before residual integration
is $k^{(5-3)/2}=k$. After reducing the phase to $\pm t^4$,
only even Taylor terms in the amplitude survive integration in
$t$ across zero. Consequently the powers on either component have
the form
\begin{equation}\label{eq:quarterpowers}
 1-\frac{2j+1}{4}-m,\qquad j,m\in\Z_{\ge0},
\end{equation}
without logarithms. In particular the leading power $3/4$ lies
strictly between the numbers $1/2$ and $1$ obtained by halving,
respectively, the dimension of the reduced character circle and
the dimension of its infinitesimal deformation space.

\paragraph{The action.}
On either component the characters of the two pieces agree in
their original coordinates. The gluing law in the Chern--Simons
line therefore pairs a unit vector with its transform by $A$
in the fiber at $o$. Conjugations about the common axis do not
change this pairing. In the plane model of
\cite[\S\S2.1, 3.2]{CM2}, a linear symplectic change of coordinates
acts trivially on the fiber coordinate. Indeed, the connection
primitive $\omega(z,dz)/2$ is invariant, and the lift fixes the
fiber coordinate at the zero connection. A lattice translation by
$m$ at $z$ has multiplier $\exp(\ii\omega(m,z)/2)$, or its inverse
when transporting in the opposite direction. Since
$Ao=o+m$, $m=(10,2)$, we have
\[
 \frac{|\omega(m,o)|}{2}=2\pi\cdot\frac{10}{4}=5\pi .
\]
Both components have action $1/2$ in $\R/\Z$.

\paragraph{Addition of the coefficients.}
The figure-eight knot admits an orientation-reversing symmetry
of the ambient pair. For example its braid
$(\sigma_1\sigma_2^{-1})^2$ is conjugate to its mirror, by
interchanging the two generators with the half twist and cyclically
permuting the factors. On the exterior the symmetry preserves the
unoriented meridian and preferred longitude and induces a matrix
$B=\pm\operatorname{diag}(1,-1)$. We have $BAB^{-1}=A^{-1}$.
After a collar isotopy to realize the boundary matrix linearly,
applying this symmetry to both pieces and exchanging the pieces
gives an orientation-preserving diffeomorphism of $X$. It
interchanges the two slopes and hence $B_+$ and $B_-$. These are
the only components at the top order, with disjoint conjugation
quotients. Corollary~\ref{cor:symmetry} now equates their leading
coefficients. In particular their sum $C$ is nonzero.

This proves the asymptotics of Theorem~\ref{thm:quarter} up to
the evaluation of $|C|$. Indeed \eqref{eq:quarterpowers} and the
clean contributions give the claimed remainder and the upper bound
four on the denominator. The nonzero leading term forces equality
by uniqueness of the expansion. Multiplication by
$\D_k=k^{3/2}(\sqrt2\,\pi)^{-1}(1+O(k^{-2}))$, with the factor
in parentheses analytic in $1/k$, gives the second normalization.

\subsection{Computing a transverse phase by a torus integral}

We record the area calculation used here and in
Section~\ref{sec:cables}. It computes the first nonzero homogeneous
term of the reduced function in specified cohomology coordinates.
For the sign comparison below it is important to use the same
oriented torus coordinates on both branches.

\begin{lemma}\label{lem:peripheralarea}
Suppose flat connections on two pieces of a torus gluing agree
at the boundary at parameter $t=0$, giving a flat connection $A_0$
on the closed manifold. Suppose they vary real analytically in
$t$, and in a common diagonalization near a noncentral boundary
character the boundary data are graphs $(P_i(t),t)$, $i=0,1$.
Use angle coordinates in radians, translated by constants, with
torus symplectic form $\epsilon\,dP\wedge dt/\pi$ for some
$\epsilon=\pm1$. Take lifts with $P_0(0)=P_1(0)$ and assume
$P_0-P_1=O(t^m)$, $m\ge2$. There is a path $z(t)$ in
$H^1_{A_0}$, starting at zero with tangent the matched
infinitesimal deformation, for which the reduced action satisfies
\begin{equation}\label{eq:peripheralarea}
 F_{A_0}(z(t))=
  \frac{\epsilon'}{\pi}\int_0^t\bigl(P_0(v)-P_1(v)\bigr)\,dv
      +O(t^{2m}).
\end{equation}
The sign $\epsilon'$ is fixed by the oriented coordinates and
order of the pieces. In particular it is common to families
using the same conventions.
\end{lemma}

\begin{proof}
Use product collars and constant diagonal representatives for the
boundary connections, absorbing the translations of the lifts by
fixed gauge transformations. These gauges extend over the pieces
since $\pi_1G=\pi_2G=0$. Nearby gauges extend analytically in
the parameter by cutting off the logarithm of their ratio to the
gauge at $t=0$. Flat representatives for analytic families
of based representations can be chosen by the bundle construction
in Section~\ref{sec:effective}. Choose the common axis locally by
diagonalizing a noncentral holonomy. Constant conjugations about
that axis may be used to specify the gluing at $t=0$.

Interpolate on a cylinder between the two boundary connections
by their affine segment with a fixed smooth reparametrization
constant near the ends, and with zero normal component. The
intermediate connections on each torus are flat and the derivative
along the cylinder is $O(t^m)$. Thus the curvature of the resulting
closed connection belongs to the analytic ideal $(t^m)$. The
derivative of the connection at zero is a closed one-form with
values in $\Ad A_0$. Its class is represented by $z'(0)$, where
$z(t)$ is the harmonic part in the slice. Lemma~\ref{lem:square-error}
gives an error in $(t^{2m})$ on replacing the action difference by
$F_{A_0}(z(t))$.

On each flat family the differential of the action is the pullback
of the boundary primitive
$-(4\pi)^{-1}\int\Tr(B\wedge\delta B)$, with the induced boundary
orientation. The action of the cylinder is the integral of this
primitive along the segment, with the sign joining the two paths.
The action difference is consequently the integral around the
loop of the two graphs and their joining segment. On the coordinate
disk the primitive differs from $\epsilon P\,dt/\pi$ by an exact
form. The segment has $dt=0$, giving \eqref{eq:peripheralarea}.
\end{proof}

\subsection{Torsion and the leading modulus}

It suffices to work on $B_+$. At a fixed point of this component,
choose two vectors in $H^1_X=H^1(X;\Ad A_0)$. The first, denoted
$\partial_\beta$, is the infinitesimal conjugation of just the
second piece by $\exp(\beta u)$, where $u$ is the unit imaginary
quaternion of the common axis. The bending circle has period
$\pi$ in $\beta$ because the second representation is irreducible.
For the second vector $\partial_t$ take the first-order match along
the graphs using $t$ on the first side and the transformed $t$
on the second. Its restriction to the common torus is $(s,1)$
in the coordinates $(P,t)$. It is determined up to the bending
vector, which has zero restriction. The two are linearly independent.

By \eqref{eq:figjets} and its transformation law,
\[
 P_0(t)-P_1(t)=b(1-L^{-4})t^3+O(t^5).
\]
In these coordinates the symplectic density is $|dP\,dt|/\pi$.
Lemma~\ref{lem:peripheralarea} gives the absolute quartic coefficient
$a$ of Theorem~\ref{thm:quarter} on $\partial_t$. Indeed
\eqref{eq:normalform} and \eqref{eq:quarterring} make the residual
function a fourth power times a unit, with all lower jets zero.
Its degree-four jet along the path therefore depends just on the
tangent vector. This also shows that the same coefficient applies
at every bending angle.

We next compute $\tau_{A_0}^{1/2}(\partial_\beta,\partial_t)$.
Write $T$ for the gluing torus, $E_0,E_1$ for the sides, and
$H^j_N$ for cohomology with the restricted adjoint coefficients.
Use the unit axis to normalize $H^0_T$ and its dual $H^2_T$.
Then the torus torsion on $H^1_T$ is $|dP\,dt|$, the density
of the Poincar\'e pairing. On an irreducible side restriction
identifies $H^2_{E_i}$ with $H^2_T$. With this normalization the
exterior torsion on $H^1_{E_i}$ is
\begin{equation}\label{eq:figtorsion}
 \frac{2\pi\,|dp|}{1-4\cos(4\pi q)}
\end{equation}
in the original coordinates of that side. Here we use the
figure-eight formula in \cite[\S3.3]{CM2}. Its numerator there
is $2^{3/2}\pi\,|dp|$ for the inner product $-\Tr(XY)$.
Replacing that product by $-\Tr(XY)/2$ leaves the total determinant
density unchanged because $\chi(E)=0$. It multiplies the normalizing
density on $H^2_T$ by $1/\sqrt2$, hence the extracted $H^1$ density
by $1/\sqrt2$ as well. This gives \eqref{eq:figtorsion}.

Let $e_i\in H^1_{E_i}$ restrict to $v=(s,1)\in H^1_T$ in the
common coordinates. At $o$ the denominator in \eqref{eq:figtorsion}
is five. Since the change from the second original $t$ to the
common $t$ has derivative $L$, the two densities on $e_0,e_1$
have values $s/5$ and $s/(5L)$.

We detail the determinant comparison because the restrictions
have coincident tangent lines. The exact sequence is
\begin{equation*}
\begin{aligned}
 0\longrightarrow H^0_T \longrightarrow H^1_X
  \longrightarrow H^1_{E_0}\oplus H^1_{E_1}
  \longrightarrow H^1_T
  \longrightarrow H^2_X \hspace{1em}\\[-2pt]
  {}\longrightarrow H^2_{E_0}\oplus H^2_{E_1}
  \longrightarrow H^2_T \longrightarrow 0 .
\end{aligned}
\end{equation*}
The connecting map from $H^0_T$ sends $u$ to $\partial_\beta$
up to sign, as is seen by extending the infinitesimal conjugation
over a collar on one side. The image of $\partial_t$ is $(e_0,e_1)$.
Complete this vector by $(e_0,0)$, which maps to $v$. Complete $v$
by $w$ of Poincar\'e area one with $v$. The connecting image of
$w$ in $H^2_X$ is dual to $\partial_t$ up to sign, since the
connecting map is adjoint to restriction. In fact the cochain
representative on a collar is the product with the differential
of a cutoff of total increment one, so pairing it with a closed
form integrates the boundary pairing. The same argument in degree
zero shows that the dual of $\partial_\beta$ restricts to the
diagonal pair of unit classes in the two $H^2_{E_i}$, up to
orientation signs. Complete that pair by one of the unit classes,
mapping to a generator of $H^2_T$. All the changes to these adapted
bases have absolute determinant one.

Apply multiplicativity of the determinant density for the short
exact sequence of cellular cochains of the gluing, as in
\cite[\S3.3.3]{CM2}. The torus density on the adapted bases is
one, and the $H^2_X$ basis is dual to the $H^1_X$ basis. Thus
\[
 \tau_{A_0}^{1/2}(\partial_\beta,\partial_t)
    =\left(\frac{s}{5}\frac{s}{5L}\right)^{1/2}
    =\frac{s}{5\sqrt L}.
\]
In \eqref{eq:torsion} the kernel has dimension five and the
conjugation orbit $G/\{\pm1\}$ has volume $\pi^2$. Integrating
over it and over $0\le\beta<\pi$, and using the one-dimensional
quartic factor of modulus $\Gamma(1/4)/(2a^{1/4})$, gives for the
two components together
\[
 |C|=2(2\pi^2)^{-2}\,\pi^2\pi\,\frac{s}{5\sqrt L}\,
                    \frac{\Gamma(1/4)}{2a^{1/4}} .
\]
This is \eqref{eq:quarterconstant}, completing the proof of
Theorem~\ref{thm:quarter}.

\section{Unbounded denominators from cables}\label{sec:cables}

The preceding example obtains a fourth power by matching two
peripheral curves. We now arrange contact of order $2r-1$ for
arbitrary $r\ge3$. The main issue is to preserve a resulting
fractional power in the invariant of a closed manifold. We will
control all possible cancellations over one meridian angle and
separate that angle from the others by varying the topology of the
filling piece.

\subsection{The knots and the fillings}

Fix $r\ge3$ and let $n_i=2i-1$ for $1\le i\le r$. Choose a primitive
integer vector $d=(d_1,\ldots,d_r)$ satisfying
\begin{equation}\label{eq:cablemoments}
 \sum_{i=1}^r d_i n_i^{2j}=0,\qquad 1\le j<r .
\end{equation}
This vector is unique up to sign by the Vandermonde determinant.
Writing $u_i=n_i^2$, one can take the primitive multiple of
\[
 \left(\frac{1}{u_i\prod_{l\ne i}(u_i-u_l)}\right)_{i=1}^r .
\]
Indeed, before rescaling, the sum in \eqref{eq:cablemoments}
extracts the coefficient of $x^{r-1}$ in the Lagrange interpolation
of $x^{j-1}$ at the nodes $u_i$. In particular every entry is nonzero. Put
$B=\sum_i |d_i|$.

For a positive odd integer $n$, take the cable $K_n$ of the figure-eight
knot given by the curve $\mu+n\lambda$ on its peripheral torus.
It has winding number $n$, and $K_1$ is the figure-eight knot itself.
Form the connected sum
\begin{equation}\label{eq:cableknot}
 K=\mathop{\#}_{i=1}^r\,\mathop{\#}^{|d_i|} K_{n_i}.
\end{equation}
All copies of a given cable have the same cabling slope. The signs
of the integers $d_i$ will select different representations of
these copies.

For a knot $K$ write $E_K$ for its exterior, $M$ for its meridian
and $L$ for its preferred longitude. Use the oriented coordinates
$(M,L)$ of the boundary of the tubular neighborhood, so this torus
is incoming for $E_K$. Let $\Sigma_g$ be a surface of genus $g$
with one boundary circle. Glue $\Sigma_g\times S^1$ to $E_K$ by
\begin{equation}\label{eq:cableglue}
 \partial\Sigma_g\longmapsto L,\qquad S^1\longmapsto -M
\end{equation}
on homology and denote the closed oriented manifold by $X_g(K)$.
In particular $X_0(K)$ is zero surgery. We have
$H_1(X_g(K);\Z)=\Z^{2g+1}$, since the first relation identifies
two null classes and the second identifies the two circle
generators up to sign.

\begin{theorem}\label{thm:cables}
Let $K$ be as in \eqref{eq:cableknot} and put
\begin{equation}\label{eq:cablealpha}
 \alpha=\frac{B}{2}-\frac{1}{2r}.
\end{equation}
There exists $c\in\R/\Z$ such that for every sufficiently large
integer $g$ the coefficient of
\[
 e^{2\pi\ii k c} k^{g+\alpha}(\log k)^0
\]
in $Z_k(X_g(K))$ is nonzero. Its exponent has reduced denominator
$2r$. In the normalization $\WRT_k$ there is a nonzero coefficient
of logarithmic degree zero at the same action with exponent of
reduced denominator $2r/\gcd(2,r-1)$. These manifolds are irreducible.
\end{theorem}

For the topological assertion, $K$ is nontrivial. For example, its
group maps onto the figure-eight group by keeping one copy of
$K_1$ and mapping the other summands by abelianization to the
common meridian. A knot exterior in $S^3$ is irreducible, and a
compressing disk for its boundary would give a spanning disk for
the knot by adjoining an annulus to its preferred longitude. For
$g\ge1$ the surface product is also irreducible with incompressible
boundary. Indeed the boundary word is nontrivial in the free
surface group, and the universal cover of the interior is $\R^3$.
A lifted sphere bounds a ball there whose distinct deck translates
are disjoint, since nesting would contradict proper discontinuity.
The usual innermost-disk argument for a gluing along incompressible
boundary now gives irreducibility. In detail, a sphere transverse
to the gluing torus with a minimal number of intersection circles
among essential spheres cannot have an innermost circle on the
sphere essential in the torus. If there are inessential circles
on the torus, surgery along an innermost torus disk produces two
spheres with fewer circles, at least one essential. This leaves
the sphere in a single piece, a contradiction.

The proof of the coefficient assertion has three steps. First
we describe the analytic equations of the cable representations
over the open meridian interval. Then we single out two components
of the zero surgery space at the traceless meridian. We show that
they give a nonzero coefficient even if their actions coincide.
Finally a change of genus weights the zero surgery sum by a power
of the inverse squared sine. It distinguishes the traceless angle
from every other point of the open interval. An independent estimate
at the ends of the interval completes the argument.

\subsection{Peripheral equations of a cable}

In the discussion of $K_n$, use $m,l$ for the companion meridian
and preferred longitude, and $M,L$ for those of the cable. We use
the same letters for the corresponding matrices. With suitable
paths from the base point the group and peripheral elements are
\begin{equation}\label{eq:cablegroup}
 \pi_1 E_{K_n}=
 \langle \pi_1 E,z\mid z^n=m l^n\rangle,\qquad
 M=z l^{-1},\qquad L=z^n M^{-n}.
\end{equation}
Here $z$ is the core generator on the solid torus side of the
companion torus. To see the presentation, remove a strip around the
cable on this torus. The remaining annulus joins the two pieces
of the exterior and its core represents $m l^n$ on the outside
and $z^n$ on the inside. The companion longitude crosses the strip
once. A cable meridian traverses the strip on the inside in the
longitude direction and returns on the outside. Complete the
two traversals in the positive direction by the same path in
the remaining annulus. This gives the two loops $z,l$ and their
difference $z l^{-1}$. With $(m,l)$ positive on the boundary of
the solid torus this meridian links the cable positively, since
$(m+nl,l)$ is also positive. The parallel from the annulus has
class $z^n$ and commutes with $M$. In the abelianization $[l]=0$
and $[z]=[M]$, so the parallel has linking number $n$. Correcting
it by $M^{-n}$ gives the stated zero framing.

For $M$ noncentral, let $Q\in(0,\pi)$ be its angle and $P$ the
angle of $L$ modulo $2\pi$ on the same eigenline. Thus the two
eigenvalues on that line are $e^{\ii Q}$ and $e^{\ii P}$.
In this section $P$ is the actual longitude angle. The sign
difference from the coordinate in \eqref{eq:figjets} leaves the
pair of branches unchanged. Write $Q_*=\pi/2$. The following
description is for based representations, so fixing $M$ fixes
its axis too.

\begin{lemma}\label{lem:cabletypes}
There is a finite subset of $(0,\pi)$, disjoint from $Q_*$,
outside which the based cable representation space is smooth
as a real analytic space and projection to $M$ is a submersion.
On a local branch, $P$ is a function of $Q$ alone. The possibilities
are as follows, with $h=z^n$.
\begin{enumerate}
\item If $h$ is noncentral, then $m=M^n$, $L=l^n$, $z=Ml$.
For an abelian companion there are no further parameters for
fixed $M$, and $P=0$. For an irreducible companion there is one
conjugating circle. Near $Q_*$ the latter possibilities have
exactly the two angle functions
\begin{equation}\label{eq:cablegraphs}
 P=\pm nF(nt),\qquad t=Q-Q_*,
\end{equation}
where $F$ is defined by \eqref{eq:figjets}.
\item If $z$ and $l$ do not commute, then $h=\pm1$.
For fixed $M$ there are two local parameters, and
$P=\arg h-nQ$ modulo $2\pi$, with $\arg h=0$ or $\pi$.
\end{enumerate}
\end{lemma}

\begin{proof}
We give the reductions of the analytic equations, including
the cases that determine the exceptional set.

\paragraph{Noncentral $h$.}
Both $z$ and the companion pair $m,l$ commute with $h$.
They lie in its common circle. This is an elimination in the
analytic ideal by the invertibility on the perpendicular plane
used in Section~\ref{sec:quarter}. More explicitly, with $h$
adjoined as a variable, its commutation relations with these
three elements follow from $h=z^n=m l^n$ and $[m,l]=1$.
Their perpendicular components can therefore be eliminated.
In the circle the equations give
\[
 z=Ml,\qquad m=M^n,\qquad L=l^n.
\]
Here $m$ is noncentral, since a central companion meridian would
force the companion representation to be central and $l=1$.
Conversely, for $m=M^n$ noncentral the equation $[m,l]=1$
implies $[M,l]=1$, so these substitutions recover all the
original equations. For an abelian companion $l=1$ and the
representation is determined by $M$. For an irreducible companion,
at any regular value of the companion meridian projection the
description in Section~\ref{sec:quarter} leaves one circle for
fixed $M$. The exceptional values from this projection are finite.
The meridian trace is a nonconstant analytic function on a compact
analytic circle, so its derivative has finitely many zeros.
Their traces have only finitely many preimages under $Q\mapsto
2\cos(nQ)$ on the interval.

When $Q=Q_*$, oddness of $n$ makes $m=M^n$ traceless.
Every figure-eight representation with traceless meridian has
$l=1$ by \eqref{eq:figcurve} and the abelian description. The
two irreducible characters there have the regular angle graphs
\eqref{eq:figjets}. Taking the oriented companion meridian
angle $nQ$ on the chosen eigenline, its center is $\pi/2$ modulo
$\pi$. The equation for the cosine of the companion longitude
has period $\pi$ in that meridian angle. It follows that the two
longitude angles near zero are $\pm F(nt)$, each realized by
one character for a given $M$. Raising $l$ to the $n$th power
gives \eqref{eq:cablegraphs}.

\paragraph{Noncommuting $z,l$.}
The imaginary quaternion part of $h$ is fixed by both $\Ad z$
and $\Ad l$. The combined linear map
\[
 v\longmapsto \big((\Ad z-1)v,(\Ad l-1)v\big)
\]
has rank three. An invertible minor gives an analytic left inverse
near the point, so the ideal forces $\operatorname{Im}h=0$.
The real part is then the locally fixed sign by the unit equation.
Thus the equations reduce to $z^n=h$ and $m l^n=h$ for this
fixed sign. The companion representation is irreducible because
$l$ is noncentral. Its meridian and longitude angles $q_0,p_0$
in radians satisfy
\[
 q_0+np_0\in\pi\Z .
\]
The line has slope $-1/n$ in $(q_0,p_0)$, so by
\eqref{eq:figslope} the condition is transverse on the companion
character circle, including where the meridian projection is
critical. In the common axis coordinates of the companion this
is a single equation with nonzero differential. There are finitely
many such characters by compactness. Only the three conjugation
directions remain on the companion side.

The noncentral solutions of $z^n=h$ lie in finitely many
conjugacy classes, each given locally by fixing the angle of
$z$. The angle equation has derivative $n$, leaving two free
coordinates. We have obtained a smooth space of dimension five.
The map from it to $M=z l^{-1}$ is a submersion. Indeed if $z$
and $l$ have angles $\gamma,\eta\in(0,\pi)$ and axes $u,v$
respectively, then
\[
 \operatorname{Re}(z l^{-1})
 =\cos\gamma\cos\eta+\sin\gamma\sin\eta\,\langle u,v\rangle.
\]
Varying $u$ changes the last term to first order since $u,v$
are nonparallel. Simultaneous conjugation supplies the other two
directions at $M$. This proves the dimension assertion for the
fiber. The longitude formula follows directly from
\eqref{eq:cablegroup}.

\paragraph{Central $h$ and commuting $z,l$.}
Here $m=M^n$ still holds. For an irreducible companion the
line condition just considered gives finitely many possible
characters. For an abelian one, $m=h$ is central. Thus we
obtain only finitely many meridian angles $Q$ in this case, and
we put them all into the exceptional set. At $Q_*$ the companion
meridian would be traceless and $l=1$, giving $h=m$ noncentral.
This case is therefore absent there. Together with the regular
graphs for a traceless companion meridian this proves that $Q_*$
can be kept out of the exceptional set.
\end{proof}

\subsection{Contact at the traceless meridian}

The knot group of a connected sum is the amalgamated free product
of the summand groups identifying their meridians. The preferred
longitude is the product of the preferred longitudes. This follows
by cutting the exterior along the separating meridional annuli
and following a pushoff along the joined Seifert surfaces. At a
noncentral $M$ all longitudes lie in its centralizer. Denote
their angles by $P_\nu$, with $\nu$ indexing the individual
summands. On the regular intervals of Lemma~\ref{lem:cabletypes}
the based space for $X_0(K)$ therefore has the free parameters
of the meridian axis and each fixed-$M$ fiber, and the single
remaining equation
\begin{equation}\label{eq:cabletotal}
 P_{\mathrm{tot}}(Q):=\sum_\nu P_\nu(Q)=0\pmod{2\pi}.
\end{equation}
Indeed the submersions permit $M$ as part of the coordinates on
each summand. After identifying these coordinates, the relation
$L=1$ is a circle equation, generated locally by a lift of
$P_{\mathrm{tot}}$ vanishing at the given solution. Dehn filling
has imposed precisely this relation, since the core generator on
the solid torus side can be eliminated. In particular multiplicities
in \eqref{eq:cabletotal} are multiplicities in the analytic ideal.

\begin{lemma}\label{lem:cablefinite}
There is a finite set $\mathcal E\subset(0,\pi)$ containing $Q_*$
such that every zero surgery representation with $Q\in
(0,\pi)\setminus\mathcal E$ is clean.
\end{lemma}

\begin{proof}
Begin with the union of the finite exceptional sets of
Lemma~\ref{lem:cabletypes} and $\{Q_*\}$. On each remaining
interval the possible longitude eigenvalues are among finitely
many analytic algebraic functions of $v=e^{\ii Q}$. In fact for
a noncentral $h$ they are $1$ or $u^n$, where the companion
longitude eigenvalue $u$ satisfies
\[
 u+u^{-1}=v^{4n}+v^{-4n}-v^{2n}-v^{-2n}-2.
\]
For noncommuting $z,l$ they are $\pm v^{-n}$. Split the intervals
further at the finitely many zeros of the discriminants of the
displayed quadratics so that we can use individual analytic
branches. A product of any of these choices is algebraic over
$\C(v)$. If it is not identically one, it equals one at only
finitely many points. Indeed, evaluating its irreducible polynomial
at one gives a nonzero rational function whose zeros and poles,
together with the poles of the coefficients, suffice. Add these
points and the subdivision points to $\mathcal E$. Elsewhere every
matching branch satisfies \eqref{eq:cabletotal} identically in a
neighborhood. The local equations then give a smooth space with
the full expected tangent space, as required.
\end{proof}

The high multiplicities at $Q_*$ will be read off from moments
of the winding numbers. This requires control of all the Taylor
coefficients of the figure-eight branch.

\begin{lemma}\label{lem:figpositive}
In $F(t)=\sum_{j\ge1} f_j t^{2j-1}$ every $f_j$ is strictly
positive.
\end{lemma}
\begin{proof}
Differentiating the branch in \eqref{eq:figjets} and putting
$w=\tan^2 t$ gives
\[
 F'(t)=\frac{2(5-3w)}{\sqrt{(5+w)(1-3w)}}
      =2\sqrt5\left(1-\frac35 w\right)
          \left(1-\frac{14}{5}w-\frac35 w^2\right)^{-1/2}.
\]
Write the last factor as $\sum_{j\ge0}a_jw^j$. Logarithmic
differentiation gives $a_0=1$, $a_{-1}=0$ by convention and
\[
 (j+1)a_{j+1}=\frac{14}{5}(j+1/2)a_j+\frac35 j a_{j-1}.
\]
In particular $a_{j+1}\ge(7/5)a_j>0$. Multiplication by
$1-3w/5$ leaves every coefficient positive. The differential
equation $(\tan t)'=1+\tan^2 t$ gives positive odd coefficients
of $\tan t$ by induction. Substitution and integration now give
the assertion.
\end{proof}

Consider a multiple solution of \eqref{eq:cabletotal} at $Q_*$.
Each noncommuting pair $z,l$ contributes the negative integer
$-n$ to $P_{\mathrm{tot}}'$. The abelian summands contribute zero.
The other summands contribute $\pm 2\sqrt5\,n^2$. Thus the
irrationality of $\sqrt5$ excludes every noncommuting pair at a
multiple solution. All longitude angles can now be taken to
vanish at $Q_*$. Let $e_i$ count the positive choices in
\eqref{eq:cablegraphs} minus the negative choices among the
$|d_i|$ summands of winding number $n_i$. In particular
$|e_i|\le |d_i|$. We obtain
\begin{equation}\label{eq:cableexpansion}
 P_{\mathrm{tot}}(Q_*+t)
   =\sum_i e_i n_i F(n_i t)
   =\sum_{j\ge1} f_j \left(\sum_i e_i n_i^{2j}\right)t^{2j-1}.
\end{equation}
If $e=0$, the relation vanishes identically and the intersection
is clean. Otherwise Lemma~\ref{lem:figpositive} and invertibility
of $(n_i^{2j})_{1\le j,i\le r}$ show that the order is $2j-1$
for the first nonzero moment, with $j\le r$. Equality $j=r$
holds precisely for $e=\pm d$. Indeed, the integer points of the
kernel of the first $r-1$ rows are the multiples of $d$ because
$d$ is primitive. The componentwise bounds allow only the two
nonzero multiples $\pm d$. For these choices all $B$ summands
use irreducible companions, with identical choices within each
winding number. Both choices occur since each summand admits
both branches at the fixed traceless meridian.

For instance when $r=3$ one can take $(d_1,d_2,d_3)=(150,-25,3)$.
Here $B=178$ and the longitude angle for this choice is
\[
 150F(t)-75F(3t)+15F(5t)=33792\sqrt5\,t^5+O(t^7).
\]
The corresponding phase is sextic and $\alpha=89-1/6$.

\subsection{The two components and their relative phase}

Suppose $b_0$ of the summands have irreducible companions at a
multiple root of finite order $2j-1$, with $j\ge2$. The local
ring of the zero surgery space at the based representation is
\[
 \R\{x_1,\ldots,x_{b_0+2},t\}/(t^{2j-1}).
\]
The two extra variables are the common axis. For each fixed list
of choices the component is a bundle over the axis sphere with
fiber a product of $b_0$ circles, by the same local sections as
in Section~\ref{sec:quarter}. These are compact connected
components since each selected character is fixed over $Q_*$
and the relation isolates this meridian angle in every such
chart. Proposition~\ref{prop:thick} gives the leading power
\[
 \frac{b_0}{2}-\frac{1}{2j}.
\]
This is strictly less than $\alpha$ unless $b_0=B$ and $j=r$.
Simple roots and identically vanishing relations are clean and
give only half-integral powers. Since $\alpha$ is not half-integral,
the only contributions to this order over $Q_*$ are from the two
components with $e=\pm d$.

The leading coefficients on these two components are individually
nonzero. To add them when the actions agree, we determine the
signs of their even phases. On each summand vary the common
meridian angle to $Q_*+t$ along the selected branch, keeping
its axis fixed. This gives a family on $E_K$ by amalgamation.
On the filling solid torus take the same angle on $M$ and zero
angle on $L$. In Lemma~\ref{lem:peripheralarea} use the longitude
angle $P_{\mathrm{tot}}$ and the translated meridian angle $t$.
The action difference along the resulting path in cohomology is
\begin{equation}\label{eq:cablephase}
 \frac{\epsilon'}{\pi}\int_0^t P_{\mathrm{tot}}(Q_*+v)\,dv
      +O(t^{4r-2}).
\end{equation}
The path is transverse to the reduced component, since its
meridian angle has derivative one and this angle is constant
on the component and along conjugation. The sign $\epsilon'$
is the same for both paths. The order-$2r$ coefficient in
\eqref{eq:cablephase} is nonzero by \eqref{eq:cableexpansion}
and changes sign under $d\mapsto-d$. Since $4r-2>2r$, the
two phases in the one-dimensional normal forms have opposite
signs. The parity of the degree makes this independent of the
orientation of their transverse coordinates.

By Proposition~\ref{prop:phase-density} the principal density
before any stationary phase integrations has phase in $\mu_8$,
the group of eighth roots of unity. Ordinary Gaussian integrations
contribute only more eighth roots. The agreement of densities
on overlaps and the one-dimensional integral in
Proposition~\ref{prop:thick} therefore give the two coefficients,
after removing the action exponentials, in the form
\begin{equation}\label{eq:cablecoeff}
 C_+\zeta_+e^{\ii\pi/(4r)},\qquad
 C_-\zeta_-e^{-\ii\pi/(4r)},\qquad
 C_\pm>0,\quad \zeta_\pm\in\mu_8 ,
\end{equation}
where the components have been ordered by the signs of the
residual phases. If the actions coincide and the coefficients
sum to zero, taking absolute values gives $C_+=C_-$. The quotient
then forces $e^{\ii\pi/(2r)}\in\mu_8$, impossible because this
root has order $4r>8$. If the actions are different, each
coefficient survives separately over this meridian angle.

Consequently at some fixed action $c$ the contribution over
$Q_*$ to the coefficient of $k^\alpha(\log k)^0$ is a nonzero
constant $C_*$. An insertion with principal function $f(Q)$
multiplies it by $f(Q_*)$, because both terms at this order are
leading on their respective components. We next make this
statement about a single meridian angle into one about the
unmarked closed invariant.

\subsection{Changing the genus and inserting a meridian function}

Use the matrix $S$ of Section~\ref{gluing}. Write
\[
 Q_l=\frac{\pi l}{k},\qquad S_{1l}=\sqrt{2/k}\,\sin Q_l,
       \qquad 1\le l<k.
\]
Let $J_l$ denote the zero-framed reduced colored Jones value
of $K$ at this level, so the unknot has value one. Equivalently
$S_{1l}J_l$ is the TQFT invariant of $S^3$ with $K$ colored by
$l$ in the positive quantum dimension convention. In the
polynomial variable of \cite{GLJones} this means evaluation at
$e^{\sigma 2\pi\ii/k}$, with $\sigma$ fixed by the crossing
convention. In the skein-to-polynomial conversion of
\cite[\S4.1]{CM1} the variable is $(-e^{\ii\pi/(2k)})^{-4}$.
The endpoint estimates below hold for either choice of sign.

\begin{lemma}\label{lem:cablepair}
For any knot $K$ and $g\ge0$ one has
\begin{equation}\label{eq:cablepair}
 \begin{aligned}
 Z_k(X_g(K))&=\sum_{l=1}^{k-1} S_{1l}^{\,2-2g}J_l,\\
 (2/k)^g Z_k(X_g(K))
    &=\sum_{l=1}^{k-1} S_{1l}^{\,2}J_l(\sin Q_l)^{-2g}.
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Use the outgoing product and the incoming knot exterior of
\eqref{eq:cableglue}. In the original product coordinates the
outgoing state has entries
\[
 v_i=\sum_l S_{il} S_{1l}^{\,1-2g}
\]
by \eqref{verlinde}, as in \cite[Lemma~1.1 and Theorem~1.2]{Ch}.
For $g=0$ this is the vacuum by $S^2=I$. Evaluating the incoming
covector on the solid torus basis with coordinates $(M,L)$
reinserts a zero-framed tubular neighborhood of $K$. The result
has entries $S_{1l}J_l$, the knot state formula of
\cite[\S\S4.1--4.2]{CM1}. The gluing correction for this evaluation
vanishes since the solid torus kernel and its parameterization
line are both $\R M$.

For the gluing \eqref{eq:cableglue} precompose the product
parameterization by the inverse of the exchange matrix
$\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$.
It acts on the outgoing state by $S$. The change of
parameterization has zero Maslov index by \cite[(30)]{H},
since the original product kernel and parameterization line
are both spanned by $\partial\Sigma_g$. After the change the
product kernel is $\R L$, also the incoming exterior kernel,
so the gluing index in \cite[(28)]{H} vanishes as well.
Thus the pairing uses $(Sv)_l=S_{1l}^{\,1-2g}$ without an
anomaly factor. This proves the first identity, and the second
follows by extracting $(k/2)^g$.
\end{proof}

For $f\in C_c^\infty(0,\pi)$ define
\[
 I_k(f)=\sum_{l=1}^{k-1}S_{1l}^2J_l f(Q_l).
\]
This is the zero surgery pairing with an insertion. On the gluing
torus the meridian curve operator $T_M$ in the skein convention
has eigenvalue $-2\cos Q_l$ on $e_l$
\cite[Theorem~2.1]{CM1}. Extend
$\varphi(x)=f(\arccos(-x/2))$ from $(-2,2)$ by zero. The insertion
is $\varphi(T_M)$.

In $X_0(K)$ the filling torus is a neighborhood of its core.
The curve $M$ is a parallel of that core by \eqref{eq:cableglue},
with the product framing and with orientation reversed. Its
unoriented holonomy angle is precisely $Q$. This identifies
the insertion with the one in Proposition~\ref{prop:spectral},
including the choice of the diagonal basis after exchanging the
two generators.

\begin{proposition}\label{prop:cabledistribution}
For $K$ of \eqref{eq:cableknot} and $c$ chosen after
\eqref{eq:cablecoeff}, the coefficient of
$e^{2\pi\ii k c}k^\alpha(\log k)^0$ in $I_k(f)$ defines a
distribution $D$ on $(0,\pi)$ supported in the finite set
$\mathcal E$ of Lemma~\ref{lem:cablefinite}. Near $Q_*$ it is
$C_*\delta_{Q_*}$ with $C_*\ne0$.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:spectral} this coefficient is a
distribution, and since $\alpha$ is not half-integral its
support lies in the closure of the angles of nonclean
representations. Lemma~\ref{lem:cablefinite} puts that closure
in $\mathcal E$. For a test supported in a neighborhood of
$Q_*$ disjoint from the other points of $\mathcal E$, all
possible contributions at this power have been computed in
\eqref{eq:cablecoeff}. They use only the principal insertion
on the two specified components, giving $C_* f(Q_*)$.
\end{proof}

\subsection{The ends of the color interval}

The weight $(\sin Q)^{-2g}$ in \eqref{eq:cablepair} is singular
at the two central meridians. We isolate these before applying
the distribution calculation.

\begin{lemma}\label{lem:cableends}
For a knot $K$ there is $\delta>0$ with the following property.
Let $\psi$ be smooth on $[0,\pi]$ and supported where
$\min(Q,\pi-Q)<\delta$. For each fixed $g\ge0$ the sum
\begin{equation}\label{eq:cableends}
 \frac{2}{k}\sum_{l=1}^{k-1} J_l\,\psi(Q_l)(\sin Q_l)^{2-2g}
\end{equation}
has an all-orders expansion in integral powers of $k$ and
polynomials in $\log k$.
\end{lemma}

\begin{proof}
First consider the end $Q=0$. The strong expansion of
Garoufalidis and L\^e \cite[Definition~1.4 and Theorem~1.6]{GLJones}
gives, for $\delta$ small enough,
\begin{equation}\label{eq:cableuniform}
 J_l=\sum_{a=0}^{N-1} k^{-a}R_a(l/k)+O_N(k^{-N})
 \quad (1\le l,\ Q_l\le\delta),
 \qquad R_0(0)=1 ,
\end{equation}
where the $R_a$ are analytic near the whole indicated interval.
We give the uniformity argument, since the singular factor in
\eqref{eq:cableends} can put most of the mass on bounded colors.

Write $\mathcal J_{K,l}(q)$ for the reduced polynomial and
$z=\sigma2\pi\ii l/k$. In the cited theorem the expansion of
$\mathcal J_{K,l}(e^{z/l})$ has terms
$(z/l)^a A_a(z)$, with $A_0(z)=1/\Delta_K(e^z)$. After subtracting
the first $N$ terms and dividing by $(z/l)^N$ the remainder is
bounded uniformly on a sufficiently small closed disk about zero
for all sufficiently large $l$. This is strong asymptotic
convergence on compact sets. For each of the finitely many
remaining $l$ the quotient has a removable singularity at zero.
Indeed, by the loop expansion in \cite[\S3.1]{GLJones} the
coefficient of $x^d$ in $\mathcal J_{K,l}(e^x)$ is a polynomial
$\sum_{j=0}^d b_{dj}l^j$ for all positive $l$. The Taylor series
of $A_a$ is obtained by collecting $d-j=a$, so in the variable
$z=lx$ subtraction cancels every term of degree $d<N$ for every
$l$. This proves the boundedness also for the small colors.
Taking $R_a(x)=(\sigma2\pi\ii)^a A_a(\sigma2\pi\ii x)$ gives
\eqref{eq:cableuniform}.

At the other end one uses $J_{k-l}=J_l$. In the unreduced
convention this follows from oddness in the color and the
antiperiodicity with shift $k$ in
\cite[\S2.3, Proposition~2.1]{CM2}. The quantum dimensions
at $l$ and $k-l$ agree. Reflection therefore gives the same
argument for the second end.

For fixed $g$ the uniform remainder in \eqref{eq:cableuniform}
contributes $O_{N,g,\psi}(k^{-N+\max(0,2g-2)})$ to the sum.
Each remaining summand function of $x=l/k$ is smooth up to
the relevant endpoint after subtraction of a finite principal
part $\sum_{j\ge1} a_j x^{-j}$ there, using the Taylor expansion
of the smooth numerator. For the end at zero subtract these
monomials on the full interval $0<x\le1$, having first separated
the two ends by a smooth partition. The difference is smooth
on $[0,1]$ and Euler--Maclaurin gives only integral powers.
For a subtracted monomial the sum is
$k^j\sum_{l=1}^{k-1}l^{-j}$. Applying Euler--Maclaurin to the
tail for $j>1$ and using the harmonic sum expansion for $j=1$
gives integral powers and a possible logarithm. As $N$ is
arbitrary, this proves the lemma.
\end{proof}

\subsection{Separating the other angles}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:cables}]
Choose $\chi\in C_c^\infty(0,\pi)$ equal to one near all of
$\mathcal E$, with $1-\chi$ supported in the two intervals of
Lemma~\ref{lem:cableends}. For fixed $g$ split the second sum
in \eqref{eq:cablepair} into the term $I_k(\chi\sin^{-2g})$
and the sum \eqref{eq:cableends} for $\psi=1-\chi$.
Since $\alpha$ is nonintegral, the coefficient in question for
$(2/k)^g Z_k(X_g(K))$ at exponent $\alpha$ is exactly
\[
 D\bigl(\chi\sin^{-2g}\bigr).
\]

A distribution supported at finitely many interior points is a
finite linear combination of evaluations of derivatives at those
points. Indeed it has finite order on compact neighborhoods of the
support. A test vanishing there to that order has zero pairing,
by cutting it off on shrinking intervals and using Taylor's
formula to bound the derivatives of the product. At any point
$Q$ each derivative of $(\sin Q)^{-2g}$ is $(\sin Q)^{-2g}$
times a polynomial in $g$, as follows by differentiating
$\exp(-2g\log\sin Q)$. Group together the equal bases
$u=(\sin Q)^{-2}$. Proposition~\ref{prop:cabledistribution}
now gives
\begin{equation}\label{eq:cableseparate}
 D\bigl(\chi\sin^{-2g}\bigr)=C_*+\sum_{u>1} u^g P_u(g)
\end{equation}
with finitely many complex polynomials $P_u$. Only $Q_*$
has base one, and no derivatives occur there. If a polynomial
in the sum is nonzero, the largest base with that property
dominates all smaller ones for every sufficiently large integer
$g$. Otherwise \eqref{eq:cableseparate} equals $C_*\ne0$.
Thus in $Z_k(X_g(K))$ the coefficient at $g+\alpha$ and action
$c$, of logarithmic degree zero, is $2^{-g}$ times a nonzero
number for every sufficiently large $g$.

Reducing \eqref{eq:cablemoments} for $j=1$ modulo two gives
$B\equiv\sum_i d_i\equiv0\pmod2$ because the $n_i$ are odd.
The exponent $g+\alpha$ is therefore congruent to $-1/(2r)$
modulo $\Z$. At the fixed action $c$ and logarithmic degree
zero, multiplication by an analytic unit in $1/k$ is invertible
on this entire exponent class. Multiplication by $\D_k$ shifts
the class by $3/2$ as well. The new class is $(r-1)/(2r)$
modulo $\Z$, giving the claimed denominator in $\WRT_k$.
\end{proof}

\begin{remark}
For large $g$ the term exhibited in Theorem~\ref{thm:cables}
is below the leading order. In fact the two ends in the first
sum of \eqref{eq:cablepair} give
\[
 Z_k(X_g(K))\sim
 \frac{2\zeta(2g-2)}{(2\pi^2)^{g-1}}\,k^{3g-3}
\]
for fixed sufficiently large $g$. Near either end $J_l$ is
uniformly bounded and converges to one at fixed distance in
colors from the end by \eqref{eq:cableuniform} and reflection.
After division by $k^{3g-3}$ the summands are bounded by a
constant times $\min(l,k-l)^{2-2g}$, so dominated convergence
gives the displayed constant. The interior is
$(k/2)^g I_k(\chi\sin^{-2g})=O_g(k^{g+D_0})$ for an exponent
$D_0$ independent of $g$, by \eqref{eq:local} for the fixed
zero surgery with a smooth insertion. This is lower order for
large $g$.
\end{remark}

\section{Cancellation at a fixed action}\label{cancel}
In the graph manifold, the term at the generic exponent has
an extra logarithm. Here even the exponent itself changes after
collection. We give the calculation for Theorem~\ref{lens} before
taking any asymptotic limits, so that the extent of the cancellation
is visible in the full series.

\subsection{Two isotropic lines}
Write $e(t)=e^{2\pi\ii t}$, fix one
of the primes $p$, and let $L=L(p,2)$ with Jeffrey's orientation.
By \cite[Theorem~3.4]{J}, in the normalization identified in
\cite[(49)]{H},
\begin{align}
 Z_k(L)&=k^{-1/2}C_p(1/k)
   \sum_{n\in\F_p}e(2kn^2/p)F_k(n),\label{jeff}\\
 F_k(n)&=e(1/(2kp))e(3n/p)-e(-1/(2kp))e(n/p).\notag
\end{align}
Here $C_p(t)=-\ii\,e(3s(2,p)t)/\sqrt{2p}$, with $s$ the Dedekind
sum. We use only that it is analytic and nonzero at zero.
The action values are $2n^2/p$ modulo one by \cite[(5.3)]{J},
where the inverse of $2$ in that formula is absorbed by using index $2n$.
The action adds modulo one under connected sum. Indeed, take parallel
frames on the balls used in the sum. The two Chern--Simons integrals
then add, independently of the constant identification of frames
along the neck.

Put $B_p=L\#L$. By multiplicativity,
$Z_k(B_p)=\D_k Z_k(L)^2$. In the square of the sum in \eqref{jeff},
the coefficient at action zero is
\[
 \sum_{n^2+l^2=0\text{ in }\F_p} F_k(n)F_k(l).
\]
Choose $s_0\in\F_p$ with $s_0^2=-1$. The two lines
$l=\pm s_0n$ intersect only at zero. On either line every character
in the product has frequency $a\pm s_0 b$ with $a,b\in\{1,3\}$.
These are nonzero since $a^2+b^2\in\{2,10,18\}$ and $p>5$.
Each line sum therefore vanishes. Subtracting the extra copy of
the origin gives exactly
\[
 -F_k(0)^2=4\sin^2(\pi/(kp)).
\]
After multiplication by $\D_k k^{-1}C_p(1/k)^2$ the leading power
is $k^{-3/2}$ with nonzero coefficient. Equivalently, the
zero-action contribution to $\WRT_k(B_p)$ equals
\[
 -\frac{e(6s(2,p)/k)}{p}
 \frac{\sin^2(\pi/(kp))}{\sin^2(\pi/k)}
 \longrightarrow -\frac{1}{p^3}.
\]

\subsection{An unbounded loss in the exponent}

In $X_m$ the contributions from different $B_{p_a}$ have pairwise
coprime phase denominators. A sum of their phases is zero modulo
one precisely when each phase is zero, by clearing denominators and
reducing modulo each prime. Thus the zero-action series for
$\WRT_k(X_m)$ again starts with a nonzero constant. Every phase
has a Laurent expansion by \eqref{jeff} and \eqref{norm}, so this
calculation identifies the actual series by uniqueness.
Dividing by $\D_k$ gives exponent $-3/2$ for $Z_k(X_m)$.

Finally, $\pi_1(X_m)$ is the free product of two cyclic groups of
order $p_a$ for each $a$. At a nonidentity image $g$ of a generator
of order $p$, the linearized relation $g^p=1$ has kernel of
dimension two since $\sum_{j=0}^{p-1}\Ad_g^j$ is $p$ times projection
onto the axis of $g$. At the identity its kernel is zero.
Hence $z\le4m$, with equality on the Zariski open locus where every
generator has nonidentity image. This locus meets the zero-action
fiber. For each prime use the pair of indices $(1,s_0)$ in the
relabeled action formula. There are no relations between the factors.
Equation~\eqref{tangent} gives $d_0^{\rm gen}=(4m-3)/2$,
as asserted.

In particular the cancellation here can be described entirely
on the clean locus. For each generator the possible images
are the identity and the two-spheres of fixed noncentral trace
corresponding to the nonzero residues up to sign. They are
disjoint, and the kernel dimensions just calculated equal their
dimensions. The based representation space is a finite disjoint
union of products of these spheres and points. Thus all components
are compact and clean, each with a nonzero leading contribution by
Lemma~\ref{lem:overlap} and the clean density formula.

\subsection{Separating the trivial representation}

One can see the effect of collection at every order.
Let $\mathcal T(M)$ denote the formal series of the isolated
trivial representation in the normalization $\WRT$, for $M=L$
or $B_p$. In the first case take a framed representative of the
generator and insert a smooth cutoff of its trace, equal to one
near $2$ and zero near every other possible trace. In the second
case use the two generators in the separate summands, and the
product of the same cutoffs. Each generator image is of finite
order dividing $p$. The trace condition therefore singles out the
trivial representation. The spectral calculus in
Proposition~\ref{prop:spectral} applies directly to a smooth
function of the trace, including at the endpoint $2$. There is
no need to take an inverse cosine there. For the two disjoint
circles, use the same construction with two solid tori joined
by a one-handle, choosing its feet off the framed parallels.
The cutoffs are microlocally one or zero to every order near
each representation. This defines the series independently of
the chosen widths. At each level the cutoffs are represented by
linear combinations of parallel copies of the respective circles.
Cutting at the connected sum sphere gives
$\mathcal T(B_p)=\mathcal T(L)^2$.

On $L$, action zero occurs only at the trivial representation.
It follows by uniqueness that $\mathcal T(L)$ is the expansion
of the $n=0$ term of \eqref{jeff} multiplied by $\D_k$.
The two line sums therefore give the formal identity
\[
           [\WRT(B_p)]_{\CS=0}=-\mathcal T(B_p),
\]
where the bracket denotes the whole collected series at action
zero. In particular, the constant coefficients on the two sides
before the sign change are $-p^{-3}$ and $p^{-3}$.

\section{A prescribed denominator and logarithmic power}
\label{sec:realization}

We finish by showing how the high-contact examples and the graph
manifold interact under connected sum. We track the coefficient
of a specified logarithmic power even when terms of higher degree
are present. All the statements below concern coefficients after
collection at equal actions.

\begin{lemma}\label{lem:seed}
For each $q\geq1$ there is a closed connected oriented $X$ such
that the coefficient of $(\log k)^0$ in the expansion of $Z_k(X)$
contains a nonzero term whose exponent has reduced denominator $q$.
\end{lemma}
\begin{proof}
The cases $q=1,2$ follow from $Z_k(S^1\times S^2)=1$ and
$Z_k(S^3)=\D_k^{-1}$. For $q=4$ use Theorem~\ref{thm:quarter}.
For $q=2r$, $r\geq3$, use the nonzero coefficient of logarithmic
degree zero in Theorem~\ref{thm:cables}.

For odd $q\geq3$, take the example for $2q$ and form its connected
sum with $S^1\times S^2$. This multiplies $Z_k$ by
\[
   \D_k=\frac{k^{3/2}}{\sqrt2\,\pi}
                \frac{\pi/k}{\sin(\pi/k)}.
\]
The last factor is an analytic unit in $1/k$. Multiplication by
such a unit is invertible on each exponent class modulo $\Z$,
separately at each frequency and each logarithmic degree.
If $\gcd(a,2q)=1$, the shift of $a/(2q)$ by $3/2$ has reduced
denominator $q$, since $a+3q$ is even and coprime to $q$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:realize}]
Fix $q$. Given an expansion $V$, denote by $V_{q,d}$ the sum of
terms whose exponent has reduced denominator $q$ and whose
logarithmic degree is $d$, with $(\log k)^d$ stripped off.
The expansion of $\WRT_k(Y)$ in Lemma~\ref{full} is
\[
 A(k)\log k+B(k),\qquad A(k)=\frac{k^3}{4\pi\sin(\pi/k)} .
\]
All powers in both factors are integral. The series $A$ has only
frequency zero and is $k^4$ times a unit in $1/k$. The series $B$
can have both frequencies $0$ and $1/2$. In particular multiplying
by either series preserves each class of exponents modulo $\Z$.

Start with the manifold of Lemma~\ref{lem:seed}. Suppose we have
an $X$ with expansion $V$ of $Z_k(X)$ satisfying $V_{q,d}\ne0$.
If $V_{q,d+1}\ne0$, keep $X$. Otherwise form $X\#Y$. Its expansion
$V'$ is the product of $V$ and the expansion of $\WRT_k(Y)$, so
\[
 V'_{q,d+1}= A V_{q,d}+B V_{q,d+1}=A V_{q,d}\ne0 .
\]
The last step uses invertibility of $A$ and avoids any assumption
about noncancellation between different actions. Induction gives
the desired pair $(q,j)$ for $Z$.

For the normalization with $\WRT_k(S^3)=1$, take the resulting
$X$ and form $X\#(S^1\times S^2)$. Its $\WRT$ is
$\D_k^2 Z_k(X)$. The square has an integral leading exponent and
is a Laurent unit. It preserves the specified denominator and
logarithmic degree.
\end{proof}

\clearpage
\phantomsection


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\bibitem{AM}
M.~Abouzaid and C.~Manolescu,
A sheaf-theoretic model for $\mathrm{SL}(2,\C)$ Floer homology
(2017). \arx{1708.00289}.

\bibitem{An}
J.~E. Andersen,
The Witten--Reshetikhin--Turaev invariants of finite order mapping tori I,
\emph{J. Reine Angew. Math.} \textbf{681} (2013), 1--38.
\arx{1104.5576}.

\bibitem{AGeo}
J.~E. Andersen, A geometric formula for the
Witten--Reshetikhin--Turaev quantum invariants and some applications
(2012). \arx{1206.2785v1}.

\bibitem{A}
J.~E. Andersen, L.~Han, Y.~Li, W.~E. Misteg{\aa}rd, D.~Sauzin and S.~Sun,
A proof of Witten's asymptotic expansion conjecture for WRT invariants
of Seifert fibered homology spheres (2025). \arx{2510.10678v1}.

\bibitem{AHa}
J.~E. Andersen and S.~K. Hansen,
Asymptotics of the quantum invariants for surgeries on the
figure 8 knot (2005). \arx{math/0506456}.

\bibitem{AH}
J.~E. Andersen and B.~Himpel,
The Witten--Reshetikhin--Turaev invariants of finite order mapping
tori II (2011). \arx{1107.1813}.

\bibitem{AJ}
J.~E. Andersen and S.~F. J{\o}rgensen,
On the Witten--Reshetikhin--Turaev invariants of torus bundles (2012).
\arx{1206.2552v2}.

\bibitem{AP}
J.~E. Andersen and W.~E. Petersen,
Asymptotic expansions of the Witten--Reshetikhin--Turaev invariants
of mapping tori I (2018). \arx{1803.09510v3}.

\bibitem{BM}
E.~Bierstone and P.~D. Milman,
Resolution of singularities in Denjoy--Carleman classes (2001).
\arx{math/0108204}.

\bibitem{BHMV}
C.~Blanchet, N.~Habegger, G.~Masbaum and P.~Vogel,
\href{https://doi.org/10.1016/0040-9383(94)00051-4}{Topological quantum
field theories derived from the Kauffman bracket},
\emph{Topology} \textbf{34} (1995), 883--927.

\bibitem{CMnev}
A.~S. Cattaneo and P.~Mnev, Remarks on Chern--Simons invariants
(2008). \arx{0811.2045}.

\bibitem{Ch}
L.~Charles,
On the Witten asymptotic conjecture for Seifert manifolds (2016).
\arx{1605.04124}.

\bibitem{CM1}
L.~Charles and J.~March\'e,
Knot state asymptotics I, AJ conjecture and abelian representations
(2011). \arx{1107.1645}.

\bibitem{CM2}
L.~Charles and J.~March\'e,
Knot state asymptotics II, Witten conjecture and irreducible
representations (2011). \arx{1107.1646}.

\bibitem{DS}
A.~Daemi and C.~Scaduto,
On symplectic aspects of $\SU$ character varieties for punctured
surfaces (2026). \arx{2609.28907}.

\bibitem{Det}
R.~Detcherry, Asymptotic formulas for curve operators in TQFT
(2012). \arx{1206.0887v3}.

\bibitem{DetPair}
R.~Detcherry, Geometric quantization and semi-classical limits of
pairings of TQFT vectors (2014). \arx{1412.4333v1}.

\bibitem{GLJones}
S.~Garoufalidis and T.~T.~Q. L\^e,
\href{https://doi.org/10.2140/gt.2011.15.2135}{Asymptotics of the
colored Jones function of a knot},
\emph{Geom. Topol.} \textbf{15} (2011), 2135--2180.
\arx{math/0508100v6}.

\bibitem{GMP}
S.~Gukov, M.~Mari\~no and P.~Putrov,
Resurgence in complex Chern--Simons theory (2016). \arx{1605.07615v2}.

\bibitem{H}
S.~K. Hansen,
Reshetikhin--Turaev invariants of Seifert 3-manifolds and a rational
surgery formula, \emph{Algebr. Geom. Topol.} \textbf{1} (2001),
627--686. \arx{math/0111057}.

\bibitem{HAs}
S.~K. Hansen,
Analytic asymptotic expansions of the Reshetikhin--Turaev invariants
of Seifert 3-manifolds for $\SU$ (2005). \arx{math/0510549}.

\bibitem{Horton}
H.~T. Horton,
A symplectic instanton homology via traceless character varieties
(2016). \arx{1611.09927v2}.

\bibitem{Ioos}
L.~Ioos, Geometric quantization of symplectic maps and Witten's
asymptotic conjecture (2018). \arx{1810.03589v2}.

\bibitem{J}
L.~C. Jeffrey,
\href{https://doi.org/10.1007/BF02097243}{Chern--Simons--Witten
invariants of lens spaces and torus bundles, and the semiclassical
approximation}, \emph{Comm. Math. Phys.} \textbf{147} (1992), 563--604.

\bibitem{KSV}
M.~Karowski, R.~Schrader and E.~Vogt,
\href{https://doi.org/10.1080/10586458.1997.10504619}{Invariants
of three-manifolds, unitary representations of the mapping class
group, and numerical calculations}, \emph{Experiment. Math.}
\textbf{6} (1997), 317--352.

\bibitem{MW}
P.~Mnev and K.~Wernli,
Globalization of perturbative Chern--Simons theory on the moduli
space of flat connections in the BV formalism (2025).
\arx{2510.18653}.

\bibitem{Mur}
Y.~Murakami,
A framework for proving quantum modularity: Application to Witten's
asymptotic expansion conjecture (2025). \arx{2508.21710v1}.

\bibitem{O}
T.~Ohtsuki (ed.),
\href{https://msp.org/gtm/2002/04/gtm-2002-04-024p.pdf}{Problems on
invariants of knots and 3-manifolds},
\emph{Geom. Topol. Monogr.} \textbf{4} (2002), 377--572.

\bibitem{Park}
J.~Park,
\href{https://newton.kias.re.kr/~jinsung/Selected/Duke97.pdf}{Half-density
volumes of representation spaces of some 3-manifolds and their
application}, \emph{Duke Math. J.} \textbf{86} (1997), 493--515.

\bibitem{PS}
J.~H. Przytycki and A.~S. Sikora,
On skein algebras and $\mathrm{SL}_2(\C)$-character varieties
(1997). \arx{q-alg/9705011v2}.

\bibitem{White}
D.~G. White,
Symplectic instanton knot homology (2022). \arx{2211.06442}.

\bibitem{Witten}
E.~Witten,
\href{https://doi.org/10.1007/BF01217730}{Quantum field theory and the
Jones polynomial}, \emph{Comm. Math. Phys.} \textbf{121} (1989), 351--399.

\end{thebibliography}
\end{document}